\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=.88in,top=.85in,bottom=.8in,headheight=14pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,array}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\usepackage[expansion=false]{microtype}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\definecolor{ink}{HTML}{184965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A geometric criterion for universality in Hadamard and cosine sampling},pdfauthor={Jeffery Kline}}
\makeatletter\newcommand{\inlinetable}{\def\@captype{table}}\makeatother

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition*}[lemma]{Proposition}
\theoremstyle{definition}
\theoremstyle{remark}
\newtheorem{remarkx}[lemma]{Remark}
\theoremstyle{plain}
\newtheorem{theoremx}{Theorem}

\newtheorem{theoremy}[lemma]{Theorem}
\newtheorem{corollaryy}[lemma]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\sdim}{\operatorname{sdim}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\He}{\mathrm{He}}
\newcommand{\one}{\mathbf 1}

\newcommand{\cP}{\mathcal P}
\newcommand{\nn}{{(n)}}

\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{\vspace{-2.15em}\bfseries A geometric criterion for universality in Hadamard and cosine sampling}
\author{Jeffery Kline}
\date{December 22, 2026\\[3pt]\small Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25533985}{doi:10.5281/zenodo.25533985}}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\maketitle
\begin{abstract}
A recurring question in compressed sensing is when structured measurements recover sparse signals as well as Gaussian measurements. We give a simple geometric characterization for Hadamard and cosine transforms.

Let $H$ be a normalized real Hadamard matrix or the orthonormal discrete cosine transform of type II. Prescribe signs $\sigma\in\{-1,1\}^n$ in advance, and choose the signal support and measured rows independently and uniformly at random. We prove that basis pursuit follows the Gaussian phase transition at every pair of densities off the transition curve if and only if
\[
\frac{\|H\sigma\|_\infty}{\sqrt n}\longrightarrow 0.
\]
Geometrically, the largest absolute cosine between the prescribed sign vector and any row of the transform must tend to zero.

For Hadamard matrices, suppose instead that one absolute cosine tends to $r>0$ while the largest of the others tends to zero. Then the transition splits into two explicit thresholds, one below and one above the Gaussian threshold. Between them, recovery succeeds with high probability precisely when that row is measured. With two exceptional rows, even their cosines and joint sign-pattern frequencies need not determine the thresholds, as we show with two sign prescriptions on the same matrix.

The same criterion characterizes agreement with uniformly rotated projections for classes of fixed-length iterative algorithms and strongly convex regression problems. We also establish agreement for the LASSO's optimal value and in-sample prediction error.
\end{abstract}

\section{Introduction}\label{sec:intro}
Basis pursuit recovers a sparse vector $x\in\R^n$ from $m$ linear measurements $y=Ax$ by minimizing $\|u\|_1$ subject to $Au=y$. For a matrix $A$ with independent standard Gaussian entries, write $\rho=k/n$ for the density of the support of $x$ and $\delta=m/n$ for the sampling density. As $n\to\infty$ at fixed $(\rho,\delta)$, recovery succeeds with probability tending to one above a curve $\delta=\Delta(\rho)$ and fails with probability tending to one below it; see Amelunxen, Lotz, McCoy and Tropp~\cite[Theorem~II and Proposition~4.5]{ALMT} and Section~\ref{sec:setting}. Donoho and Tanner observed experimentally that many structured ensembles, among them randomly chosen rows of Hadamard and discrete cosine matrices, follow the same curve, and posed the problem: ``Characterize the universality class containing the standard Gaussian''~\cite[$\S$1.1]{DT}. Their experiments supported universality for the structured ensembles they studied: they modelled the discrepancies they found at small problem sizes, including those of the Hadamard ensembles, as transient effects, and judged them ``consistent with the weak universality hypothesis''~\cite[p.~20 and $\S$5.8]{DT}.

Monajemi, Jafarpour, Gavish and Donoho, with a course collaboration, found the Gaussian transition empirically for many deterministic matrices~\cite{MJGD}. For several of them, among them a spikes-and-Hadamard frame, basis pursuit applied to signals with nonnegative coefficients showed the transition for nonnegative signals instead of the signed one, although the solver did not assume nonnegativity. They concluded that for some matrices the universal signed behavior is observed only if the coefficients are not always nonnegative~\cite[Surprises and Table~2]{MJGD}.

Dudeja, Sen and Lu proved universality for regression designs made sign-invariant by random signs~\cite[Theorem~1]{DSL}, and for general first-order methods driven by such sign-randomized matrices~\cite[Theorem~3]{DSL}. In their elastic-net simulations the unsigned versions of a spikes-plus-Hadamard design and of a randomly row-subsampled DCT design deviated from universality. They suggested the action of these matrices on the all-ones vector as ``one possible explanation'', and a simulation with a centered signal gave ``some evidence for our hypothesis''~\cite[$\S$6 and Figure~2]{DSL}. Gorini, Jones, Kunisky and Pesenti~\cite[Theorem~1.6]{GJKP} proved that symmetric orthogonal matrices with delocalized entries, motivated by Walsh--Hadamard, discrete sine and discrete cosine transform matrices, have after puncturing (conjugation by the projection orthogonal to the all-ones vector) the traffic distribution, and hence the first-order-method dynamics, of the regular random orthogonal model, a punctured version of the random orthogonal model. Noting that approximate message passing often diverges with such structured matrices, they write: ``We propose, and our results corroborate, that it is precisely alignment with the all-ones vector that causes this behavior''~\cite[p.~6]{GJKP}. Their proposal thus concerns the divergence of first-order methods.

These sources leave three questions open.
\begin{enumerate}
\item[(Q1)] Dudeja, Sen and Lu: is the discrepancy they highlight ``the only obstacle to universality''?~\cite[p.~42]{DSL}
\item[(Q2)] Dudeja, Sen and Lu: can the sign invariance assumption be replaced by ``easily verifiable deterministic conditions on the sensing matrix and the signal vector''?~\cite[p.~42]{DSL}
\item[(Q3)] Maleki et al., in a 2026 survey, for semi-random designs, where ``Existing results are restricted to strongly convex M-estimators, which precludes the popular LASSO estimator'': ``Can we analyze convex M-estimators that are not strongly convex?''~\cite[p.~30]{survey}
\end{enumerate}

This paper answers (Q1) and (Q2) for basis pursuit with randomly sampled rows of a normalized real Hadamard matrix or of the orthonormal DCT-II, by characterizing which sign patterns of the signal retain the Gaussian transition, and addresses part of (Q3). For row-sampled projections it proves the criterion corresponding to the alignment mechanism proposed by Gorini, Jones, Kunisky and Pesenti, both for fixed computations and for basis pursuit. The condition concerns the matrix and the sign pattern of the signal only. For a sign vector $\sigma\in\{-1,1\}^n$ fixed before sampling, put
\[
 \gamma_n=\frac{\|H_n\sigma\|_\infty}{\sqrt n},
\]
the largest absolute cosine between $\sigma$ and a row of the orthogonal matrix $H_n$. 
\sub{Hypotheses} For a real orthogonal matrix $U$ of order $n$ write $B_{ai}=U_{ai}^2$ and $J_n=\one\one^\top/n$. Besides the two named families, Theorems~\ref{thm:A} and~\ref{thm:B} allow real orthogonal matrices satisfying, for fixed constants $K$ and $L$,
\begin{equation*}
 \max_{a,i}|U_{ai}|\le K/\sqrt n,\qquad \|B-J_n\|_{\rm op}\le L/\sqrt n. \tag{S}\label{eq:S}
\end{equation*}
The first bound says that no entry is large. The second says that the squared entries are nearly flat, in operator norm. Normalized real Hadamard matrices have $K=1$ and $L=0$, and the orthonormal DCT-II has $K=\sqrt2$ and $L=1$ at every order (Corollary~\ref{cor:dct}). The curve $\Delta$ is the Gaussian phase transition of Amelunxen, Lotz, McCoy and Tropp, defined in~\eqref{eq:Delta}. Section~\ref{sec:setting} fixes the sampling model.

\begin{theoremx}[Basis pursuit]\label{thm:A}
Let $H_n$ be a sequence of normalized real Hadamard matrices or orthonormal DCT-II matrices, or more generally real orthogonal matrices satisfying~\eqref{eq:S}. Fix signs $\sigma_n$ before sampling. Independently sample a uniform support of size $k$ and a uniform set of $m$ distinct rows, with $k/n\to\rho$ and $m/n\to\delta$ in $(0,1)$. Give the signal the prescribed signs and arbitrary positive magnitudes on the support, and solve ordinary real basis pursuit with the measured rows, with no sign information given to the solver. The following are equivalent.
\begin{enumerate}
\item[(1)] $\gamma_n\to0$.
\item[(2)] At every fixed pair $(\rho,\delta)$ off the curve, the Gaussian recovery law holds. If $\delta>\Delta(\rho)$, the signal is the unique minimizer with probability tending to one. If $\delta<\Delta(\rho)$, a feasible vector of strictly smaller $\ell_1$ norm exists with probability tending to one.
\item[(3)] At every fixed pair with $\delta>\Delta(\rho)$ the success probability tends to one.
\end{enumerate}
The conclusions in~(2) hold simultaneously for all positive magnitudes on the sampled signed support. The statement also holds for independent Bernoulli sampling of the support and the rows.
\end{theoremx}

The quantifier across densities matters. One persistent correlation already creates a failure above the Gaussian curve at some sufficiently dense support (Section~\ref{sec:converse}). There is no converse at each individual sparsity, and no claim on the boundary. The row mask is not asserted to work for all choices of signs.

\sub{Computations} A \emph{fixed computation} starts from i.i.d.\ finite-dimensional site data of finite second moment, independent of the sampled rows. Each step either applies a common coordinatewise globally Lipschitz map to the data and the previous outputs, or multiplies a previous output by the orthogonal projection $P$ onto the span of the sampled rows. The maps, the data law and the number of steps are fixed independently of $n$; position indices, observations of individual matrix entries and stopping rules that depend on the dimension are excluded. The benchmark replaces $P$ by a uniformly rotated orthogonal projection, that is, a Haar-distributed one, of the same asymptotic rank.

\begin{theoremx}[Computations and regression]\label{thm:B}
Let $U$ satisfy~\eqref{eq:S} and let $P$ be the orthogonal projection onto the span of sampled rows of $U$ at limiting fraction $\delta\in(0,1)$, with Bernoulli or fixed-count sampling.
\begin{enumerate}
\item[(i)] $\|U\one\|_\infty/\sqrt n\to0$ if and only if every fixed computation has the same limiting joint empirical law as with a uniformly rotated projection of the same asymptotic rank.
\item[(ii)] Let $A$ consist of the sampled rows of $U$ and observe $y=Ax+\sigma_0\varepsilon$, where $x$ has i.i.d.\ real entries of finite second moment, independent of the row sample, $\varepsilon$ is an independent standard Gaussian vector and the noise level $\sigma_0\ge0$ is fixed. If $\|U\one\|_\infty/\sqrt n\to0$, then for every fixed proper closed strongly convex scalar function $J$, applied to every coordinate, the minimizer of $\frac12\|Au-y\|^2+\sum_iJ(u_i)$ has the rotated-projection limiting empirical law; and for fixed $\lambda>0$ the ordinary LASSO has the rotated-projection limits of its optimal value, fitted values, in-sample prediction error and normalized $\ell_1$ norm. Conversely, matching the rotated coefficient risk for all ridge examples forces $\|U\one\|_\infty/\sqrt n\to0$.
\end{enumerate}
\end{theoremx}

For $U=H\diag(\sigma)$ the condition in Theorem~\ref{thm:B} is $\gamma_n\to0$. Theorem~\ref{thm:B}(ii) addresses part of (Q3): coefficient risk for the ordinary LASSO remains open.

\begin{theoremx}[One exceptional row]\label{thm:C}
Let $H_n$ be normalized real Hadamard matrices and suppose that, after a possible row negation and relabeling, $(H_n\sigma_n)_0/\sqrt n\to r\in[0,1]$ while all other correlations tend to zero uniformly. With the sampling model of Theorem~\ref{thm:A}, basis pursuit has two explicit conditional thresholds $d_+(\rho,r)$ and $d_-(\rho,r)$, given in~\eqref{eq:dpm}, according to whether row $0$ is measured or omitted. For $r>0$ they satisfy $\rho<d_+<\Delta(\rho)<d_-\le1$, and for every fixed $d_+<\delta<d_-$ the success probability tends to $\delta$.
\end{theoremx}

Theorem~\ref{thm:C} is stated in full as Theorem~\ref{thm:onerow}, including the strictness of the failures.

Theorem~\ref{thm:C} raises a natural question: when finitely many rows keep a nonvanishing cosine with the signs, are the thresholds determined by those cosines, perhaps together with the frequencies of the joint sign patterns? Theorem~\ref{thm:D} answers no, already for two rows. In a single Hadamard matrix it gives two sign prescriptions that agree in both exceptional cosines, in every joint sign-pattern frequency and in the signed support masses, yet have different thresholds. Between the two thresholds, one prescription is recovered with probability tending to one whenever both distinguished rows are measured, while the other fails with probability tending to one even when the distinguished rows of both prescriptions, three rows in all, are measured. The difference lies in the product of the two exceptional rows: multiplying by it permutes the rows of $H$ in one case and gives each remaining base row correlations of magnitude $O(n^{-1/2})$ with every base row in the other. Beyond one exceptional row, the correlations therefore do not fix recovery; in this example the difference comes from how the rows of the matrix multiply. The gap between the thresholds is of order $r^8$, small but nonzero, and inside it the outcome is all or nothing. The precise statement is Theorem~\ref{thm:tworows}.

\begin{theoremx}[Two exceptional rows]\label{thm:D}
The two exceptional row correlations, the joint sign-pattern frequencies and the signed support masses do not determine the basis-pursuit thresholds. Precisely, there is a Hadamard matrix $H=B\otimes W$ of order $2(p+1)$, for primes $p\equiv3\bmod4$, built from a Paley matrix $B$ and the $2\times2$ Walsh matrix $W$, and two sequences of sign prescriptions for it whose two exceptional row correlations, joint sign-pattern frequencies and signed support masses agree exactly at every size, such that, conditional on measuring both distinguished rows, the two basis-pursuit thresholds differ by a nonzero quantity of order $r^8$, where $r$ is the fixed, sufficiently small size of the exceptional correlations on a fixed ray.
\end{theoremx}

\sub{Relation to earlier work} The Gaussian transition at $\Delta$ is due to Amelunxen, Lotz, McCoy and Tropp~\cite[Theorem~II and Proposition~4.5]{ALMT}, and we use their statistical-dimension framework for the benchmark in Section~\ref{sec:geometry}. For exactly flat matrices with random column signs, Dudeja, Sen and Lu~\cite[Theorem~3]{DSL} can be applied to give an alternative identification with the Haar model; their signed and strongly convex comparison framework is~\cite[Theorem~1 and pp.~40--42]{DSL}. Their matrix norm convention on~\cite[p.~9]{DSL} is $\|Q\|_\infty=\max_{ij}|Q_{ij}|$. Gorini, Jones, Kunisky and Pesenti proposed alignment with the all-ones vector as the cause of the divergence of first-order methods~\cite[p.~6]{GJKP}, and proved that after puncturing the dynamics are those of the regular random orthogonal model~\cite[Theorem~1.6]{GJKP}; Dudeja, Sen and Lu~\cite[$\S$6]{DSL} offered the action on the all-ones vector as one possible explanation of their elastic-net deviations. The contribution here is a proof of the corresponding criterion for row-sampled projections, for fixed computations and for basis pursuit.

For symmetric matrices built from an orthogonal matrix with entries of size at most $n^{-1/2+\varepsilon}$ for every fixed $\varepsilon>0$ and all large $n$, such as a Hadamard or Fourier matrix, and independent uniformly random signed permutations, Wang, Zhong and Fan proved that approximate message passing follows the state evolution of the orthogonally invariant model~\cite[Proposition~2.7(b) and Theorem~2.8]{WZF}. With a random $0/1$ diagonal, their model contains the projection onto randomly sampled rows conjugated by a uniformly random signed permutation. In Theorem~\ref{thm:B}(i) the signs are fixed and the only randomness in the matrix is the row sample.

The spectral bound of Section~\ref{sec:gap} is a known upper edge. It was proved before this work by Jiang~\cite[Theorem~1.1]{Ji} for exactly flat matrices, and by Jiang and Xu~\cite[Theorem~4.1]{JX}, who extend Jiang's walk counting to deterministic projections whose entries are within $Cn^{-1/2+\tau}$ of those of a scalar multiple of the identity, the scalar converging in $(0,1)$, in dimension $n$ (for their fixed $\tau=2^{-15}$). Applied conditionally on the row mask, the theorem of Jiang and Xu already gives the bound of Section~\ref{sec:gap} for entries bounded by $K/\sqrt n$, with a stronger tail. Section~\ref{sec:gap} gives a self-contained proof, which our results use; it does not use these results, though its chain decomposition and matching method follow Jiang and Xu~\cite[$\S$5]{JX}. The diagonal case of the author's strong-freeness theorem~\cite[Corollary~3]{Kl} gives an alternative proof of the support gap. The reserve repair of Section~\ref{sec:repair} develops the independent row batches and clipping of Chen, Zhang, Ji, Dong and Liu~\cite[pp.~6--9]{CZJDL}. The character sum bound used in Appendix~\ref{app:channels} is the classical Weil bound for multiplicative character sums; see~\cite[Theorem~5.41]{LN}.

\sub{Dependencies} The success sides of Theorems~\ref{thm:A}, \ref{thm:C} and~\ref{thm:D} use the spectral bound of Section~\ref{sec:gap} and the reserve repair of Section~\ref{sec:repair}. The failure sides below the curves do not use the spectral bound of Section~\ref{sec:gap}. For Theorem~\ref{thm:A} they use only the tensor evaluation and the Haar comparison (Sections~\ref{sec:tensors} and~\ref{sec:computations}) and the fixed-time witness of Section~\ref{sec:recovery}. The failure side of Theorem~\ref{thm:D} also uses the channel lemma of Appendix~\ref{app:channels}, and the failure of Theorem~\ref{thm:C} on inclusion at $r=1$ uses the empty-support repair of Section~\ref{sec:counts}. The necessity in Theorem~\ref{thm:A} uses only orthogonality. Theorem~\ref{thm:B} uses no spectral input: the LASSO part requires only the empty-support form of the reserve repair, proved directly in Section~\ref{sec:regression}. Sections~\ref{sec:gap} and~\ref{sec:repair} need only the entry bound $K/\sqrt n$. Theorems~\ref{thm:C} and~\ref{thm:D} require exact flatness, and Theorem~\ref{thm:D} uses Appendices~\ref{app:channels} and~\ref{app:separation}; the other results do not depend on them.

\sub{Organization} Section~\ref{sec:setting} fixes the setting. Section~\ref{sec:tensors} proves the tensor evaluation lemma and the reuse of one mask, Section~\ref{sec:computations} the comparison with a Haar projection, Section~\ref{sec:gap} the spectral bound and Section~\ref{sec:repair} the reserve repair. Section~\ref{sec:recovery} proves Theorem~\ref{thm:A} for general matrices satisfying~\eqref{eq:S}, Section~\ref{sec:onerow} proves Theorem~\ref{thm:C}, Section~\ref{sec:regression} proves Theorem~\ref{thm:B}(ii), and Section~\ref{sec:dct} verifies~\eqref{eq:S} for the DCT-II. Section~\ref{sec:tworows} states Theorem~\ref{thm:D}, with proofs in the appendices. Section~\ref{sec:open} lists open problems. Figure~\ref{fig:map} shows how the results depend on one another.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize, >={Stealth[length=5pt]},
  box/.style={draw=ink, rounded corners=2pt, align=flush center, inner sep=4pt, line width=.5pt},
  res/.style={box, fill=ink!8, line width=.8pt},
  lab/.style={font=\scriptsize\itshape, fill=white, inner sep=1.5pt},
  arr/.style={->, draw=ink, line width=.6pt}]
\node[res, text width=3.3cm] (dct) at (1.85,0) {\textbf{Corollary 10.1} ($\S$10)\\ the DCT-II satisfies (S)};
\node[box, text width=8.4cm] (set) at (8.3,0) {\textbf{Setting} ($\S$2)\\ entry bounds (S); the cosine $\gamma_n=\|H\sigma\|_\infty/\sqrt n$};
\node[res, text width=3.3cm] (B) at (1.85,-2.0) {\textbf{Theorem B} ($\S\S$4, 9)\\ computations; strongly convex regression; LASSO value and fit};
\node[box, text width=7.6cm] (eng) at (8.2,-2.0) {\textbf{Engine} ($\S\S$3--4)\\ one reused row mask gives Gaussian limits; every fixed computation then has the same limiting law as with a uniformly rotated projection, exactly when $\gamma_n\to0$};
\node[box, text width=3.3cm] (gap) at (14.75,-2.0) {\textbf{Spectral bound} ($\S$5)\\ the measured rows stay uniformly injective on the support};
\node[box, text width=3.3cm] (conv) at (1.85,-4.6) {\emph{Converse} ($\S$7.4)\\ by orthogonality alone: omitting a row aligned with $\sigma$ lowers $\|\cdot\|_1$};
\node[box, text width=3.6cm] (up) at (5.95,-4.6) {\emph{Above the curve} ($\S\S$7.2--7.3)\\ in the measured rows, a witness from the engine approximates a dual certificate};
\node[box, text width=3.6cm] (down) at (10.3,-4.6) {\emph{Below the curve} ($\S\S$7.2--7.3)\\ in the unmeasured rows, a complementary witness lowers $\|\cdot\|_1$};
\node[box, text width=3.3cm] (rep) at (14.75,-4.6) {\textbf{Reserve repair} ($\S$6)\\ spare rows make an approximate certificate exact};
\node[res, text width=9.6cm] (A) at (8.4,-7.0) {\textbf{Theorem A} ($\S$7)\\ the Gaussian transition holds off the curve exactly when $\gamma_n\to0$};
\node[res, text width=5.9cm] (C) at (5.3,-9.0) {\textbf{Theorem C} ($\S$8)\\ one aligned row: thresholds $d_+<\Delta<d_-$ when it is measured or omitted};
\node[res, text width=6.2cm] (D) at (12.1,-9.0) {\textbf{Theorem D} ($\S$11, Appendices A--B)\\ two aligned rows: equal cosines and pattern frequencies, different thresholds};
\draw[arr] (dct) -- (set);
\draw[arr] (set.south -| eng.north) -- (eng);
\draw[arr] (set.east) -| node[lab, pos=.72] {entry bound only} (gap.north);
\draw[arr] (eng) -- (B);
\draw[arr] (eng.south -| up.north) -- (up);
\draw[arr] (eng.south -| down.north) -- (down);
\draw[arr] (gap) -- (rep);
\draw[arr] (up.south) -- node[lab, right] {success} (up.south |- A.north);
\draw[arr] (rep.south) |- node[lab, pos=.25, right] {exact certificate} (A.east);
\draw[arr] (down.south) -- node[lab, right] {failure} (down.south |- A.north);
\draw[arr] (conv.south) |- node[lab, pos=.25, right] {necessity} (A.west);
\draw[arr] (A.south -| C.north) -- node[lab, right] {one row tracked exactly} (C);
\draw[arr] (A.south -| D.north) -- node[lab, right] {channel lemma (App.~A)} (D);
\end{tikzpicture}
\caption{How the results fit together. Theorem~A is proved along three routes. Above the curve, a witness in the measured rows, completed by the spectral bound and the reserve repair, certifies success; the spectral bound needs only the entry bound. Below the curve, a complementary witness in the unmeasured rows gives failure. The converse uses only orthogonality. Theorem~B uses no spectral input; its LASSO part needs only the empty-support case of the repair. Theorems~C and~D reuse these routes for normalized Hadamard matrices: the failure of Theorem~C on inclusion at $r=1$ also uses the empty-support repair, and Theorem~D adds the channel lemma and the separation computations of the appendices.}\label{fig:map}
\end{figure}

\section{Setting}\label{sec:setting}

\sub{Notation} For $x\in\R^n$ write $\|x\|_\nn=\|x\|_2/\sqrt n$, and $\|x\|_{p,n}=n^{-1/p}\|x\|_p$. Write $J_n=\one\one^\top/n$. Empirical second-moment convergence means convergence in probability, in Wasserstein distance $W_2$, of the joint empirical probability measure of the coordinates. Throughout, $Z$ denotes a standard normal variable, and $\He_d$ the probabilists' Hermite polynomials, $\exp(tx-t^2/2)=\sum_{d\ge0}\He_d(x)t^d/d!$. For a real orthogonal matrix $U$ put $B_{ai}=U_{ai}^2$.

\sub{Hypotheses} We assume~\eqref{eq:S} of Section~\ref{sec:intro}, for fixed constants $K,L$. Column sign changes preserve both bounds. Real normalized Hadamard matrices have $K=1$, $L=0$, since $B=J_n$. The orthonormal DCT-II has $K=\sqrt2$, and the second norm is exactly $1/\sqrt n$ for $n\ge3$ and zero for $n=1,2$ (Section~\ref{sec:dct}). Thus the results for the DCT-II hold along arbitrary increasing dimensions.

\sub{Sampling and basis pursuit} Let $H$ be a deterministic real orthogonal matrix of order $n$ satisfying~\eqref{eq:S} and $\sigma$ a prescribed sign vector, fixed before sampling. Use independent uniform subsets of rows and coordinates of sizes $m/n\to\delta$ and $k/n\to\rho$ in $(0,1)$, or independent Bernoulli masks with these limiting rates. The target $x$ has signs $\sigma$ and arbitrary positive magnitudes on its random support $S$, and is zero elsewhere. In ordinary basis pursuit one minimizes $\|y\|_1$ subject to agreement with the sampled measurements of $x$. No positivity constraint is imposed. Write $U=H\diag(\sigma)$. A column change of signs lets us take $x$ positive on $S$ and the measurement rows from $U$. We use $S$ both for the set and for its diagonal projection.

\sub{Diffuseness} The sequence is \emph{diffuse} if
\[
 \gamma_n=\frac{\|U\one\|_\infty}{\sqrt n}=\frac{\|H\sigma\|_\infty}{\sqrt n}\longrightarrow0.
\]

\sub{The Gaussian curve} Put
\begin{equation}\label{eq:Delta}
 \Delta(\rho)=\min_{\tau\ge0}\{\rho(1+\tau^2)+(1-\rho)\E(|Z|-\tau)_+^2\}.
\end{equation}
The objective is strictly convex, has negative right derivative at zero, and has a positive minimizer $\tau$ satisfying
\begin{equation}\label{eq:stat}
 \rho\tau=(1-\rho)\E(|Z|-\tau)_+.
\end{equation}

\sub{Scope} The benchmark for regression and computation is a uniformly rotated orthogonal projection. For noiseless basis pursuit only the kernel of the measurement matrix matters, so the same benchmark gives the i.i.d.\ Gaussian one. The proofs give no convergence rates for the iteration laws or the recovery probabilities. The results concern fixed depths and strict inequalities, with no efficiency guarantee, no assertion for general deterministic supports and no theorem for complex Fourier matrices.

\section{Tensor evaluation and the reused mask}\label{sec:tensors}

This section proves the probabilistic engine. We first fix all site marks. This removes the need to treat a support bit as both a tensor label and the local nonlinear input. We pay for this change by a uniform estimate on the first coefficients, proved in Section~\ref{sec:computations}. Only the row variables are random here.

\subsection{Tensors and evaluation}\label{sec:eval}
For $0\le d\le D$ use symmetric real tensors on $(\R^n)^{\otimes d}$ with the Hilbert norm on ordered slots. Degree zero is scalar. Write
\[
 \langle A,B\rangle_*=\sum_d d!\,\langle A_d,B_d\rangle,\qquad A\odot B=\Sym(A\otimes B),
\]
with convolution in degrees and symmetrization by averaging. The degree bound $D$ is always fixed and may increase between operations. All product norm bounds lose only constants depending on the finitely many degrees. Let $\cP$ erase entries with repeated labels within a tensor. For independent centered variance-one variables $\xi_a$ of a fixed bounded law set
\[
 I(A)=\sum_d\sum_{a_1,\ldots,a_d\ \mathrm{distinct}}A_d(a_1,\ldots,a_d)\prod_j\xi_{a_j}.
\]
Then $\E I(A)I(B)=\langle\cP A,\cP B\rangle_*$. Indeed each ordered tuple matches all $d!$ orders of precisely the same set. The derivative $D_a$ of a degree-$d$ tensor takes $d$ times the slice fixing one slot to $a$, in degree $d-1$. It is a derivation for $\odot$, is adjoint to $e_a\odot$, and satisfies
\begin{equation}\label{eq:derivenergy}
 \sum_a\|D_aA\|_*^2=\sum_d d\,d!\,\|A_d\|^2.
\end{equation}

A \emph{proper cut} of a homogeneous tensor uses two nonempty complementary groups of slots as the two indices of a matrix. Contractions of tensor networks are controlled by the following lemma.

\begin{lemma}[Pairing merges]\label{lem:merge}
Consider finitely many real tensors $C_1,\ldots,C_r$, each with finitely many legs whose labels range over a common finite set, and a pairing of all legs in which every leg is paired with a leg of a \emph{different} tensor. Contract each pair by summing over equal labels. Call the tensors vertices and the pairs edges.
\begin{enumerate}
\item[(i)] Merging two adjacent tensors by contracting all the legs between them at once creates no self-edge, and the merged tensor has Hilbert norm at most the product of the two Hilbert norms. Consequently the full contraction is bounded in absolute value by $\prod_t\|C_t\|$.
\item[(ii)] In a connected component with at least three vertices, some adjacent pair $C_s,C_t$ shares a set of legs that is a nonempty proper subset of the legs of one of them, say $C_s$. Merging this pair gives a tensor of Hilbert norm at most the operator norm of that proper cut of $C_s$ times $\|C_t\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Every leg of the merged tensor is a leg of one of the two tensors that was not paired with the other. It was paired with a third tensor, so it is not paired with the merged tensor. Flatten each of the two tensors as a matrix from its shared legs to the rest. The merged tensor is the matrix product, and $\|XY\|_{\rm HS}\le\|X\|_{\rm op}\|Y\|_{\rm HS}\le\|X\|_{\rm HS}\|Y\|_{\rm HS}$. Repeating merges component by component leaves scalars bounded by the products of the norms.

(ii) If every adjacent pair exhausted the legs of both members, any vertex and a neighbour would have all their legs paired with each other and would form a component of two vertices. Hence some adjacent pair does not exhaust one member, $C_s$; its shared legs are nonempty since the pair is adjacent. Flattening $C_s$ along this proper cut, the same matrix product bound gives the claim with $\|X\|_{\rm op}$ the operator norm of the cut.
\end{proof}

For a bounded finite list of tensors $T^j$ assume:
\begin{itemize}
\item star norms bounded, no degree zero, and $\|(1-\cP)T^j\|_*=o(1)$;
\item degree-one coefficients and all proper cut operator norms tend uniformly to zero;
\item $\langle T^j,T^k\rangle_*\to\delta_{jk}$.
\end{itemize}
The list and the degrees stay bounded as $n$ grows. These conditions imply that all individual one-slot slices have norm $o(1)$. In particular they continue to hold after diagonal deletion, since changing a tensor by $o(1)$ in Hilbert norm changes any cut by $o(1)$.

\begin{lemma}[Evaluation]\label{lem:eval}
The $I(T^j)$ tend jointly in moments to independent standard normals. For every fixed multi-index $p$,
\begin{equation}\label{eq:11}
 \Bigl\|I\Bigl(\bigodot_j(T^j)^{\odot p_j}\Bigr)-\prod_j\He_{p_j}(I(T^j))\Bigr\|_{L^2}=o(1).
\end{equation}
More generally, no orthogonality assumption is needed for the first conclusion, with the limiting Gram in place of the identity.
\end{lemma}

\begin{proof}
\emph{Deletion.} Consider a fixed group of copies in one evaluation. Replace each copy by its own projection, which changes the product by $o(1)$ in star norm. The entries erased for a collision between a specified slot in $A$ and a specified slot in $B$ have squared norm in their unsymmetrized product bounded by
\begin{equation}\label{eq:collision}
 \sum_a\|\mathrm{slice}_aA\|^2\|\mathrm{slice}_aB\|^2\le\max_a\|\mathrm{slice}_aA\|^2\,\|B\|^2.
\end{equation}
Multiply by bounded squared norms for the other factors. For an ordered product $C=\bigotimes_{u=1}^rA^u$ of homogeneous components, partition the bad entries by the first colliding slot pair in lexicographic order. Pairs internal to factor $u$ cost at most $\|(1-\cP)A^u\|^2\prod_{v\ne u}\|A^v\|^2$ altogether. For a pair across $u,v$, the displayed estimate costs at most the largest squared one-slot slice of $A^u$ times $\prod_{w\ne u}\|A^w\|^2$. There are at most $\binom D2$ pairs at total degree $D$. Deletion commutes with every slot permutation, so averaging the permutations cannot increase the discarded Hilbert norm. Summing over the finitely many degree choices and restoring factorial weights therefore costs at most a fixed multiple of the sum of individual deletion norms and maximum slice sizes in norm.

In an ordered product, slicing a specified leg slices just its containing factor. The norm is that slice norm times the remaining norms. This bound survives permuting the legs and averaging. Equivalently $D_a(\bigodot_uA^u)=\sum_uD_aA^u\odot\bigodot_{v\ne u}A^v$. Thus each group has small maximum slice and bounded total squared slice mass by~\eqref{eq:derivenergy}. Projecting the group only erases entries in each slice. No small-cut estimate for an entire product is needed.

\emph{Replacement.} For any multilinear polynomial $F$ of degree at most $D$ in independent variables each having the bounded input law or the standard normal law, $\|F\|_{L^u}\le C_{D,u}\|F\|_{L^2}$ for fixed finite $u$. For even $u\ge2$ choose $C_u\ge1$ so that $\E|a+Xb|^u\le(a^2+C_ub^2)^{u/2}$ for either law. Scaling to $a=1$, the ratio $(\|1+Xb\|_u^2-1)/b^2$ is bounded near zero by centering and the binomial formula, and at infinity by the triangle inequality. The case $a=0$ is immediate. Condition on all but one input and take the $L^{u/2}$ triangle inequality. Induction bounds the squared norm by the sum of squared multilinear coefficients with weights $C_u^{\rm degree}$. This proves the claim, also for smaller exponents.

Take any fixed linear combination of evaluations of groups and single copies. At the label $a$ write it as $F_a+\xi_aG_a$. The squared $L^2$ norm of $G_a$ counts the squared multilinear coefficients using $a$, independently of which variables have already been replaced. It is bounded by a fixed constant times the sum of the squared slices at $a$. Its maximum tends to zero, and the sum over $a$ is bounded by $D$ times the squared norm of the original polynomial. In each ordinary moment, replacing one input by an independent normal cancels the terms of order zero, one and two in that input. For an integer moment $p\ge3$ and $k\ge3$ copies of the changed variable, independence factors out the bounded $k$th moment of that variable. H\"older's inequality with exponents $p/(p-k)$ and $p/k$ bounds the remaining expectation in absolute value by $\|F_a\|_p^{p-k}\|G_a\|_p^k\le C_p\|G_a\|_2^k$, omitting the first factor if $k=p$. This is at most $C'_p\|G_a\|_2^3$ by uniform boundedness. Summing costs $o(1)$. Mixed moments follow by taking coefficients of the polynomial in the combination parameters, equivalently by interpolating at finitely many fixed points.

\emph{Pairing.} With Gaussian labels a product of evaluations has one group per evaluation. Wick's formula follows by differentiating the Gaussian exponential moment. Internal pairs within a group vanish because that group's labels are distinct. First discard these pairings, then remove the coefficient projections in each surviving contraction. This costs $o(1)$ by the deletion estimate and Lemma~\ref{lem:merge}(i). More explicitly, at fixed degrees denote the allowed contraction by $\mathcal K$ and the ordered group tensors by $C_1,\ldots,C_r$. The difference of its projected and unprojected values is the sum over $j$ of
\[
 \mathcal K(\cP C_1,\ldots,\cP C_{j-1},(\cP-I)C_j,C_{j+1},\ldots,C_r).
\]
Its absolute value is at most $\sum_j\|(\cP-I)C_j\|\prod_{l\ne j}\|C_l\|$. There are boundedly many contractions. This order of operations never restores an internal pairing.

Expand each group into its individual copies. Permuting slots within a group permutes the full set of allowed pairings, so the symmetrization average introduces no multiplier. In the resulting pairing graph on copies, a component with at least three vertices has, by Lemma~\ref{lem:merge}(ii), adjacent copies whose shared slots exhaust at most one of them. Merge on those slots first. The proper cut of the partially used copy has operator norm $o(1)$, so the merged Hilbert norm is $o(1)$. Finish with Lemma~\ref{lem:merge}(i). A surviving two-copy component in degree $d$ has $d!$ matchings, and summing over $d$ gives the star inner product. There are no isolated positive-degree copies. Consequently joint moments are the Gaussian pairing moments with pairings internal to the same evaluation prohibited. Taking singleton groups proves the first assertion.

For~\eqref{eq:11} the mixed moments of groups are precisely those of products of multivariate Hermite polynomials. To see the combinatorics, give each group $g$ a vector of indeterminates $t_g$. For independent standard normals $Z$,
\[
 \E\prod_g\exp(t_g\cdot Z-\|t_g\|^2/2)=\exp\Bigl(\sum_{g<h}t_g\cdot t_h\Bigr).
\]
Taking the specified derivatives at zero counts exactly the allowed copy pairs, with the covariance of each pair given by its limiting Gram. Apply the resulting joint moment identity to the three terms of the squared difference in~\eqref{eq:11}, using singleton groups for the ordinary polynomial on the right. Their combination tends to zero.

\emph{Marked variant.} If a finite set of independent bounded standardized labels is retained as genuine random inputs, delete terms using these labels in all copies first. This costs $o(1)$ by the slice bound and the multilinear moment inequality. Adjoining distinct such labels to the group then multiplies its evaluation by the corresponding product, exactly. Restoring the removed terms in the ordinary polynomial costs $o(1)$ by H\"older's inequality. This proves the marked variant as well. The proof below avoids even that replacement by conditioning on the sites.
\end{proof}

\subsection{Reusing one mask}\label{sec:mask}
Let $U$ be real orthogonal satisfying~\eqref{eq:S}. The second bound in~\eqref{eq:S} enters only the leading Gram below. Let $M=U^\top\diag(\xi_a)U$ for independent standardized copies $\xi_a$ of a bounded random variable. Fix a finite set of site types with deterministic placements $m_i$ whose proportions converge to a probability law $\mu$. All randomness in the following lemma is in \emph{one} vector $\xi$.

\begin{lemma}[Orthogonal queries]\label{lem:query}
Let $Z_1,\ldots,Z_k$ be independent standard normals independent of $m\sim\mu$. Let $q_j=q_j(Z_{<j},m)$ be fixed polynomials per type, orthonormal in joint $L^2$ and orthogonal to every $Z_l$. Products and expectations of symbols use one shared type variable and the same independent Gaussian sequence. Put
\[
 a_i^j=\E_Zq_j(Z_{<j},m_i),\qquad d_i^{jl}=\E_Z[Z_lq_j(Z_{<j},m_i)]\quad(l<j).
\]
Assume
\begin{equation}\label{eq:21}
 \epsilon_n=n^{-1/2}+\max_j\|Ua^j\|_\infty/\sqrt n+\max_{l<j}\|U\diag(d^{jl})U^\top\|_{\max}\longrightarrow0.
\end{equation}
Here $\|\cdot\|_{\max}$ is the largest absolute entry, and empty maxima are zero. Then there exist surrogate vectors $z^j$ whose joint empirical law with the types converges in probability in moments to $(Z_1,\ldots,Z_k,m)$, and
\begin{equation}\label{eq:22}
 \E\|z^j-Mq_j(z^{<j},m)\|^2/n\to0.
\end{equation}
\end{lemma}

In particular the polynomial is evaluated \emph{on the surrogates}. No iteration of unbounded polynomials on small uncontrolled errors is claimed.

\sub{Construction} Expand each $q_j$ in multivariate probabilists' Hermite polynomials per type. Form $F_i^j$ by replacing each product $\prod_l\He_{p_l}$ by $\bigodot_l(T_i^l)^{\odot p_l}$. Set
\[
 Y_a^j=\sum_iU_{ai}F_i^j,\qquad T_i^j=\sum_aU_{ai}\,e_a\odot Y_a^j,\qquad z_i^j=I(T_i^j).
\]
Keep \emph{all} slots until evaluation. The operations are finite, and all degrees are bounded for the fixed list. Constants below may depend on the fixed list, its type coefficients, the row law and $K,L$. Write $\epsilon=\epsilon_n$. The following are deterministic estimates:
\begin{equation}\label{eq:23}
\begin{aligned}
 &\sup_i(\|T_i^j\|_*+\|F_i^j\|_*)\le C,\qquad \sum_a\|Y_a^j\|_*^2\le Cn,\qquad \max_a\|Y_a^j\|_*\le C\sqrt n\,\epsilon,\\
 &\sup_{\|x\|=1}\Bigl\|\sum_ix_iT_i^j\Bigr\|_*\le C\sqrt n\,\epsilon,\\
 &\text{all proper cuts and degree-one coefficients of }T_i^j\text{ have size at most }C\epsilon,\\
 &\sum_b\max_a\|D_bY_a^j\|_*^2\le Cn\epsilon^2.
\end{aligned}
\end{equation}
Only the deterministic bounds are quantitative here. No uniform rate for the Lipschitz class is claimed.

For the first three lines argue by induction. The \emph{synthesis norm} of a family $C_i$ is the norm of $x\mapsto\sum_ix_iC_i$. A product at site $i$ of previously constructed homogeneous components with at least one positive degree has synthesis norm $O(\sqrt n\,\epsilon)$. Before symmetrization, factor the map through $\sum_ix_ie_i^{\rm site}\otimes G_i$ for the bounded remaining factors $G_i$ and apply the synthesis operator of the selected positive factor to the site leg. Bounded type-dependent multipliers do not affect the estimate. Thus the positive degrees of $F$ have this bound, and the scalar component is exactly $a_i^j$. Applying $U$ proves the maximum bound on $Y$, using~\eqref{eq:21} for the scalar component. Orthogonality gives the total energy. In $T$, place $e_a$ in a designated first slot before symmetrizing. Before symmetrization the squared norm in each degree is at most $C\sum_aU_{ai}^2\|Y_a^j\|_*^2\le CK^2n^{-1}\sum_a\|Y_a^j\|_*^2$. To synthesize, first apply $U$ to $x$ and then adjoin the mutually orthogonal labels. This gives the claimed synthesis bound. Each degree-one coefficient is bounded by $K\max_a\|Y_a^j\|_*/\sqrt n\le CK\epsilon$.

For any proper cut, test the nonempty group $J$ away from the new slot against a unit tensor $y$. Before symmetrization, the squared output norm in the corresponding homogeneous degree is
\[
 \sum_aU_{ai}^2\|\langle Y_a^j,y\rangle_J\|^2\le(K^2/n)\sum_{i'}\|\langle F_{i'}^j,y\rangle_J\|^2.
\]
If $J$ splits a factor, its proper cut bound times the other bounded norms gives $O(\epsilon)$ in norm, since the product cut before permutations is a tensor product of operators. Otherwise $J$ comprises whole factors, whose synthesis bound by duality gives a sum of squares $O(n\epsilon^2)$, with the remaining factors bounded. Finitely many terms and permutations suffice. This includes the start with $F_i^1$ scalar, so $T_i^1$ is linear. All individual slices of $T$ are therefore $O(\epsilon)$.

\sub{The reused-label estimate} For each earlier $l$ let $G_i^{jl}$ be the formal derivative of $F_i^j$ in the tensor argument $T_i^l$. Its scalar component is exactly $d_i^{jl}$, and its positive degrees satisfy the synthesis estimate. Therefore
\[
 B_{ac}^{jl}=\sum_iU_{ai}U_{ci}G_i^{jl},\qquad\|B_{ac}^{jl}\|_*\le C\epsilon,
\]
by~\eqref{eq:21} on the scalar part and synthesis on the positive degrees, since $\sum_iU_{ai}^2U_{ci}^2\le K^2/n$. (The derivative tensors $B^{jl}_{ac}$ are not to be confused with the entry squares $B_{ai}$.) The formal chain rule gives
\[
 D_bY_a^j=\sum_{l<j}\Bigl(B_{ab}^{jl}\odot Y_b^l+\sum_cB_{ac}^{jl}\odot e_c\odot D_bY_c^l\Bigr).
\]
In the sum over $c$, place $e_c$ first, even if the other factors already contain $c$. The unsymmetrized terms are orthogonal in that slot. The squared norm after symmetrizing is at most $C\epsilon^2\sum_c\|D_bY_c^l\|_*^2$. The first term costs $C\epsilon^2\|Y_b^l\|_*^2$. The bounds are uniform in $a$ \emph{before} summing over $b$. The derivative energy identity~\eqref{eq:derivenergy} and total energy prove the last line of~\eqref{eq:23}, without recursively taking maxima or treating any occurrence of $\xi$ as fresh.

\sub{Collision errors} For each $j$,
\begin{equation}\label{eq:24}
 n^{-1}\sum_i\bigl\{\|(1-\cP)F_i^j\|_*^2+\|(1-\cP)T_i^j\|_*^2\bigr\}\le C\epsilon^2.
\end{equation}
Write $\Delta A=(1-\cP)A$. Start with scalar $F^1$, for which $\Delta F^1=0$, and assume~\eqref{eq:24} for all indices below $j$. The bad entries fall into the following cases; in each, homogeneous degrees are chosen first and tensors are unsymmetrized, the last step being symmetrization, which does not increase deletion errors because $\cP$ commutes with slot permutations.
\begin{enumerate}
\item[(a)] \emph{Entries of $F_i^j$.} A term of $F_i^j$ is a product of copies of earlier $T_i^l$ with bounded coefficients. Partition its bad entries by the first colliding slot pair, as in the proof of Lemma~\ref{lem:eval}.
\begin{enumerate}
\item[(a1)] \emph{Collision inside one copy of $T_i^l$.} These entries cost at most $\|\Delta T_i^l\|_*^2$ times a bounded product of the other squared norms, hence at most $C\|\Delta T_i^l\|_*^2$ by the first line of~\eqref{eq:23}.
\item[(a2)] \emph{Collision between specified slots of two different copies.} By~\eqref{eq:collision} these entries cost at most the largest squared one-slot slice of one copy times the squared norms of the others, hence $O(\epsilon^2)$, since all slices of $T$ are $O(\epsilon)$.
\end{enumerate}
There are at most $\binom D2$ slot pairs and finitely many terms, so
\[
 \|\Delta F_i^j\|_*^2\le C\Bigl(\epsilon^2+\sum_{l<j}\|\Delta T_i^l\|_*^2\Bigr).
\]
Averaging over $i$ and using the induction hypothesis gives the $F$ part of~\eqref{eq:24}.
\item[(b)] \emph{Entries of $Y_a^j$.} Deletion acts on tensor indices only, so $\Delta Y_a^j=\sum_iU_{ai}\Delta F_i^j$, and Parseval gives $\sum_a\|\Delta Y_a^j\|_*^2=\sum_i\|\Delta F_i^j\|_*^2$.
\item[(c)] \emph{Entries of $e_a\otimes Y_a^j$, with the new label in the first slot.} An entry with labels $(a,b_1,\ldots,b_d)$ is bad exactly in one of two cases.
\begin{enumerate}
\item[(c1)] \emph{Inherited collision:} the old labels $b_1,\ldots,b_d$ contain a repetition. These are the entries of $e_a\otimes\Delta Y_a^j$, of squared norm $\|\Delta Y_a^j\|^2$ in each degree.
\item[(c2)] \emph{Collision with the new label:} the old labels are distinct and some $b_k=a$. By a union over the $d$ old slots and symmetry of $Y_a^j$, their squared norm in degree $d$ is at most $d\,\|\mathrm{slice}_aY^j_{a,d}\|^2$. Since $D_aY^j_{a,d}$ is $d$ times this slice, after restoring factorial weights this is at most $(d+1)\|D_aY^j_{a,d}\|_*^2$.
\end{enumerate}
With fixed degree factors, $\|\Delta(e_a\otimes Y_a^j)\|_*^2\le C(\|\Delta Y_a^j\|_*^2+\|D_aY_a^j\|_*^2)$.
\item[(d)] \emph{Entries of $T_i^j$.} The pieces $U_{ai}\,\Delta(e_a\otimes Y_a^j)$ for different $a$ are orthogonal in the first leg before symmetrization. Since $\sum_iU_{ai}^2=1$,
\[
 \frac1n\sum_i\|\Delta T_i^j\|_*^2\le\frac Cn\sum_a\bigl(\|\Delta Y_a^j\|_*^2+\|D_aY_a^j\|_*^2\bigr).
\]
By (b) and (a) the first sum is $O(n\epsilon^2)$. The second is at most $\sum_b\max_a\|D_bY_a^j\|_*^2\le Cn\epsilon^2$ by the last line of~\eqref{eq:23}. This closes the induction.
\end{enumerate}

\begin{remarkx}[A worked case]\label{rem:worked}
Take $j=2$ with a term $F_i^2=T_i^1\odot T_i^1$, as for $q_2$ proportional to $\He_2(Z_1)$, where $T_i^1=\sum_aU_{ai}Y_a^1e_a$ and $Y_a^1=(Ua^1)_a$ is scalar, so $|Y_a^1|\le\sqrt n\,\epsilon$ by~\eqref{eq:21} and $\sum_a(Y_a^1)^2=\|a^1\|^2\le Cn$. Case (a1) is empty. Case (a2) is $\Delta F_i^2=\sum_aB_{ai}(Y_a^1)^2e_a\otimes e_a$, of squared norm at most $\max_aB_{ai}(Y_a^1)^2\sum_aB_{ai}(Y_a^1)^2\le K^2\epsilon^2\cdot CK^2$. In $T_i^2=\sum_bU_{bi}e_b\odot Y_b^2$, case (c1) is $\Delta Y_b^2$, whose energy over $b$ equals that of $\Delta F^2$ by (b). Case (c2) is governed by the slice of $Y_b^2$ at $b$, which is proportional to $Y_b^1\sum_c(\sum_iB_{bi}U_{ci})Y_c^1e_c$. Its energy over $b$ is at most $\max_c(Y_c^1)^2\sum_b(Y_b^1)^2\|B_{b\cdot}\|_2^2\le n\epsilon^2\cdot Cn\cdot K^2/n$. Then (d) gives $n^{-1}\sum_i\|\Delta T_i^2\|_*^2=O(\epsilon^2)$.
\end{remarkx}

\sub{Grams} For any times $j,l$, the adjoint identity gives exactly
\begin{equation}\label{eq:25}
 \langle T_i^j,T_i^l\rangle_*=\sum_aB_{ai}\langle Y_a^j,Y_a^l\rangle_*+\sum_{a,b}U_{ai}U_{bi}E_{ab},\qquad E_{ab}=\langle D_bY_a^j,D_aY_b^l\rangle_*.
\end{equation}

\emph{Leading term.} Write $y_a=\langle Y_a^j,Y_a^l\rangle_*$. Its average equals $\bar y=n^{-1}\sum_k\langle F_k^j,F_k^l\rangle_*$ by orthogonality. The deterministic energy and maximum bounds in~\eqref{eq:23} give
\[
 \|y\|_2\le\max_a\|Y_a^j\|_*\Bigl(\sum_a\|Y_a^l\|_*^2\Bigr)^{1/2}\le Cn\epsilon.
\]
Thus
\begin{equation}\label{eq:25a}
 \|B^\top y-\bar y\one\|_{1,n}\le\|B^\top y-\bar y\one\|_{2,n}\le\frac Ln\|y\|_2\le CL\epsilon.
\end{equation}
This bound includes fixed type placements satisfying~\eqref{eq:21}. For $L=0$ the leading term is constant exactly.

\emph{Crossed term.} Its average \emph{absolute} value is at most
\[
 n^{-1}\sum_a\Bigl(\sum_bE_{ab}^2\Bigr)^{1/2}\le n^{-1}\Bigl(\sum_{a,b}\|D_bY_a^j\|_*^2\Bigr)^{1/2}\Bigl(\sum_a\max_b\|D_aY_b^l\|_*^2\Bigr)^{1/2}\le C\epsilon.
\]
The first inequality uses the Cauchy--Schwarz inequality over sites separately for each $a$ and row orthogonality. This is where estimating only $D_aY_a$ would be insufficient. For two different sites the cross Gram has squared Frobenius norm at most $Cn^2\epsilon^2$ even with its diagonal included, by one synthesis norm and one Hilbert--Schmidt norm. Thus a typical pair has negligible cross Grams.

\sub{Identifying the law}
\emph{Selection lemma.} On finite sets $I_n$ with uniform measure let $e_{n,i}\ge0$ have average $a_n\to0$. If $|h_{n,i}|\le C$ and $h_{n,i_n}\to0$ along every subsequence of indices with $e_{n,i_n}\to0$, then $\operatorname{avg}_i|h_{n,i}|\to0$. Indeed outside $\{e_{n,i}\le\sqrt{a_n}+1/n\}$ the fraction is at most $\sqrt{a_n}$, and inside, any failure of uniform convergence would furnish a violating subsequence. Use sums of finitely many nonnegative errors, and pass to a constant type on a further subsequence if needed. The statement also applies to ordered pairs of sites, with both marginal errors and the absolute cross Grams added.

Induct on $j$. In the preceding list the same-site star Grams converge in average absolute error to the identity. By~\eqref{eq:24} and Lemma~\ref{lem:eval} at a typical site, jointly in the old list,
\[
 n^{-1}\sum_i\E|I(F_i^j)-q_j(z_i^{<j},m_i)|^2=o(1).
\]
For the first step this is exact. Apply the selection lemma to the sum of all previous absolute same-site Gram discrepancies and deletion norms. Its average vanishes by induction and~\eqref{eq:24}. The local error is uniformly bounded by the moment bound in the proof of Lemma~\ref{lem:eval}. Further, for $l\le j$, along every good sequence the isometry, deletion of the input tensors,~\eqref{eq:11} and joint moments give
\[
 \langle F_i^j,F_i^l\rangle_*=\E_Z[q_j(Z,m_i)q_l(Z,m_i)]+o(1).
\]
Include the two input deletion norms in the selection errors. The discrepancy vanishes in average absolute value even for a list containing types of vanishing frequency. Taking the type average and using~\eqref{eq:25a} identifies the leading term with $\E q_jq_l$ in average absolute error. Thus the enlarged Grams converge to the identity in average absolute error. Lemma~\ref{lem:eval} now applies to the enlarged list and also to two typical sites jointly, whose limiting Gaussian coordinates are independent by the cross Gram bound. Testing by type and a polynomial then gives convergence of the expectation and vanishing variance of its empirical average. This closes the induction. In particular moment determinacy of a Gaussian with finite types gives weak convergence in probability (pass to almost surely convergent subsequences of all moments), and higher moments permit continuous tests of polynomial growth.

Finally $\xi_aI(Y_a^j)-I(e_a\odot Y_a^j)$ is exactly $\xi_a$ times the terms of $I(Y_a^j)$ already using $a$. By the isometry and the bounded multiplier its squared expectation is at most $C\|D_aY_a^j\|_*^2$. Orthogonality,~\eqref{eq:23} and the local input comparison above give~\eqref{eq:22}. In particular no high-moment bound on the \emph{actual} iterates of an unbounded polynomial is used. \qed

\section{Fixed computations and the Haar comparison}\label{sec:computations}

Write $P=U^\top RU$, with $U$ real orthogonal satisfying~\eqref{eq:S} and $R$ diagonal with independent Bernoulli row indicators of mean $\delta$. This includes the orthonormal DCT-II and normalized real Hadamard matrices with arbitrary column signs; the one-row application in Section~\ref{sec:onerow} stays restricted to normalized real Hadamard matrices. Let
\[
 M=(P-\delta I)/\sqrt{\delta(1-\delta)},\qquad M^2=I+\kappa M,\qquad \kappa=(1-2\delta)/\sqrt{\delta(1-\delta)}.
\]
Use the same normalization for a Haar orthogonal projection of deterministic rank $m_n$ with $m_n/n\to\delta\in(0,1)$.

\subsection{Deterministic versus random site marks}\label{sec:marks}
For i.i.d.\ finite site marks independent of the rows, conditioning on them delivers~\eqref{eq:21} almost surely when $\|U\one\|_\infty/\sqrt n\to0$. Indeed the expectation of each constant array is constant on sites, and each expected first coefficient vanishes by orthogonality to $Z_l$. Centered entries of the two tests are sums with bounded independent factors and weights $U_{ai}/\sqrt n$ and $U_{ai}U_{ci}$ respectively. The respective sums of squared weights are $1/n$ and at most $K^2/n$, since $\sum_iU_{ai}^2U_{ci}^2\le\|U_{a,:}\|_\infty^2\sum_iU_{ci}^2$. The exponential Markov inequality applied to independent bounded centered variables (or Hoeffding's inequality) and a union bound over $O(n^2)$ pairs give $O(\sqrt{\log n/n})$ almost surely for every fixed list. Type frequencies converge by the same argument. The conditional conclusions therefore pass to joint probability. Convergence in probability of the tests suffices, by subsequences.

For the Hadamard one-row proof we also keep a deterministic mark $w_i$ in a fixed finite set, with limiting type law $W$, independent in the limit of the i.i.d.\ site mark $s$. For each orthogonal query $q$ used in Lemma~\ref{lem:query} it suffices that
\begin{equation}\label{eq:31}
 \|U(\E_{Z,s}q(Z,s,w_i))_i\|_\infty=o(\sqrt n),\qquad \E_{Z,s}Z_lq(Z,s,w)=0\quad\text{at every mark }w.
\end{equation}
The same concentration after subtracting the displayed means proves the tests. If only a uniform support of size $k_n/n\to\rho$ is needed, the corresponding site averages can alternatively be taken by sampling without replacement. Below we use Bernoulli supports and monotone transfer for recovery.

\subsection{Direct Haar query lemma}\label{sec:haar}
For the same orthonormal queries $q_j$ as in Lemma~\ref{lem:query}, with independent Gaussian symbols $Z_j$ and finite site marks, the conclusions of that lemma hold for Haar $M$. The placement may be deterministic with convergent frequencies, and no transform tests are required. Here the conclusion means qualitative empirical moment convergence and~\eqref{eq:22}; there is no rate assertion for arbitrary rank convergence. The proof reveals images successively. This removes the dependence of this step on a theorem about general first-order methods.

Generate a projection of rank $m_n$ by deferred decisions. Given its action on previous query vectors $x_l$, it is known on
\[
 \mathcal L=\operatorname{span}\{x_l,Px_l:l<j\}=\operatorname{span}\{x_l,Mx_l:l<j\}.
\]
The space $\mathcal L$ reduces $P$. Conditional on the history, the remaining projection is uniform on $\mathcal L^\perp$ with the remaining rank. For the first step this is the definition. At any step with nonzero perpendicular input, let $e$ be its unit direction, $N$ the remaining dimension and $d$ the remaining rank. For $0<d<N$ the image is
\[
 Pe=\mathsf Be+\sqrt{\mathsf B(1-\mathsf B)}\,v,\qquad \mathsf B\stackrel d=\frac{\chi_d^2}{\chi_d^2+\chi_{N-d}^2},
\]
where the two sums of squares are independent. This follows by rotating $e$ uniformly, using a normalized Gaussian, and using $\|Pe\|^2=\langle e,Pe\rangle$. Conditional on $\mathsf B$ the unit vector $v$ is uniform perpendicular to $e$ in the remaining space by rotation invariance. The plane of $e$ and $v$ is now fixed, since $Pv=\sqrt{\mathsf B(1-\mathsf B)}\,e+(1-\mathsf B)v$. Invariance under all rotations fixing that plane gives the uniform remaining projection, by uniqueness of the invariant probability on a Grassmannian (average any bounded continuous test over the orthogonal group). These conditional laws also give a generative construction, avoiding conditioning on individual events of probability zero. For a zero perpendicular input no information is revealed. Only a bounded number of dimensions can be used, so the ranks are interior at large $n$.

At step $j$ take a fresh vector $z^j$ of i.i.d.\ standard normals independent of the exposed history, and use its normalized projection onto $(\mathcal L+\R e)^\perp$ as $v$. Draw $\mathsf B$ independently. Conditional on the revealed action, the discarded Gaussian coordinates and length carry no information about the still uniform projection, so the construction may use those data in future queries. More formally, the updated conditional law given \emph{all} fresh randomness is taken uniform on the remaining complement, and integrating these fresh draws recovers the previous conditional law. In particular the final $P$ has the required Haar marginal conditional on the marks.

Set $x_j=q_j(z^{<j},m)$ with these Gaussian vectors. Their empirical moments converge by independent sampling across sites. Inductively $Mx_l=z^l+o_{\PP}(1)$ in normalized norm. The normalized Gram of the list $x_l,Mx_l$ tends to the identity, because the $q$'s are orthonormal and orthogonal to every Gaussian coordinate. The current $x_j$ has normalized norm tending to one and normalized inner products with the old list tending to zero. Hence $\|\Pi_{\mathcal L}x_j\|_\nn=o_{\PP}(1)$, which justifies using the nonzero perpendicular construction with high probability. The discarded part of $z^j$ has bounded expected squared norm, and $\|z^j\|_\nn\to1$. Since $\mathsf B\to\delta$ in probability and $\|M\|=O_\delta(1)$, the image formula gives
\[
 \|Mx_j-z^j\|_\nn\to0\quad\text{in probability}.
\]
In fact the squared errors converge in mean by bounded higher normalized moments of $x_j,z^j$. This proves the comparison. It uses only convergence in normalized norm for old $M$-images, never their higher moments.

\subsection{A common symbolic calculation}\label{sec:symbolic}
Consider a fixed computation, as defined before Theorem~\ref{thm:B}: i.i.d.\ site data independent of the projection, common coordinatewise globally Lipschitz maps of the data and previous outputs, and repeated multiplication by $P$, with maps, data law and depth fixed independently of $n$.

First take finite site data. Track symbolic polynomials in the data types and independent standard normal variables, introducing a variable only for a genuinely new direction. Store the earlier queries $q_1,\ldots,q_j$ orthonormal and orthogonal to all Gaussian symbols. When asked to multiply a local polynomial $p$ by $M$, decompose in the limiting $L^2$
\[
 p=\sum_la_lq_l+\sum_lb_lZ_l+r\,q_{j+1},\qquad r\ge0.
\]
The two old lists are jointly orthonormal. Normalize the perpendicular residual if it is nonzero. If it vanishes, omit the last term and create no symbol. The new query is polynomial, independent of the new Gaussian symbol and orthogonal to all old ones. The symbolic answer is
\begin{equation}\label{eq:32}
 \sum_la_lZ_l+\sum_lb_l(q_l+\kappa Z_l)+rZ_{j+1}.
\end{equation}
Indeed $Mq_l\simeq z^l$ and $Mz^l\simeq q_l+\kappa z^l$ in normalized norm by boundedness and the exact quadratic identity. Any polynomial equality valid only in limiting $L^2$ costs vanishing normalized error by empirical moment convergence. This handles singular query histories without inverses approaching singularity. Apply~\eqref{eq:32} by linearity to $P$. All choices of coefficients and the finite list of queries can be made before sampling.

At a Lipschitz operation, approximate its value on previously stored symbolic polynomials in Gaussian-type $L^2$ by another polynomial to a prescribed tolerance. Polynomials are dense here. For instance a function orthogonal to all polynomials against a finite-dimensional Gaussian gives a signed measure with entire Laplace transform by the Cauchy--Schwarz inequality, all derivatives zero at zero, and hence zero Fourier transform. Apply this separately by type. For a fixed list the same error holds asymptotically on surrogate coordinates by empirical moments and continuity with polynomial growth. Compare to the actual computation by inserting the original Lipschitz map at the surrogate inputs. Only Lipschitz constants of the \emph{original} local maps and bounded linear operator norms propagate earlier errors. At each step add just the chosen tolerance and a vanishing term. No exact iterate of an approximating polynomial is required.

For any tolerance this gives a common approximating law in the two ensembles, with joint empirical $W_2$ discrepancy at most a fixed multiple of the tolerance plus $o_{\PP}(1)$, using the site pairing as a coupling. These deterministic approximating laws are Cauchy by triangle inequalities through the actual empirical laws (one may use just the Haar ensemble). Completeness yields a common limit. General marks follow by finite quantization in $L^2$, the empirical law of large numbers and the same Lipschitz propagation. This comparison proves existence and Haar identification with no random column signs introduced.

For uniform fixed row counts, couple Bernoulli sampling by adding or removing the required number uniformly from the missing or present pool. Conditional on the original mask and marks the old query $x$ is fixed. Orthogonality bounds $\E[\|(P_{\rm new}-P_{\rm old})x\|_\nn^2\mid{\rm old}]$ by the changed fraction of the relevant pool times $\|x\|_\nn^2$. The fraction tends to zero and old normalized norms are tight. Conditional Markov on bounded events and insertion of the new projector on each old query give the assertion by induction. No operator-norm convergence of the projectors is used.

\subsection{Converse and a calibrated specialization}\label{sec:calibrated}
For $v=U\one/\sqrt n$ the empirical mean of $P\one$ is $\sum_aR_{aa}v_a^2$. The Haar model gives limit $\delta$ by the chi-square calculation. For Bernoulli sampling its variance is $\delta(1-\delta)\sum_av_a^4$. For $m$ fixed rows it is
\[
 (m/n)(1-m/n)\frac{n\sum_av_a^4-1}{n-1}
\]
by the two inclusion probabilities $m/n$ and $m(m-1)/(n(n-1))$. The statistic lies in $[0,1]$. Thus convergence in probability forces the variance to vanish, which is equivalent to $\max_a|v_a|\to0$ since $\sum_av_a^2=1$. A single empirical mean detects necessity for the entire computation class. Together with Sections~\ref{sec:marks}--\ref{sec:symbolic} and Lemma~\ref{lem:query}, this proves Theorem~\ref{thm:B}(i).

We next give the calibrated recursion needed for recovery, including a deterministic exceptional sign mark. Use a bounded two-point standardized row law in $M$ as in Section~\ref{sec:mask}, or its negative. Suppose
\[
 z^t=MF_t(z^{t-1},s,w),\qquad \E F_t(Z,s,W)^2=1,\qquad \E_{Z,s}ZF_t(Z,s,w)=0
\]
at each $w$, with the first function ignoring the Gaussian argument. Here $s$ is an independent Bernoulli support bit, $W$ the limiting finite deterministic site mark, and $Z$ standard normal independent of both. The functions are Lipschitz in the scalar argument separately at each type. Assume $\|U(\E_{Z,s}F_t(Z,s,w_i))_i\|_\infty=o(\sqrt n)$. At each fixed horizon the limiting empirical trajectory is centered Gaussian independent of $(s,W)$, with unit variances and
\begin{equation}\label{eq:33}
 \E Z^tZ^u=\E[F_t(Z^{t-1},s,W)F_u(Z^{u-1},s,W)].
\end{equation}
Here the bit and the mark are shared on the right. The Gram recursion extends positive semidefinitely by successive isometric embedding of the input span, preserving old vectors.

For polynomials, the symbolic inputs are orthogonal to \emph{every} earlier Gaussian symbol at each $w$ after averaging $s$, by Gaussian linear regression on the single previous standard normal. Orthogonalize the successive inputs against the old $q$'s only. By induction each input and each normalized nonzero residual satisfies~\eqref{eq:31} by linearity. Its symbolic output is just the same linear combination of the independent Gaussian symbols. This gives~\eqref{eq:33} without the quadratic relation. For Lipschitz functions truncate the scalar Hermite expansion at degree at least one at each type, retaining constants and linear terms, then rescale by one common factor per time tending to one, for the prescribed second moment. This preserves the tests. Compare to the resulting surrogate as in Section~\ref{sec:symbolic}, always using the original Lipschitz maps to transport errors. Covariances converge by induction, the Cauchy--Schwarz inequality at the fixed normal marginals and continuity of Gaussian expectations of Lipschitz functions under covariance convergence, including singular limits (couple by the positive square root). There is no growing-depth assertion.

For exactly flat $U$, when $w_i=\sqrt nU_{0i}$ and all correlations except that of row $0$ vanish uniformly, a two-valued array $a(w_i)$ is a linear combination of $\one$ and $w$. Off row $0$ its normalized transform is therefore small. At row $0$ it tends to $\E Wa(W)$. Hence the mean test in this case reduces to $\E WF_t=0$. One prescribed status of that row in a Bernoulli mask preserves all probability limits, by division by its positive probability. This is used only after proving the empirical statement with the unconditioned mask.

\begin{remarkx}[A two-step counterexample to averaging the derivative too soon]\label{rem:twostep}
With deterministic site data, orthogonality of the query to the old Gaussian in the overall limiting law alone does not suffice. Write $n=2^{2d}$, index sites as $i=(x,y)$ with $x,y$ in two binary $d$-spaces, let $F$ be the normalized Walsh matrix, $v_i=(-1)^{x\cdot y}$ and $U=F\diag(v)$. Summing over $y$ first gives $|(Fv)_a|=1$ for every $a$; in particular $U$ is diffuse. Fix a nonzero binary frequency $t$ and a deterministic mark $\chi_i=(-1)^{t\cdot i}$. Write $\mathcal J=\diag(\chi)$ and $\mathcal T$ for frequency translation by $t$. Then $U\mathcal JU^\top=\mathcal T$.

Take $q_1=(1+\chi)/\sqrt2$ and $q_2=\chi Z_1$. They are orthonormal and globally orthogonal to the output Gaussian symbols in the sense of Lemma~\ref{lem:query}. The mean tests hold, since $Uq_1=(I+\mathcal T)Fv/\sqrt2$ is bounded and the second mean vanishes. But the linear coefficient of the second query is $\chi$, giving the matrix $\mathcal T$ of maximum entry one. For the same $M=U^\top\diag(\xi)U$ at each step the actual second vector is
\[
 M\mathcal JMq_1=U^\top\diag(\xi)\,\mathcal T\diag(\xi)\,Uq_1.
\]
In frequency coordinates its entries are $\xi_a\xi_{a+t}(Uq_1)_a$, invariant under translation by $t$. Thus this vector is exactly zero on every site with $\chi_i=-1$, for \emph{every} realization. The independent standard normal prediction would put second moment one on that half, and fails even weakly, by a bounded continuous test on that type. For linear updates normalized errors propagate by bounded operators, so no surrogate with~\eqref{eq:22} and the predicted law can hide this discrepancy.

In the calibrated theorem the derivative vanishes separately after averaging the independent support bit at each deterministic mark. In the general computation theorem the site data are i.i.d.\ and independent of the mask, and concentration controls the entire matrix of derivative coefficients. The counterexample violates precisely this safeguard. It is not a counterexample to the stated theorems.
\end{remarkx}

\section{The spectral bound}\label{sec:gap}

The upper edge proved in this section is known. It was proved before this work by Jiang~\cite[Theorem~1.1]{Ji} for random restrictions of exactly flat unitary matrices, and by Jiang and Xu~\cite[Theorem~4.1]{JX}, who extend Jiang's walk counting to deterministic projections whose entries are within $Cn^{-1/2+\tau}$ of those of a scalar multiple of the identity, the scalar converging in $(0,1)$, in dimension $n$, for a small fixed $\tau>0$. Applied conditionally on the row mask, the theorem of Jiang and Xu already gives the bound of this section for entries bounded by $K/\sqrt n$, with a stronger tail. The proof below is self-contained, and it is the one our results use; it does not use these results. It is a specialized direct proof under the entry bound $K/\sqrt n$. Its chain decomposition and matching method follow Jiang and Xu~\cite[$\S$5]{JX}, and related unrestricted contractions appear in~\cite{Kl}. Here a cumulant expansion for two \emph{independent} selectors makes all vertex labels unrestricted. We prove only the needed upper bound, and no convergence in a free product is invoked.

\begin{proposition*}\label{prop:gap}
Let $H$ be real orthogonal with $|H_{ai}|\le K/\sqrt n$ for fixed $K$. Take independent diagonal selectors $E$ and $F$ with independent Bernoulli entries of respective means $p,q\in(0,1)$, $p+q<1$. Then, for each $\epsilon>0$ and $L>0$,
\begin{equation}\label{eq:41}
 \PP\{\|EHF\|^2>r_++\epsilon\}=O_{\epsilon,L}(n^{-L}),\qquad r_+=\bigl(\sqrt{p(1-q)}+\sqrt{q(1-p)}\bigr)^2<1.
\end{equation}
The estimate is uniform over rates in compact subsets of the indicated domain. Constants can depend on $K$.
\end{proposition*}

For the repair argument we use $E=I-R$, $F=S$, $p=1-b$, $q=\rho$. In particular $1-r_+=(\sqrt{b(1-\rho)}-\sqrt{(1-b)\rho})^2$.

\subsection{Reduction to one trace}
Write $G=HFH^\top$,
\[
 A=(E-pI)/\sqrt{p(1-p)},\qquad B=(G-qI)/\sqrt{q(1-q)}.
\]
For even $k=O(\log n)$ tending to infinity we show
\begin{equation}\label{eq:42}
 |\E\Tr((AB)^k)|\le(Ck)^C.
\end{equation}
In this section the trace is unnormalized and applied to the matrix power.

To see the implication, diagonalize $EGE$ on the range of $E$. For a unit eigenvector $x$ with eigenvalue $0<\lambda<1$, pair it with $(Gx-\lambda x)/\sqrt{\lambda(1-\lambda)}$. These pairs are orthonormal and span invariant planes on which $E$ is diagonal $(1,0)$ and $G$ has diagonal $(\lambda,1-\lambda)$ and positive off-diagonal entry $\sqrt{\lambda(1-\lambda)}$. The remaining space splits into common eigenspaces for the eigenvalues zero and one, and their orthogonal complement. On each plane $AB$ has determinant one and trace
\[
 (\lambda-p-q+2pq)/\sqrt{p(1-p)q(1-q)}.
\]
This equals $2$ at $\lambda=r_+$. Real eigenvalues give a nonnegative trace of an even power, and a complex pair contributes at least $-2$. On a common range $AB$ has eigenvalue $\sqrt{(1-p)(1-q)/(pq)}>1$. Thus $n+\Tr((AB)^k)\ge0$ always, and on the bad event it is at least $(1+c)^k$ for a fixed $c>0$, uniformly on compact rate sets. The good event concerns only the upper tail. Taking for $k$ a sufficiently large fixed multiple of $\log n$, rounded to an even integer, in~\eqref{eq:42} gives~\eqref{eq:41} by Markov's inequality. If the target exceeds one the bad event is empty.

\subsection{Unrestricted walks}
Expand the trace in the two bases. A term is a closed alternating walk
\[
 a_1,i_1,a_2,i_2,\ldots,a_k,i_k,a_1,
\]
with a factor $H$ for each step and one standardized selector for each of the $2k$ visits. For each color separately expand the expected selector product by cumulants. A partition block forces equality of its labels internally. \emph{Different blocks can have equal labels.} This follows by taking the coefficient of the product of distinct formal variables in the exponential of the log moment generating function. The logarithm is additive over independent input coordinates, so a mixed cumulant is zero unless all labels in its block coincide. A singleton vanishes and a pair costs exactly one. For order $d\ge3$ the absolute cumulant is at most $(Cd)^{Cd}$, by expanding $\log(1+z)$ through order $d$ and using the bounded moments of standardized Bernoulli entries on compact rate sets. This also follows from the partition formula with coefficients $(j-1)!$ for $j$ blocks.

Each pair of color partitions specifies one connected bipartite walk up to naming its vertices. There are $v$ blocks, each a vertex of degree twice its number of visits, counting edge multiplicities. Thus the minimum degree is four. Put $s=k-v\ge0$. The sum of degrees minus four per vertex is $4s$. Vertices of degree above four have total degree at most $12s$, as their degrees are even and at least six. The total cumulant cost is at most $(Ck)^{Cs}$. Write $h_{ai}=\sqrt nH_{ai}$. The sum over labels for this partition, before cumulants, equals
\begin{equation}\label{eq:43}
 n^{-s}\,\E_{\rm labels}\prod_{\rm steps}h_{ai}
\end{equation}
for independent uniform labels on the vertices. This normalization uses $2k$ steps, including both traversals of every doubled edge.

\subsection{Counting and estimating the walks}
Let $t$ count edges of multiplicity exactly one in the underlying simple graph. Mark the high-degree vertices and both endpoints of each edge of multiplicity different from two. The total degree of all marked vertices is $O(s+t+1)$. Indeed a degree-four vertex incident to a triple edge is incident to a single edge, and a degree-four vertex incident to a quadruple edge is adjacent to a high-degree vertex unless the whole graph consists of this one edge. If nothing was marked, mark the initial vertex. Every unmarked vertex now has two distinct neighbours, each joined by a doubled edge. Collapse maximal paths through unmarked vertices to chains between marked vertices, allowing return to the same marked vertex. Retain single, triple and higher edges individually with their multiplicities. The number of chains and the total multiplicity of the retained edges are $O(s+t+1)$.

Here are two details of the count.
\begin{itemize}
\item There are at most $(Ck)^{C(s+t+1)}$ descriptions of the marked graph with chain lengths and multiplicities. Label the marked vertices canonically, specify colors, list the endpoints of every chain and retained edge, and specify lengths or multiplicities. Internal vertices are named by their chain and position, and their colors are forced. These are lists of $O(s+t+1)$ integers of size $O(k)$.
\item A walk at an internal vertex of a chain either passes through on both visits or reverses on both visits, since each neighbouring edge is used twice in total. There cannot be two reversal vertices on one chain, since all traversals strictly between the cuts would then form a separate closed tour, including when the cuts are adjacent. The part outside contains a marked vertex. Thus one optional cut index specifies all interior movement. Rotate the starting time to a marked visit. List the departing edge or chain port at each marked visit in cyclic order, then record the original starting offset. Port choices distinguish the ends of a returning chain. These additional $O(s+t+1)$ integers determine the sequence of visited vertices and hence its two partitions. There is no extra factor for permuting identical parallel steps. This includes a doubled cycle with one artificial mark.
\end{itemize}

It remains to bound~\eqref{eq:43} without a factor exponential in $k$. First average the internal labels of each chain. A doubled step contributes $h_{ai}^2$, and the matrix of these values divided by $n$ is doubly stochastic with entries at most $K^2/n$. A chain of any positive length gives $n$ times an entry of a product of such stochastic matrices or their transposes. This is at most $K^2$, also when its endpoints coincide. Hence only $C_K^{C(s+t+1)}$ bounded factors remain.

Among the $t$ single edges discard those touching a high-degree vertex, at most $12s$. Select an induced matching among the remaining candidates in the \emph{compressed graph}, including adjacency via the chains. Every candidate endpoint still has at most four incident ports. After choosing one single edge, delete the candidates meeting either endpoint or any neighbour of the endpoints. At most ten vertices are involved, each incident to at most four candidates, including when a neighbour has high degree (then it has no candidates). This gives at least $(t-12s)_+/40$ selected edges. A chain joining the two endpoints of a selected single edge would couple their labels. To cover this possibility, \emph{split every chain of length at least two at one internal vertex}, keeping that vertex as a mark, before selecting the matching. No new candidate is created. The degree bound still holds, and a single edge had multiplicity exactly one in the original graph. Equivalently, average the two shorter chains separately while holding this extra label fixed.

Condition on all labels except the matched endpoints. The factors at a pair now have the form $f(a)h_{ai}g(i)$, all other interactions being unary or constant, and the pairs decouple. With uniform labels the operator norm of the kernel $h$ is $1/\sqrt n$, because the matrix acting on functions is $H/\sqrt n$. Thus
\[
 \Bigl|n^{-2}\sum_{a,i}f(a)h_{ai}g(i)\Bigr|\le n^{-1/2}\|f\|_\infty\|g\|_\infty.
\]
Products of all the sup bounds cost at most $C_K^{C(s+t+1)}$. This step would generally fail if distinct vertex labels were required.

Combining the estimates gives
\[
 |\E\Tr((AB)^k)|\le\sum_{s,t\ge0,\ s\le k,\ t\le2k}(Ck)^{C(s+t+1)}n^{-s-(t-12s)_+/80}.
\]
The exponent saved is at least $(s+t)/100$, by considering $t\le12s$ and its complement. At $k=O(\log n)$ a geometric sum proves~\eqref{eq:42}.

\subsection{Transfers}\label{sec:transfers}
For independent uniform fixed sizes use the Bernoulli laws at the exact size ratios and condition on both counts. Stirling's formula costs $O(n)$ in probability, absorbed by choosing $L$ larger. Prescribing the inclusion or omission of one row costs a bounded factor for an interior rate. No conditional independence between the prescribed row and the spectrum is required. More generally the same proof gives~\eqref{eq:41} for independent selectors with one mask of fixed size.

This argument uses independence between the two original selectors. It supplies no estimate for a support chosen after inspecting the sampled rows.

\section{Reserve repair}\label{sec:repair}

This section develops the independent row batches and clipping of Chen, Zhang, Ji, Dong and Liu~\cite[pp.~6--9]{CZJDL}. We additionally impose exact interpolation on a support whose density can be arbitrarily close to the initial sampling fraction.

\subsection{Setup and conclusion}
Let $H$ be a deterministic real orthogonal matrix of order $n$ with $|H_{ij}|\le K/\sqrt n$ for fixed $K$. Take independent diagonal Bernoulli masks $R,S$ with respective fixed probabilities $b,\rho$, where $0<\rho<b<1$. Put $P=H^\top RH$ and $Q=I-P$. Optionally replace $H$ by $HD$ throughout, where $D$ is a diagonal sign matrix. All good events below hold simultaneously over such sign choices, by diagonal conjugation. We keep writing $H$ for the matrix in use.

There is a fixed $c\in(0,1)$ such that with high probability
\begin{equation}\label{eq:51}
 \|SQS\|\le1-c.
\end{equation}
Indeed $\|SQS\|=\|(I-R)HS\|^2$. Apply Proposition~\ref{prop:gap} at $p=1-b$, $q=\rho$ with $\epsilon=(1-r_+)/2$, and take $c=(1-r_+)/2$. Alternatively one may invoke the diagonal model of the author's strong-freeness theorem~\cite[Corollary~3]{Kl}, with independent Bernoulli coordinates in each i.i.d.\ bounded pair; that corollary allows the two members of a pair to be dependent, and here they are independent.

Let $T$ interpolate data on the support into the row space and $L$ subtract the interpolant:
\[
 T=PS(SPS|_{\operatorname{ran}S})^{-1}S,\qquad L=I-T.
\]
The inverse is understood on the support. On~\eqref{eq:51}, $ST=S$, $SL=0$, $Lr=r$ whenever $Sr=0$, and $T,L$ have bounded norms depending only on $c$. We use the Euclidean operator norm unless specified.

\begin{lemma}[Repair]\label{lem:repair}
Make extra rows available by an independent Bernoulli mask of any fixed probability $\beta>0$. Fix $t>0$ and $\epsilon>0$. There is a $v_0>0$ independent of $n$ such that, on events of probability tending to one over $R,S$, the following holds. For any fixed $r$ with $Sr=0$ and $\|r\|_2^2\le nv_0$, with conditional probability at least $1-\epsilon$ over the reserve, there is a vector $u$ in the enlarged row space satisfying
\[
 Su=0,\qquad\|r-u\|_\infty\le t.
\]
\end{lemma}

The bound on the failure probability is uniform in the chosen vector. The vector must be chosen without the reserve; we do not claim that a single good reserve works for every vector. The lemma therefore applies to arbitrary errors depending on the initial rows, support, signs and any independent auxiliary data.

\subsection{A fourth moment bound for the interpolation map}
For $d\ge1$ put
\[
 L_d=I-P\sum_{\ell=0}^{d-1}S(QS)^\ell.
\]
On~\eqref{eq:51}, $\|L-L_d\|\le c^{-1}(1-c)^d$. We claim that, simultaneously for all $1\le d\le D_n=O((\log n)^{2/3})$ and all $j$, with high probability
\begin{equation}\label{eq:52}
 \sum_i|(L_dH^\top)_{ij}|^4\le\frac{(C(d+1))^{C(d+1)}}{n}.
\end{equation}
Here and below constants can increase from line to line. The claim needs the independent Bernoulli selectors and the entry bound $K/\sqrt n$. Conjugation by $D$ left-multiplies $L_dH^\top$ by $D$, so we remove $D$ for the proof.

\sub{Entry moments for short products} Consider one word of length $O(d+1)$ mapping a row-basis vector to the coordinate basis, alternating the transforms $H,H^\top$ with diagonal selectors $R,I-R,S,I-S$ in the appropriate bases. This includes each summand of $L_dH^\top$. Transforms are used only to change bases, so they alternate. For any fixed positive integer $p$ and any entry $Y$ of such a word,
\begin{equation}\label{eq:53}
 \E|Y|^{2p}\le n^{-p}(Cp(d+1))^{Cp(d+1)}.
\end{equation}
Expand each selector in its mean and centered part. Whenever adjacent inverse transforms cancel, combine consecutive diagonals in the same basis using the two-dimensional algebra of a Bernoulli variable. Equivalently, reduce the word from one end, keeping the basis $1,x-\E x$ in each diagonal algebra. Each multiplication by one selector or transform creates a bounded number of terms with bounded coefficients per term, using $(x-a)^2=a(1-a)+(1-2a)(x-a)$. This costs at most $C^{O(d+1)}$ in total absolute coefficients. A reduced word has $h\ge1$ transforms, with one centered diagonal at every internal visit and optional bounded endpoint factors. Remove the endpoint factors in absolute value \emph{before} expanding the moment, since both endpoints are fixed. For the $2p$ paths every internal random index must occur at least twice in its own basis or the expectation vanishes. Even a visit to the fixed numerical endpoint is governed by this rule after removal. There are at most $p(h-1)$ free internal labels. The partition count is at most $(2ph)^{2ph}$, and the transforms supply $(K/\sqrt n)^{2ph}$. This gives~\eqref{eq:53} by the triangle inequality in $L^{2p}$.

For $y=L_dH^\top e_j$, summing over its $d+1$ terms gives $\E\sum_iy_i^4\le(C(d+1))^{C(d+1)}/n$. To make this simultaneous over columns we next control fluctuations.

\sub{Concentration of a column's fourth powers} Fix $d,j$ and condition on either value of $R_{jj}$. For an input bit $s$ among the \emph{other} $2n-1$ independent bits let $y^{(s)}$ be the output with this bit flipped, and $w_s=y^{(s)}-y$. Write $W=[w_s]_s$ over these bits only. For any small fixed $\zeta>0$, outside a set of conditional probability $O(n^{-20})$,
\begin{equation}\label{eq:54}
 \|y\|_\infty\le n^{-1/2+\zeta},\qquad\|W\|\le n^{-1/2+\zeta}.
\end{equation}
For the first estimate use~\eqref{eq:53} with a fixed sufficiently large $p$ and absorb the factors $(Cp(d+1))^{O(p(d+1))}=n^{o(1)}$. For the second, telescope the difference of each word at every occurrence of the changed selector. Use the original factors to its left and the flipped factors to its right. For a given occurrence and mask type the matrix of all such changes has columns $\pm Be_sz_s$ with a common original left product $B$ of norm at most one, indexing here within that mask type. The scalar $z_s$ is the input at the changed location, computed on the flipped mask by the right product applied to $e_j$.

For an $S$ occurrence that product maps the row basis to the coordinate basis, so~\eqref{eq:53} applies. For an $R$ occurrence the right product maps the row basis to itself. It may have a large diagonal entry when $s=j$, which explains the conditioning. At $s\ne j$ the same proof of~\eqref{eq:53} works, since a term with no surviving transform is diagonal and vanishes there. Flipping a fixed bit and conditioning on $R_{jj}$ increase probabilities by at most a constant factor, because the probabilities are interior constants. In particular one first applies~\eqref{eq:53} unconditionally and then bounds the conditional moment by dividing by the probability of the conditioning event. A union bound over $s$ and all word positions with tolerance $\zeta/2$ proves the claimed operator bound for $W$, by summing the norms of $O((d+1)^2)$ products. The same bounded ratio gives the conditional mean estimate for $\sum_iy_i^4$. No concentration across the exceptional bit is needed.

Set $F=\sum_iy_i^4$ and write $\mu$ for its conditional mean. On the good event~\eqref{eq:54}, $\|y\|_2\le d+1$ and $\max_s\|w_s\|_2\le n^{-1/2+\zeta}$. Taylor expansion gives
\[
 \sum_s(F^{(s)}-F)^2\le C\|W\|^2\|y^{\circ3}\|_2^2+C\sum_s(\|y\|_\infty^2+\|w_s\|_2^2)^2\|w_s\|_2^4\le n^{-3+9\zeta}
\]
for large $n$. In detail, the first term is bounded by $Cn^{-1+2\zeta}n^{-2+4\zeta}(d+1)^2$, using $\|y^{\circ3}\|_2^2\le\|y\|_\infty^4\|y\|_2^2$. The second is at most $Cn(n^{-1+2\zeta})^4$. Thus the $9\zeta$ allowance absorbs constants and the power of $d+1$. Off the good event, $F,F^{(s)}\le(d+1)^4$ deterministically. The conditional Efron--Stein inequality gives $\E(F-\mu)^2\le Cn^{-3+9\zeta}$. Apply it again to $(F-\mu)^2$, using
\[
 \sum_s\bigl[(F^{(s)}-\mu)^2-(F-\mu)^2\bigr]^2\le8(F-\mu)^2\sum_s(F^{(s)}-F)^2+2\Bigl(\sum_s(F^{(s)}-F)^2\Bigr)^2.
\]
For clarity, the conditional variance bound follows by exposing the free independent bits in sequence and summing squared martingale increments. Jensen's inequality bounds each squared increment in expectation by the corresponding mean squared change on replacing the bit by an independent copy, itself bounded by the flip estimate. Applied to the centered square, the first term uses the good-event bound times the variance just proved, and the second uses its square. On the bad event a deterministic polynomial in $d$ times $O(n^2)$ is harmless at probability $O(n^{-20})$. This yields $\E(F-\mu)^4\le Cn^{-6+18\zeta}$, including the square of the variance. These expectations are conditional on either value of the exceptional bit. With $\zeta=1/100$, the probability of a deviation above $1/n$ is $O(n^{-2+18\zeta})$. A union over $j,d$ proves~\eqref{eq:52}.

\subsection{Geometrically smaller reserve batches}
Work on~\eqref{eq:51} and~\eqref{eq:52}. Take independent fresh row masks $R_j$ of rates $\alpha_j=\beta2^{-j}$, $1\le j\le J=\lceil(3\log n)^{1/3}\rceil$. Their union can be included in the independent reserve by coupling, since its coordinate probability is at most $\sum_j\alpha_j\le\beta$. Batches may overlap and are independent of the initial masks. Set $P_j=H^\top R_jH$. Starting at $r_0=r$, for each round use
\[
 u_j=L\alpha_j^{-1}P_jr_{j-1},\qquad e_j=r_{j-1}-u_j=L(I-\alpha_j^{-1}P_j)r_{j-1},\qquad r_j=e_j-\clip_{t_j}(e_j),\qquad t_j=t2^{-j-1}.
\]
Clipping truncates each coordinate to $[-t_j,t_j]$. Each $u_j$ is in the enlarged row space and zero on the support by the definition of $L$. Hence $Sr_j=0$ inductively. At the end $u=\sum_ju_j$ has error bounded by $t/2+\|r_J\|_2$ in maximum norm.

Here is the conditional estimate, with $x=r_{j-1}$ fixed given the past and $v=\|x\|_2^2/n$. Let $e'_j=L_d(I-\alpha_j^{-1}P_j)x$. The omitted tail satisfies
\[
 \|e_j-e'_j\|_2^2/n\le c^{-2}(1-c)^{2d}\alpha_j^{-2}v.
\]
Write $\mathcal U=L_dH^\top$ and $z=Hx$. Entry $i$ of $e'_j$ is a sum of independent centered multiples of $\mathcal U_{i\ell}z_\ell$, with multipliers bounded by $\alpha_j^{-1}$. Expanding its fourth moment leaves only pairs and fourth powers. Thus
\[
 \E_{j-1}\|e'_j\|_4^4\le C\alpha_j^{-4}\sum_i\Bigl(\sum_\ell\mathcal U_{i\ell}^2z_\ell^2\Bigr)^2\le C\alpha_j^{-4}\|z\|_2^4\max_\ell\sum_i\mathcal U_{i\ell}^4.
\]
The last step is Jensen's inequality with weights proportional to $z_\ell^2$. There is \emph{no} assumption that $Hx$ is spread out. The soft threshold map is $1$-Lipschitz, and $(|y|-t_j)_+^2\le|y|^4/t_j^2$. We get
\begin{equation}\label{eq:55}
 \E_{j-1}\|r_j\|_2^2/n\le2c^{-2}(1-c)^{2d}\alpha_j^{-2}v+C\alpha_j^{-4}t_j^{-2}(C(d+1))^{C(d+1)}v^2.
\end{equation}

Take $v_j=v_0\exp(-j^3)$ and $d_j=\lceil A(j+1)^2\rceil$. Choose $A$ fixed and sufficiently large that the linear term at $v=v_{j-1}$ divided by $v_j$ is at most $\epsilon2^{-j-1}$ for every $j\ge1$; this uses $j^3-(j-1)^3\le3j^2$. Choose the cutoff in~\eqref{eq:52} as $D_n=d_J$. The quadratic term at $v=v_{j-1}$ divided by $v_j$ is at most
\[
 v_0\exp\{-j^3+O_{A,c,K,\beta,t}((j+1)^2\log(j+2))\}.
\]
Choose $v_0$ fixed and small enough to make this at most $\epsilon2^{-j-1}$ for every $j$. All choices precede the limit in $n$. Conditional Markov at the first failed round and summation show $\|r_j\|_2^2\le nv_j$ through $J$ except with probability at most $\epsilon$. On success $\|r_J\|_2\le\sqrt{v_0}/n$, which proves Lemma~\ref{lem:repair} for large $n$.

\subsection{Conversion to exact interpolation}\label{sec:conversion}
Suppose a vector $w$ in the initial row space is within $\eta\sqrt n$ in Euclidean norm of some $g$ that equals a prescribed sign vector on $S$ and obeys $|g_i|\le1-2t$ elsewhere. Put $w'=w+T(g-w)$, so that $Sw'=Sg$ and $\|g-w'\|_2\le(1+c^{-1})\eta\sqrt n$. Apply Lemma~\ref{lem:repair} to $r=g-w'$ with $\eta\le\sqrt{v_0}/(1+c^{-1})$. Then $w'+u$ belongs to the enlarged row space, agrees exactly on $S$, and has absolute entries at most $1-t$ elsewhere. The same argument before rescaling applies to arbitrary prescribed values on $S$ and a fixed absolute error tolerance off $S$. The initial error and the tolerance determine applicability; there is no restriction on the comparison's absolute size. There is no estimate uniform in all initial errors after seeing the reserve. Taking an arbitrary fixed $\epsilon$ and then a sufficiently accurate initial approximation before letting $n$ grow suffices for a high-probability existence statement.

\subsection{Counts, an empty support and the quantifier order}\label{sec:counts}
For an exact support count $k$ one may take the Bernoulli rate $k/n\to\rho$ and condition on that count. The fourth centered moment estimate gives total failure $O(D_nn^{-1+18/100})=o(n^{-1/2})$, absorbing constants uniformly on compact interior rates, so Stirling's formula suffices. The independent reserve remains independent. We use a Bernoulli base and pad the union with the reserve for fixed final measurement counts. The spectral gap also admits both counts fixed, by the transfers of Section~\ref{sec:transfers}. A prescribed base row bit costs a bounded factor. Requiring a particular reserve bit to be absent costs at most $1/(1-\beta)$ on its failure bound. These transfers do not condition on the reserve's entire count.

If no interpolation is required, take $S=0$, $T=0$, $L=I$. There is no spectral input. The proof uses $\max_j\sum_i|H_{ji}|^4\le K^2/n$ directly, with zero tail in~\eqref{eq:55}. This variant applies to errors of kernel witnesses when the reserve is drawn from the pool used to build the unmeasured subspace.

\sub{Why the order matters} The following obstruction concerns the strictly stronger assertion that, with high probability over the reserve, every such residual can be repaired at once. Take Walsh matrices on $\mathbb F_2^d$, and let $\mathcal N$ be the set of frequencies absent from both base and reserve. For fixed $v_0,t>0$ choose a fixed power of two $l>(1-\rho)t^2/v_0$. For large $d$ partition the frequencies into cosets of a fixed subspace of size $l$. Each coset lies entirely in $\mathcal N$ independently with probability $[(1-b)(1-\beta)]^l>0$, so with high probability at least one survives. Select the first such coset without seeing $S$. The sum $x$ of its rows is supported on the annihilator of the subspace, of size $n/l$, with constant nonzero magnitude there by character orthogonality. Thus for $y=(I-S)x$,
\[
 \|y\|_1/(\sqrt n\|y\|_2)\longrightarrow\sqrt{(1-\rho)/l}<\sqrt{v_0}/t
\]
in probability. This also follows for a fixed support count by sampling without replacement. The adaptive residual $r=\sqrt{nv_0}\,y/\|y\|_2$ cannot be repaired: if $u$ is in the enlarged row space and $Su=0$, then $\langle u,y\rangle=\langle u,x\rangle=0$. The proposed maximum error would imply $\sqrt{nv_0}\|y\|_2\le t\|y\|_1$, a contradiction. Choosing $r$ after inspecting the reserve is essential to this example.

\section{Basis pursuit: the criterion and its converse}\label{sec:recovery}

Use the setting of Section~\ref{sec:setting}: $H$ satisfies~\eqref{eq:S}, $U=H\diag(\sigma)$, the target is positive on its random support $S$, and the measurement rows are taken from $U$. This section proves Theorem~\ref{thm:A} in this generality: the three statements of Theorem~\ref{thm:A}, with $\gamma_n=\|U\one\|_\infty/\sqrt n$, are equivalent along any such sequence as the order tends to infinity, for uniform or Bernoulli sampling. The conclusions apply simultaneously to all positive magnitudes on the sampled signed support. They are for the whole diagram; necessity at any one sparsity is not asserted. Sufficiency is proved in Sections~\ref{sec:geom}--\ref{sec:calib}, necessity in Section~\ref{sec:converse}, and Section~\ref{sec:benchmark} relates $\Delta$ to the Gaussian transition.

\subsection{Finite-dimensional geometry}\label{sec:geom}
Let $P$ project onto the measured row space. For any kernel direction $h$ the one-sided derivative of the objective is
\[
 D_S(h)=\sum_{i\in S}h_i+\sum_{i\notin S}|h_i|.
\]
Indeed for a sufficiently small positive step the support signs do not change. A negative derivative certifies strict improvement. A nonzero $h$ with zero derivative gives a competing point at exactly the same objective, precluding unique recovery whether or not the target minimizes. Conversely, strict positivity on all nonzero kernel directions gives uniqueness by convexity. If $SPS$ is injective on the support and a row vector $w$ in the measured span equals one on $S$ and has modulus at most $1-t$ elsewhere, then $D_S(h)\ge t\|(I-S)h\|_1$ by $\langle w,h\rangle=0$. Injectivity excludes the remaining nonzero directions.

\subsection{A fixed-time witness lemma}\label{sec:witness}
Use independent Bernoulli support bits $s$ at rate $\rho$ and a row pool of independent Bernoulli rate $\lambda\in(0,1)$ with projection $A$. This pool may consist of either measured or unmeasured rows. Put
\[
 N=A/\lambda-I,\qquad\omega=(1-\lambda)/\lambda.
\]
Suppose a scalar Lipschitz comparison $G(Z,s,w)$, possibly depending in the Hadamard application on the deterministic finite mark of Section~\ref{sec:marks}, satisfies
\[
 \E G'=\E ZG=\theta,\qquad\E G^2=\theta^2/(1-\lambda),\qquad\E(G')^2\le\theta,\qquad0<1-\theta<\lambda.
\]
Here $0<\theta<1$ and Gaussian derivatives are used. Require $\E_{Z,s}ZG=\theta$ at each deterministic mark and the mean test of Section~\ref{sec:calibrated} for $G/\theta-Z$. In the unmarked case the mean test follows from diffuseness. Set
\[
 f=G/\theta-Z,\qquad z^1=N(s-\rho)/\sqrt{\omega\rho(1-\rho)},\qquad z^{j+1}=Nf(z^j,s,w).
\]
The initial input has zero mean at every deterministic mark. We have $\E Zf=0$ at each $w$, $\E f^2=1/\omega$ and $\E(f')^2\le(1-\theta)/\theta$. Thus Section~\ref{sec:calibrated} with matrix $N/\sqrt\omega$ and input $\sqrt\omega f$ gives a limiting Gaussian trajectory with standard normal marginals independent of the site marks. For two standard normals $X,Y$ of correlation $c$, with shared independent marks, the Hermite expansion gives
\[
 \E|f(X)-f(Y)|^2\le\E(f')^2\,\E|X-Y|^2.
\]
Indeed the squared orthonormal coefficient at degree $l$ is weighted by $2(1-c^l)\le2l(1-c)$. The identity for derivative energy follows by Gaussian integration by parts against each Hermite polynomial and Parseval, valid for Lipschitz functions by absolute continuity. Consequently consecutive squared differences in the limiting trajectory contract, from at most four, by the fixed factor $\omega(1-\theta)/\theta<1$.

The exact vector
\[
 y^j=\theta Af(z^j,s,w)/\lambda=G(z^j,s,w)+\theta(z^{j+1}-z^j)
\]
lies in the desired pool. For any fixed tolerance its distance in $\|\cdot\|_\nn$ to the comparison is below that tolerance with high probability at a sufficiently late \emph{fixed} $j$. The empirical comparison obeys the stated Gaussian law, including second moments. We take no limit in which $j$ rises with $n$. Conditioning one row status at positive limiting probability preserves these conclusions. For the diffuse case the same lemma applies to a Haar pool, since the local functions used below can be implemented on the two support-bit branches and transferred as explained in Section~\ref{sec:benchmark}.

\subsection{Diffuse calibration and recovery}\label{sec:calib}
Let $\tau>0$ be the minimizer in~\eqref{eq:Delta}, so that~\eqref{eq:stat} holds. Set
\[
 g_{\mathsf B}=s\mathsf B+(1-s)\clip_\tau(Z),\qquad h_{\mathsf B}=Z-g_{\mathsf B},\qquad a=(1-\rho)\PP(|Z|<\tau).
\]
Gaussian integration by parts gives $\E Zg_{\mathsf B}=a$. At $\mathsf B=\tau$ the stationarity equation gives $\E g_\tau h_\tau=-\rho\tau^2+(1-\rho)\tau\E(|Z|-\tau)_+=0$. Hence $d:=\Delta=1-a$, $\rho<d<1$, and
\[
 \E g_{\mathsf B}^2=a+\rho(\mathsf B^2-\tau^2),\qquad\E h_{\mathsf B}^2=d+\rho(\mathsf B^2-\tau^2).
\]
The derivatives are indicators with respective means $a$ and $d$.

Above $d$, choose $\lambda$ strictly between $d$ and $\delta$, take measured base rows at this rate, and use $G=g_{\mathsf B}$, $\theta=a$. Below $d$, take unmeasured rows at rate $\lambda=1-\delta$ and use $G=h_{\mathsf B}$, $\theta=d$. In either case set
\[
 \rho(\mathsf B^2-\tau^2)=\theta^2/(1-\lambda)-\theta>0,\qquad\mathsf B>\tau.
\]
Below $d$ the limiting normalized derivative at the comparison equals $-\rho\mathsf B+(1-\rho)\E(|Z|-\tau)_+=-\rho(\mathsf B-\tau)<0$. Since $|D_S(y)-D_S(G)|/n\le\|y-G\|_\nn$, the exact kernel witness also gives a strict decrease.

Above $d$ the comparison equals $\mathsf B$ on $S$ and has modulus at most $\tau$ elsewhere. Take a fresh independent reserve of rate $\beta>0$ with $\lambda+(1-\lambda)\beta<\delta$. Enlarge its union with the base to a Bernoulli set of rate $\delta$ by independent padding. The base rate exceeds $\rho$. Divide the comparison and the witness by $\mathsf B$ and use Section~\ref{sec:repair}, with maximum error below half the resulting margin. The repair preserves exact support interpolation and gives a strict certificate in the final row space. The base Gram gap~\eqref{eq:51} gives injectivity. First choose an arbitrarily small failure tolerance for the reserve, then the required normalized error, and then the fixed time. The limit superior of the failure probability is bounded by that arbitrary tolerance.

For uniform counts take independent random orderings and Bernoulli counts at slightly perturbed fixed densities on the same strict side of the curve. Counts concentrate by the variance bound. Adding measurements shrinks the kernel, and enlarging $S$ weakly decreases the derivative for every $h$. Thus for success use slightly fewer rows and a slightly larger support, reversing the choices for failure. The curve is continuous by strict convexity and the locally bounded optimizing $\tau$. This also covers varying Bernoulli rates. Either transfer can be applied separately.

\subsection{A finite converse}\label{sec:converse}
\sub{All real orthogonal transforms} Write $u$ for an oriented unit row of $U$ such that $\langle u,\one\rangle=c_n\sqrt n\ge0$. On its omission, $-u$ is an exact kernel direction, and with $u_i^+=\max(u_i,0)$
\[
 D_S(-u)=-c_n\sqrt n+2\sum_{i\notin S}u_i^+\le-c_n\sqrt n+2\sqrt{n-|S|}.
\]
If diffuseness fails, then $c_n\ge c>0$ on a subsequence. Choose a fixed $\rho>1-c^2/4$ and $\Delta(\rho)<\delta<1$. Every support of the indicated fixed size, and a Bernoulli support with high probability, gives strict failure on omission. The omission probability tends to $1-\delta>0$. This proves necessity without any entry bound.

There is a stronger random-support version. For a uniform support of size $k$, writing $p=k/n$,
\[
 \E D_S(-u)=(1-p)\|u\|_1-pc_n\sqrt n\le[1-p(1+c_n)]\sqrt n,\qquad\operatorname{Var}D_S(-u)\le4p(1-p)\sum_i(u_i^+)^2\le1.
\]
The variance bound uses nonpositive pair covariances and nonnegative coefficients. For independent support bits use their common probability for $p$, with zero pair covariances. Thus any $\rho>1/(1+c)$ suffices along the subsequence, by Chebyshev's inequality. Independence of the support and the row mask makes this valid conditional on omission. No sign-valued row assumption enters either inequality.

\sub{Sharper deterministic range at exact flatness} Take any row with sign entries $w_i=\pm1$ after absorbing the prescription. Orient it so that $c_n=n^{-1}\sum_iw_i\ge0$. If it is omitted, $-w$ is a kernel direction and exactly
\[
 D_S(-w)=n-2|\{i\in S:w_i=1\}|\le2(n-|S|)-nc_n.
\]
Therefore every support of size greater than $n(1-c_n/2)$ suffers strict failure on omission, and equality suffices to preclude uniqueness. This deterministic version alone proves that (3) implies (1), by taking a subsequence with $c_n\ge c>0$, a fixed $\rho>1-c/2$, and $\Delta(\rho)<\delta<1$. There is no restriction on the other correlations.

For an explicit finite probability bound in this case, let $X=|\{i\in S:w_i=1\}|$. At fixed size $k$, $\E X=k(1+c_n)/2$ and $\operatorname{Var}X\le n/4$, by negative pair covariances of distinct inclusion indicators. For any mask independent of $S$ with inclusion probability $\delta_n$ for that row,
\[
 \PP(\text{unique recovery})\le\delta_n+(1-\delta_n)\PP(X<n/2)\le\delta_n+(1-\delta_n)\frac{n}{[k(1+c_n)-n]^2}
\]
when $k(1+c_n)>n$. A binomial bound with $k=n\rho$ in the expectation works for a Bernoulli support. Thus any $\rho>1/(1+c)$ works along this subsequence, with strict failure on omission with probability tending to one. This proof uses neither random matrix estimates nor the iteration.

\subsection{The Gaussian benchmark}\label{sec:benchmark}
For i.i.d.\ standard Gaussian measurements, Amelunxen, Lotz, McCoy and Tropp~\cite[Theorem~II and Proposition~4.5]{ALMT} give the transition at $\Delta(\rho)$. The row space at a fixed count is Haar, by orthogonal invariance and almost sure full row rank. For strict failure below the curve, use Section~\ref{sec:witness} with the Haar kernel projector $A$ of limiting rank fraction $\lambda=1-\delta$. The orthogonal query argument of Section~\ref{sec:haar} applies to $(A-\lambda I)/\sqrt{\lambda(1-\lambda)}$. The two local support-bit branches are uniformly Lipschitz in the scalar input, and approximation and error propagation condition on the same bits throughout. The kernel witness of Section~\ref{sec:calib} therefore gives a strictly negative directional derivative. For fixed counts use the monotone coupling of Section~\ref{sec:calib} with nested Haar spaces.

\section{One exceptional row}\label{sec:onerow}

This section uses the calibrated iteration of Section~\ref{sec:calibrated}, the reserve lemma of Section~\ref{sec:repair} and the two witnesses of Section~\ref{sec:recovery}. As there, only the success sides require the spectral bound of Section~\ref{sec:gap}.

\subsection{Statement}
Use the sampling model of Section~\ref{sec:recovery} with $H$ a normalized real Hadamard matrix. The proof uses the two values of the exceptional row after rescaling; there is no DCT analogue here. Let $U=H\diag(\sigma)$ and assume that, after a possible row negation and relabeling,
\[
 (U\one)_0/\sqrt n\to r\in[0,1],\qquad\max_{a\ne0}|(U\one)_a|/\sqrt n\to0.
\]
Write $w_i=\sqrt n\,U_{0i}$ and $W$ for the limiting distribution of these signs, with $\E W=r$. Take $Z$ standard normal and $s$ Bernoulli of mean $\rho$, all three independent. For $\tau\ge0$ and $c\in\R$ put $T(\tau,c)=\E(|Z-c|-\tau)_+^2$. Define
\begin{equation}\label{eq:dpm}
\begin{aligned}
 d_+(\rho,r)&=\inf_{\tau\ge0,\,c\in\R}\{\rho(1+\tau^2-2rc\tau+c^2)+(1-\rho)T(\tau,c)\},\\
 d_-(\rho,r)&=\inf_{\tau\ge0}\sup_{c\in\R}\{\rho(1+\tau^2+2rc\tau)+(1-\rho)[T(\tau,c)-c^2]\}.
\end{aligned}
\end{equation}
At $\rho r\ge1-\rho$ use $d_-=1$, as justified by the limiting argument in Section~\ref{sec:endpoints}.

\begin{theoremy}\label{thm:onerow}
Conditional on sampling row $0$ the uniqueness threshold is $d_+$; conditional on omitting it the threshold is $d_-$. Above the corresponding threshold ordinary real basis pursuit has a unique solution equal to the target with high probability. Below it uniqueness fails with high probability. For $0<r<1$ the failures are strict decreases in both cases. At $r=1$ the failures on omission are also strict decreases, for every $\rho$; on inclusion at $r=1$ the distinction between a tie and a strict improvement depends on the realized support, as detailed in Section~\ref{sec:endpoints}. Both $d_\pm(\rho,0)$ equal the Gaussian threshold $\Delta(\rho)$. For $r>0$,
\[
 \rho<d_+<\Delta<d_-\le1.
\]
At $r=1$, $d_+$ reduces to the one-sided Gaussian curve~\eqref{eq:onesided}. At every strictly intermediate measurement density $d_+<\delta<d_-$, the success event differs from the inclusion of row $0$ by an event of probability tending to zero; in particular its limiting probability is $\delta$. There is no boundary assertion.
\end{theoremy}

\subsection{Interior stationary pairs}
Write $\clip_\tau(x)=\max(-\tau,\min(x,\tau))$. We construct $g_0=g_0(Z,s,W)$ with
\begin{equation}\label{eq:72}
 \E Wg_0=0,\qquad\E g_0(Z-g_0)=0,\qquad\E[g'_0\mid W=w]=a\quad(w=\pm1),\qquad g'_0\in\{0,1\}\ \text{a.e.}
\end{equation}
Then $\E g_0^2=\E Zg_0=a$ by Gaussian integration by parts, and $\E(Z-g_0)^2=1-a=d$. The derivative is with respect to $Z$. When $r=1$, any conditional assertion on an absent sign is interpreted by evaluating the formula at that sign. In the omitted case the derivative probability is even in its shift.

\sub{Included row, $0<r<1$} Minimize the first objective of~\eqref{eq:dpm}. It is coercive by the support quadratic, strictly convex, and has minimum below $\Delta$, by taking the ordinary positive minimizer and moving $c$ slightly above zero (the derivative there is $-2\rho r\tau$). At $\tau=0$ the objective is $1+c^2$. Thus $\tau>0$, and $c>0$ by symmetry of $T$ and the negative derivative at $c=0$. Set
\[
 C=s\tau+(1-s)\clip_\tau(Z+cW),\qquad g_0=C-cW,\qquad h_0=Z-g_0.
\]
The objective is $\E h_0^2$. Stationarity gives $\E Wh_0=0$ and $\E[sh_0+(1-s)|h_0|]=0$. On the complement of the support $Ch_0=\tau|h_0|$. These yield~\eqref{eq:72}, with $a=(1-\rho)\PP(|Z+c|<\tau)$. Moreover $c\le r\tau$ by stationarity in $c$, since $T$ is even and convex in $c$.

\sub{Omitted row, $\rho r<1-\rho$, $r>0$} At fixed $\tau>0$ let $g_0=s\tau+(1-s)\clip_\tau(Z-cW)$. The objective is
\[
 J(\tau,c)=\E(Z-cW-g_0)^2-c^2.
\]
Its $c$-derivative is $2\E Wg_0$, strictly decreasing from $2\tau(\rho r+1-\rho)$ to $2\tau(\rho r-1+\rho)$, so the unique maximizer $c(\tau)$ is positive. The maximized value is $\E(Z-g_0)^2$. It diverges as $\tau\to\infty$ by the support contribution, tends to one at zero, and is strictly below one somewhere. Indeed as $\tau\downarrow0$, the mean equation divided by $\tau$ shows $c(\tau)\to c_*$ with $(1-\rho)(2\Phi(c_*)-1)=\rho r$, by pointwise convergence and monotonicity. Then $\E Zg_0\sim2(1-\rho)\phi(c_*)\tau$, whereas $\E g_0^2\le\tau^2$. Here $\Phi,\phi$ are the standard normal distribution function and density. The positive minimizer and its maximizing $c$ satisfy
\[
 \rho(\tau+cr)=(1-\rho)\E(|Z-c|-\tau)_+.
\]
This follows by differentiation, using the strictly negative second derivative in $c$. Multiplication by $\tau$ gives $\E g_0(Z-cW-g_0)=0$, proving~\eqref{eq:72}. Again $a=(1-\rho)\PP(|Z+c|<\tau)$. The optimum is strictly above $\Delta$, because at this positive $\tau$ the derivative in $c$ at zero is strictly positive and $J(\tau,0)\ge\Delta$.

For either optimizer, $0<a<1-\rho$ by the positive finite $\tau$, giving $d>\rho$. In the omitted case the derivative test for the failure witness is evaluated after the shift $-cW$. In fact
\[
 \E[s(h_0-cW)+(1-s)|h_0-cW|]=0,\qquad h_0=Z-g_0,
\]
by the displayed stationarity equation.

\subsection{Making strict slack while preserving centering}\label{sec:slack}
Let $\nu=\rho/(1-\rho)$. For the included case put $b=s-\rho rW$, and for the omitted case put $b=s-(1-s)\nu rW$. In both cases $\E Wb=0$. Put
\[
 g=g_0+ub,\qquad h=Z-g.
\]
The second moments of $g,h$ increase from those of $g_0,h_0=Z-g_0$ by the same amount $I(u)=2u\,\E(g_0b)+u^2\E b^2$. In the included case $\E(g_0b)=\rho(\tau-cr)>0$. In the omitted case it equals $\rho\tau(1+\nu r^2)>0$, using the mean equation. Both derivatives are unchanged.

Above the relevant threshold $d$, use the row space projection $A$ at a fixed base density $\lambda$ strictly between $d$ and $\delta$, $G=g$ and $\theta=1-d$. Below $d$ use the kernel projection $A$ at density $\lambda=1-\delta$ for Bernoulli sampling, $G=h$ and $\theta=d$. The distinguished bit is forced according to the specified case in the measured rows, including when $A$ is the kernel projection. Choose $u>0$ by
\[
 I(u)=\theta^2/(1-\lambda)-\theta,\qquad f=G/\theta-Z,\qquad\omega=(1-\lambda)/\lambda.
\]
Equations~\eqref{eq:72} give the zero linear coefficient \emph{at each sign of $W$}, $\E Wf=0$, second moment $1/\omega$ and derivative energy $(1-\theta)/\theta$. Start with $(s-\rho)/\sqrt{\omega\rho(1-\rho)}$. Apply Section~\ref{sec:calibrated} to $\sqrt\omega f$ and $(A/\lambda-I)/\sqrt\omega$. The scalar contraction of Section~\ref{sec:witness} (conditioning on both marks in the Hermite estimate) supplies an exact vector in $\operatorname{ran}A$ within an arbitrarily small fixed normalized Euclidean error of $G(z,s,w)$ with high probability. All limiting signed derivatives below may be evaluated using the independent $(Z,s,W)$ law.
\begin{itemize}
\item \emph{Included, success.} Add $(c+u\rho r)w$ to the row-space witness. The comparison now equals $\tau+u$ on the support and $C$ elsewhere. The strict bound $|C|\le\tau$ permits exact interpolation by reserve repair.
\item \emph{Included, failure.} The expected signed derivative at $h$ is at most the value zero at $h_0$ plus
\[
 -u\rho+u\rho r\,\E[sW+(1-s)]=-u\rho(1-r)(1+\rho r)<0.
\]
This uses the triangle inequality off the support. The exact kernel witness preserves the strict sign.
\item \emph{Omitted, success.} The comparison is $\tau+u$ on the support and bounded in absolute value by $\tau+u\nu r<\tau+u$ elsewhere. Again use reserve repair.
\item \emph{Omitted, failure.} Subtract $(c+u\nu r)w$ from the kernel witness. The off-support comparison is $Z-cW-\clip_\tau(Z-cW)$, unchanged from the unperturbed shifted comparison. On the support it is $Z-\tau-u-(c+u\nu r)W$. The expected signed derivative is $-u\rho(1+\nu r^2)<0$ by stationarity.
\end{itemize}
All sign tests are for the variables after absorbing the original deterministic signs. Row-space and kernel adjustments are exact, since $w$ is a multiple of the distinguished row. The high-probability events on the base masks transfer to either fixed status of that row, of probability bounded below for fixed interior rates. In particular, conditioning the independent reserve on its distinguished bit being zero multiplies failure bounds by at most a fixed factor. Arbitrarily accurate preliminary approximations are available before drawing the reserve. The double-limit argument of Section~\ref{sec:calib} applies without a quantitative rate for the iteration.

\subsection{Endpoints}\label{sec:endpoints}
At $r=0$ use Theorem~\ref{thm:A} and condition on a bit of asymptotically positive probability. The formulas coincide with the ordinary curve by symmetry, and by convexity in $c$ for inclusion and concavity for omission.

\sub{Omission and saturation} When $r=1$ and $\rho<1/2$, use the omitted optimizer and the two omitted constructions of Section~\ref{sec:slack} directly. At finite size the sites with $w_i=-1$ need not be absent. Keep their formulas at this type, which has limiting mass zero. For either value of $w$ the conditional derivative of the clipped term averages to $(1-\rho)\PP(|Z+c|<\tau)$ by symmetry. The mean test follows from $\E Wf=0$ and the final paragraph before Remark~\ref{rem:twostep}. All moments defining the scale use the limiting type law. Thus the vanishing fraction of negative sites contributes no extra term.

\sub{Continuity lemma} At $\rho r=1-\rho$ the omitted threshold is one and tends to one from the nonsaturated side. To see the value, for fixed $\tau>0$ the derivative of $J$ in $c$ is positive at every finite $c$ at equality and tends to zero at $+\infty$. As $c\to+\infty$, $T(\tau,c)=1+(c-\tau)^2+o(1)$ by the Gaussian tail on $Z\ge c-\tau$. Thus $J$ tends to $1+\tau^2$ at equality, and to infinity when $\rho r>1-\rho$. At $\tau=0$ it equals one for all $c$. This gives the claimed value in both cases.

For fixed $r>0$ let $\rho_l$ increase to $1/(1+r)$ through nonsaturated densities. At an optimum $(\tau_l,c_l)$, $1\ge d_-(\rho_l,r)\ge\rho_l(1+\tau_l^2)$, by testing $c=0$. Along any convergent subsequence of $\tau_l$ with limit $\tau_*$ we therefore have
\[
 \liminf_ld_-(\rho_l,r)\ge J_{1/(1+r)}(\tau_*,c)\quad\text{for every fixed }c
\]
along that subsequence, by continuity. Taking the supremum gives a lower bound of at least one. Compactness yields continuity without a uniform estimate on the maximizing $c_l$. For a fixed $\delta<1$ at equality choose a slightly smaller support density with $d_->\delta$ and couple by inclusion. Strict failure on omission persists, because enlarging the support lowers every directional derivative. Above saturation the direction $-w$ gives a strict decrease directly, since $D_S(-w)/n\to1-\rho-\rho r<0$ in probability. In particular, at $r=1$ the failures on omission are strict for $\rho<1/2$, at $\rho=1/2$ and for $\rho>1/2$.

\sub{Inclusion at $r=1$} Write $t=\tau-c$ and $v=\tau+c$. The objective is
\[
 \rho(1+t^2)+(1-\rho)[\E(Z-t)_+^2+\E(Z-v)_+^2].
\]
For fixed $t$ send $v$ to infinity with $t+v\ge0$. The optimum in $t$ is positive, since the derivative at zero is negative and the objective strictly convex. Hence
\begin{equation}\label{eq:onesided}
 d_+=\min_{\tau\ge0}\{\rho(1+\tau^2)+(1-\rho)\E(Z-\tau)_+^2\}.
\end{equation}
It lies strictly between $\rho$ and $\Delta$, by attainment and comparison at the positive signed optimizer. Change column signs to make the row exactly constant and positive. The signal signs now have a deterministic disagreement set $\mathcal A_n$ of size $o(n)$. First construct the witnesses for all-positive signals. With $\tau$ denoting the one-sided minimizer, take
\[
 g_0=s\tau+(1-s)\min(Z,\tau),\qquad h_0=Z-g_0,\qquad b=s-(1-s)\nu,\quad\nu=\rho/(1-\rho).
\]
Stationarity is $\rho\tau=(1-\rho)\E(Z-\tau)_+$. It implies $\E g_0=0$ and $\E g_0h_0=\tau\E h_0=0$. Thus $\E g_0'=\E g_0^2=1-d_+$ and $\E h_0'=\E h_0^2=d_+$. Put $g=g_0+ub$ and $h=h_0-ub$. Each second moment has increment $2u\nu\tau+u^2\nu$. Use the positive solution $u$ of Section~\ref{sec:slack} and the centered start with $W=1$. The mean test is exact because the comparison has mean zero. For failure here choose an unmeasured base pool strictly between $1-d_+$ and $1-\delta$, leaving room for an independent unmeasured reserve. Condition both pools to exclude the constant row. The entire union is kept unmeasured, so every constructed kernel vector has sum zero.

\emph{Included success with exact agreement.} The row-space comparison equals $\tau+u$ on $S$ and is bounded above by $\tau-\nu u$ elsewhere. Repair the full, unscaled error with tolerance below $(1+\nu)u/2$. Only after obtaining the finite repaired vector, choose a sufficiently large positive constant to add to all coordinates, possible because the constant row is measured. Divide by the resulting support value. The added constant may depend on $n$ and the vector; only strict inequality is needed after rescaling.

\emph{Included success with disagreements.} To keep the size of the sign changes controlled, first truncate the off-support comparison below at $-M$. For any required normalized repair tolerance a fixed sufficiently large $M$ makes this cost arbitrarily small, by the empirical second-moment limit. Choose $M$ so that $M+\tau+u$ is positive and exceeds $(1+\nu)u$. Add $M$ to both the comparison and the approximate row witness. On $\mathcal A_n\cap S$ change the prescribed comparison value from $M+\tau+u$ to its negative. The additional normalized error is at most $2(M+\tau+u)\sqrt{|\mathcal A_n|/n}=o(1)$. Off the support the comparison lies between zero and $M+\tau-\nu u$. Apply the unscaled repair with a fixed absolute tolerance below half the original upper gap. The interpolation and reserve constants depend on this tolerance and on the normalized error, not on $M$. Divide by $M+\tau+u$. This ordering avoids multiplying exceptional entries by an uncontrolled $n$-dependent shift.

\emph{Included failure, with or without disagreements.} Off $S$ the kernel comparison $h$ is at least $\nu u$. On $\mathcal A_n\cap S$ replace its value by $\nu u$. This costs $o_{\PP}(1)$ in normalized norm, since convergence in empirical $W_2$ makes the squared mass on any vanishing fraction of sites negligible (truncate at a fixed level, then send that level to infinity). Empty-support repair from the unmeasured reserve with tolerance below $\nu u/2$ gives an exact kernel vector $y$ strictly positive off $S$ and on $\mathcal A_n\cap S$. Its sum is zero. The actual derivative is therefore
\[
 -2\sum_{i\in \mathcal A_n\cap S}y_i.
\]
If this set is empty, the sum measurement bounds the $\ell_1$ norm below by the target's value, and the nonzero witness gives another minimizer. If it is nonempty, the target is strictly improvable. These conclusions hold with total exception probability tending to zero, without conditioning on the disagreement event. In particular, for a uniform support of size $k$ the tie probability below $d_+$ conditional on inclusion is
\[
 \binom{n-|\mathcal A_n|}{k}\Big/\binom nk+o(1).
\]
It tends to $(1-\rho)^j$ for fixed $|\mathcal A_n|=j$ and to zero if $|\mathcal A_n|\to\infty$. The Bernoulli counterpart is $(1-\rho)^{|\mathcal A_n|}+o(1)$ at a fixed rate.

On the interiors of these cases the curves are continuous in $\rho$, by the coercive support term and compactness of the relevant optimizers, with uniform convergence of the omitted objective after maximization to one at $\tau=0$ by $|g_0|\le\tau$. At the saturation point use the preceding limit. Couple row counts outside the fixed bit and support counts using independent orderings at slightly perturbed Bernoulli rates. Enlarging the support with signs fixed lowers the directional derivative pointwise, and adding measurements shrinks the kernel. Thus fixed counts have the same conclusions. The probability of including the distinguished row tends to $\delta$, which proves the assertion in the middle interval. At the included endpoint the positivity construction for the finer tie statement transfers too. For a slightly smaller support the vector is positive off that smaller support and on its disagreements, hence positive off the larger support and at all its disagreements. Removing ordinary measured rows preserves the vector and retains the sum measurement. This completes the proof of Theorem~\ref{thm:onerow}.

\subsection{Geometric meaning of the two formulas}\label{sec:geometry}
There is a direct way to see why these particular numbers appear. For $0\le r<1$ let $\mathcal D$ be the ordinary $\ell_1$ descent cone at the sign-adjusted target. Its polar $\mathcal K$ is the cone of vectors equal to a common $\tau\ge0$ on $S$ and lying in $[-\tau,\tau]$ elsewhere. Write $\mathcal L=w^\perp$ and $\Pi_{\mathcal L}$ for the orthogonal projection onto it. In probability over the random support, the normalized statistical dimensions satisfy
\[
 \frac{\sdim(\mathcal D\cap\mathcal L)}n\to d_+,\qquad\frac{\sdim(\Pi_{\mathcal L}\mathcal D)}n\to d_-.
\]
The first cone describes allowed descent directions after measuring $w$. The second describes them as seen by measurements perpendicular to $w$. In the second case a nonzero descent direction parallel to $w$ already prevents uniqueness. The saturation value $d_-=1$ is consistent with that obstruction.

Statistical dimension here means expected squared Gaussian distance to the polar~\cite{ALMT}. The ambient polar of $\mathcal D\cap\mathcal L$ is $\mathcal K+\operatorname{span}w$, by polyhedral cone polarity (the polyhedral sum is closed, and its polar is exactly the intersection). Within $\mathcal L$, the polar of $\Pi_{\mathcal L}\mathcal D$ is $\mathcal K\cap\mathcal L$, since testing a vector in $\mathcal L$ commutes with projecting the argument. Its \emph{ambient} polar is $(\mathcal K\cap\mathcal L)+\mathcal L^\perp$. For a standard Gaussian vector $z$, its normalized squared distance from this last polar is exactly
\[
 \frac1n\operatorname{dist}^2(z,\mathcal K\cap\mathcal L)-\frac{\langle z,w\rangle^2}{n^2}.
\]
The correction has law $\chi_1^2/n$ and vanishes in mean. Let $\mathcal K_\tau$ denote the fixed-$\tau$ slice of $\mathcal K$. The first normalized squared distance, for inclusion, is
\[
 \inf_{\tau\ge0,\,c\in\R}n^{-1}\operatorname{dist}^2(z+cw,\mathcal K_\tau).
\]
The sample averages converge uniformly on compacts in probability to the included objective in~\eqref{eq:dpm}. Indeed the frequencies of the four types $(s_i,w_i)$ converge by sampling without replacement, and Gaussian averages at fixed parameters concentrate by second moments. A finite net suffices, because the Lipschitz bounds on each compact are at most a fixed constant times $1+n^{-1}\sum_i|z_i|$. With high probability the support term bounds the objective below by a fixed positive multiple of $\tau^2+c^2$ minus $n^{-1}\|z\|^2$, by the positive limiting proportions of both signs on the support. Thus compact convergence suffices.

For omission put
\[
 \Psi_n(\tau,c)=n^{-1}\bigl[\operatorname{dist}^2(z-cw,\mathcal K_\tau)+2c\langle z,w\rangle-nc^2\bigr].
\]
For each $\tau$, the constrained squared distance to $\mathcal K_\tau\cap\mathcal L$ divided by $n$ equals $\sup_c\Psi_n(\tau,c)$. This is the multiplier for the equality $\langle w,g\rangle=0$ in minimizing $\|z-g\|^2$. It follows also by clipping off the support and varying $c$ until the equality holds. An infeasible slice gives supremum infinity by strict separation. Again the objectives converge uniformly on compacts to $J$ of the omitted case. Near-minimizing $\tau$ stay bounded by the support term at $c=0$. For a lower bound, take any subsequential limit of such $\tau$ along a further almost surely compact-convergent subsequence and test every fixed rational $c$ before taking the supremum. This proves the lower bound even at saturation. For the upper bound at saturation use $\tau=0$. Below saturation fix a positive optimizing $\tau$. The limiting derivative in $c$ has opposite strict signs at sufficiently large negative and positive constants, and the finite derivatives converge there by the same averaging. Concavity hence confines the maximizer to a compact interval with high probability. After subtracting the vanishing ambient correction this proves convergence of the second distance as well. The two optimized distances divided by $n$ are bounded by $\|z\|^2/n$, so convergence transfers in $L^1$ and then to the conditional Gaussian expectations given $S$.

Thus the one-row law has the two Gaussian cone geometries as benchmarks. The substantive claim of Theorem~\ref{thm:onerow} is that actual Hadamard sampling attains both values. This computation alone would say nothing about the orientation of its kernel.

\section{Regression and the LASSO}\label{sec:regression}

This section uses the Haar comparison of Section~\ref{sec:computations}. Neither the strongly convex nor the ordinary LASSO argument uses Section~\ref{sec:gap}. The latter requires only empty-support correction, for which we include its norm control.

\subsection{Claims}\label{sec:claims}
Let $U$ satisfy~\eqref{eq:S}, with $\|U\one\|_\infty=o(\sqrt n)$. Let $A$ consist of uniformly sampled rows of $U$ at a fixed limiting fraction $\delta\in(0,1)$, either with a fixed count or Bernoulli. Write $P=A^\top A$. Let $x$ have i.i.d.\ real entries of finite second moment, with no restriction on the mean or sign, and observe
\[
 y=Ax+\sigma_0\varepsilon,\qquad\varepsilon\sim N(0,I),
\]
with a fixed noise level $\sigma_0\ge0$. All random inputs are independent. Couple as $y=Az$ for $z=x+\sigma_0g$ with $g$ an independent standard Gaussian vector; conditional on the matrix this gives exactly the prescribed noise.

The comparison is with an orthonormal row system spanning a uniformly rotated subspace of the same asymptotic dimension. We ask for equality of limiting empirical laws and scalar performance metrics. No formula for the Haar solution is assumed. The singular values matter here: a matrix of i.i.d.\ Gaussian entries has different singular values from an orthonormal row system.
\begin{itemize}
\item For any fixed proper closed strongly convex scalar penalty $J$, the solution of $\frac12\|Au-y\|^2+\sum_iJ(u_i)$ has the Haar limiting joint empirical law with $x,z$ in Wasserstein-2, in probability, and hence the same normalized coefficient squared error. This includes the elastic net with positive quadratic coefficient.
\item For the ordinary LASSO with fixed $\lambda>0$, put
\[
 V_\delta^\nn=\frac1n\min_u\bigl\{\tfrac12\|P(u-z)\|_2^2+\lambda\|u\|_1\bigr\}.
\]
The optimal value, the joint empirical law of $(x,z,Px,Pz,P\hat u)$ in Wasserstein-2, and the in-sample prediction error $n^{-1}\|A(\hat u-x)\|_2^2$ have the Haar limits in probability. This includes the normalized residual energy and $\|\hat u\|_1/n$. The fitted vector $A\hat u$ is unique even for nonunique coefficients.
\end{itemize}
This addresses part of question (Q3) of Section~\ref{sec:intro}, about convex estimators without strong convexity~\cite[p.~30]{survey}. Coefficient risk for the ordinary LASSO remains open. The signed and strongly convex comparison framework is that of Dudeja, Sen and Lu~\cite[Theorem~1 and pp.~40--42]{DSL}; the assertions here concern a particular mask model and a deterministic transform.

\subsection{Contractive iterates}\label{sec:contractive}
If $J$ has strong convexity parameter $\alpha>0$, the minimizer is the unique fixed point of
\[
 u\longmapsto\operatorname{prox}_J((I-P)u+Pz).
\]
The scalar prox has Lipschitz constant at most $(1+\alpha)^{-1}$ by strong monotonicity, even for extended-valued penalties. Starting at zero, the first step has norm at most $\sqrt n|\operatorname{prox}_J(0)|+\|z\|_2$. The remaining fixed-point error in normalized norm is bounded by the normalized first step times the geometric tail. Each fixed number of iterations, with $Px,Pz,Pu$ included, has a common limiting empirical law by Theorem~\ref{thm:B}(i). The geometric error bound transfers this to the limit of the algorithm, including joint second moments. For the elastic net it also transfers the value, whose penalty is continuous with at most quadratic growth. The limiting laws exist by the Cauchy argument through the corresponding finite-dimensional coupled outputs.

For $J(u)=\lambda|u|+\alpha u^2/2$ write $v_\alpha(b)$ for the resulting deterministic limit of the value at row fraction $b$. Use subscripts $\alpha$ for the finite-dimensional estimators, with $\alpha=0$ denoting the ordinary LASSO.

\subsection{Bounds from the Haar model}\label{sec:haarbounds}
For row fractions $b$ in a compact neighbourhood of $\delta$, in the Haar model all minimizers with $\alpha\ge0$ obey $\|\hat u_\alpha\|_2\le C\sqrt n$ with probability tending to one, with a common finite $C$. Here is a proof. With high probability for the Haar projection
\[
 \|v\|_2\le C_1(\|Pv\|_2+\|v\|_1/\sqrt n)\quad\text{for all }v.
\]
For any fixed unit vector its squared projection length is a ratio of independent chi-square sums (the projected sum divided by the total) and is bounded below by a positive constant except with exponentially small probability, uniformly over such $b$. A fixed fine Euclidean net on each support of size $\lfloor\epsilon n\rfloor$ has total size at most $\exp(O(\epsilon\log(1/\epsilon))n)$ over supports. Choose $\epsilon$ small to get a simultaneous lower bound by the union bound and $\|P\|\le1$. For a general vector, outside its largest $\lfloor\epsilon n\rfloor$ entries the Euclidean norm is at most $\|v\|_1/\sqrt{\lfloor\epsilon n\rfloor}$. This proves the inequality. Comparison of the objective to its value at zero now bounds $\|P\hat u_\alpha\|_2$ by $2\|z\|_2$ and $\lambda\|\hat u_\alpha\|_1$ by $\|z\|_2^2/2$. The law of large numbers finishes the proof. In the net bound, exponential tails follow by applying the exponential Markov inequality to the projected and total Gaussian squares, using $\E\exp(tG^2)=(1-2t)^{-1/2}$ near zero. The net cardinality uses $\binom nk(1+2/\eta)^k$ for mesh $\eta$ on $k$ coordinates, with mesh below half the fixed norm lower bound.

Consequently $v_\alpha(b)$ decreases as $\alpha\downarrow0$ to a deterministic $v_0(b)$, which is the limiting ordinary LASSO value in the Haar model, with $0\le v_\alpha(b)-v_0(b)\le C^2\alpha/2$. The same high-probability bound on $\|\hat u_\alpha\|_2/\sqrt n$ for each fixed $\alpha>0$ transfers to the sampled transform by the preceding subsection, increasing $C$ slightly.

Also $v_0(b)$ is continuous there. Couple two Haar row spaces of proportions $b<b'$ by adding uniform orthogonal directions in the complement of the first. Evaluate the larger objective at a measurable minimizer for the first (for example the one of least Euclidean norm). With high probability the residual before projection has squared norm at most $C'n$. Conditional on the smaller space and the data vector $z$, the expected increment at this minimizer divided by $n$ is at most $(C'/2)(b'-b+o(1))/(1-b+o(1))$ on that event. Markov's inequality gives the same bound up to a fixed factor with probability bounded below. Since the two optimal values converge to deterministic limits and the increment is nonnegative, this suffices for continuity.

\subsection{A small independent reserve}\label{sec:smallreserve}
Here is the exact lemma needed in this application. Given any $t,\epsilon,\beta>0$ with $\beta<1$, a vector $r$ fixed before an independent Bernoulli reserve of rate $\beta$ and obeying $\|r\|_2/\sqrt n\le h$ can be approximated by $u$ in that reserve's row space with
\[
 \|r-u\|_\infty\le t,\qquad\|u\|_2/\sqrt n\le C_\beta h
\]
with probability at least $1-\epsilon$, provided $h$ is sufficiently small and $n$ sufficiently large.

Indeed take independent batches of rates $\gamma_j=\beta2^{-j}$, whose union can be coupled inside the reserve. With $r_0=r$ and $P_j$ the fresh row projector, use $u_j=P_jr_{j-1}/\gamma_j$, $e_j=r_{j-1}-u_j$ and $r_j=e_j-\clip_{t2^{-j-1}}(e_j)$. Conditional on the past, the entry bound and the fourth-moment expansion of independent centered multipliers give
\[
 \E_{j-1}\|e_j\|_4^4\le CK^4\gamma_j^{-4}\|r_{j-1}\|_2^4/n.
\]
Indeed, with $\zeta_a=1-R_{j,aa}/\gamma_j$ a centered independent multiplier of modulus at most $1/\gamma_j$, each coordinate is $\sum_a\zeta_ah_a$ for $h_a=U_{ai}(Ur_{j-1})_a$. Its fourth moment is at most $3\gamma_j^{-4}(\sum_ah_a^2)^2$, by expanding the equal-index and two-pair terms. The squared coefficient sum is at most $K^2\|r_{j-1}\|_2^2/n$ by orthogonality. Sum over $i$. Thus the next normalized squared energy in conditional expectation is at most $C_{K,\beta,t}2^{6j}$ times the square of the current normalized squared energy. Compare to $h^2\exp(-j^3)$ by conditional Markov at the first failed step. The sum of the failure bounds is at most $C_{K,\beta,t}h^2\sum_{j\ge1}2^{6j}\exp(j^3-2(j-1)^3)$, arbitrarily small. Stop at $J=\lceil(3\log n)^{1/3}\rceil$, giving terminal Euclidean error at most $h/n$, and sum all $u_j$. Their total normalized norm is bounded by $h\sum_j\gamma_j^{-1}\exp(-(j-1)^3/2)$. The clipped terms cost at most $t/2$. This lemma uses neither the support inverse nor a spectral-edge result.

\subsection{Transferring the unregularized value}
For a projector $P$, the dual objective at a feasible row-space vector $p$ with $\|p\|_\infty\le\lambda$ is
\[
 D(p)=(\langle p,z\rangle-\|p\|_2^2/2)/n.
\]
It lower bounds the primal, by completing the square and using $\langle p,u\rangle\le\lambda\|u\|_1$.

The upper bound in probability for the ordinary value for the sampled transform at $\delta$ is $v_0(\delta)$, by comparison to a fixed $\alpha>0$ and then sending $\alpha$ to zero. For a lower bound generate a base Bernoulli subspace at rate $b<\delta$ and an independent reserve of fixed rate $\beta>0$ small enough for their union to lie in the final sampled space under a coupling with high probability. For fixed counts, add uniformly chosen remaining positions to the union whenever possible. This gives the required uniform marginal by exchangeability, completing the coupling on the rare overshoot by a uniform subset. For Bernoulli final rows use ordinary thinning in reverse.

On the base space set $p=P(z-\hat u_\alpha)$. By optimality
\[
 p=\lambda\mathsf s+\alpha\hat u_\alpha,\quad\mathsf s\in\partial\|\hat u_\alpha\|_1,\qquad D(p)=V_{\alpha,\mathrm{base}}^\nn+\frac\alpha{2n}\|\hat u_\alpha\|_2^2.
\]
Here $D$ is evaluated algebraically even before feasibility, and $V_{\alpha,\mathrm{base}}^\nn$ denotes the normalized elastic-net optimum. The norm of $p$ is bounded by $\|z\|_2$. Given $0<\gamma<1$, approximate $r=(1-\gamma)\alpha\hat u_\alpha$ by the reserve vector of Section~\ref{sec:smallreserve} with $t=\gamma\lambda$. The input has normalized norm at most $C\alpha$ with high probability for each fixed $\alpha$, by Sections~\ref{sec:contractive} and~\ref{sec:haarbounds}. Then
\[
 p'=(1-\gamma)p-u
\]
is in the enlarged row space and has maximum norm at most $\lambda$. Its normalized Euclidean distance from $p$ is at most $\gamma\|z\|_2/\sqrt n+C_\beta C\alpha$, so the dual value loss is $O(\gamma+C_\beta\alpha)$ on a high-probability bounded-energy event. This compares the final optimum from below to $v_0(b)$ up to arbitrary error: first take $b$ close to $\delta$ and fix the reserve, then choose $\gamma$ small, then choose $\alpha>0$ sufficiently small for the chosen error and failure probability. Let $n$ tend to infinity for those fixed choices. The continuity of $v_0$ and arbitrary tolerances prove the lower bound.

\subsection{Fitted values}
For any ordinary minimizer, the difference in the ordinary objective at $\hat u_\alpha$ and $\hat u_0$ is at least $\|P(\hat u_\alpha-\hat u_0)\|_2^2/2$ before normalization, by convexity of the penalty and first-order optimality. It is bounded above by the difference of the two optimal objective values with and without the quadratic regularizer. Thus, in both ensembles,
\[
 \frac{\|P(\hat u_\alpha-\hat u_0)\|_2^2}{2n}\le v_\alpha(\delta)-v_0(\delta)+o_{\PP}(1)\le C^2\alpha/2+o_{\PP}(1)
\]
for each fixed $\alpha$. Apply the contractive-iterate comparison and send $\alpha$ to zero. This proves the joint empirical and prediction statements. The normalized $\ell_1$ norm follows by subtracting the residual term from the objective and dividing by $\lambda$. This proof gives no control in the unmeasured directions for the ordinary estimator.

\subsection{Sharpness for the class of strongly convex penalties}
At every fixed interior sampling density, even matching the Haar coefficient risk for \emph{all ridge examples} forces $\|U\one\|_\infty/\sqrt n\to0$. For a single example take the signal $\one$, a fixed noise level $\sigma_0\ge0$ and the scalar penalty $\alpha u^2/2$, $\alpha>0$. Put $a=(1+\alpha)^{-1}$. The solution is $aP(\one+\sigma_0g)$. Its squared error per coordinate is
\[
 1-(2a-a^2)n^{-1}\one^\top P\one+a^2\sigma_0^2\delta+o_{\PP}(1).
\]
This follows by conditional Gaussian variance for the cross term and concentration of the projected Gaussian square. The variance identity of Section~\ref{sec:calibrated} now proves necessity. Thus the same condition characterizes the full strongly convex comparison, even at a fixed positive noise level. There is a converse even with an arbitrary \emph{fixed} i.i.d.\ finite-second-moment signal law and fixed noise level, if comparison is required across the strongly convex penalty class. Take $J_l(t)=\alpha t^2/2-lt$ at $l=-1,0,1$. For $A_\alpha=(P+\alpha I)^{-1}=aP+\alpha^{-1}(I-P)$ the solution is $aPz+lA_\alpha\one$. Writing $R_l$ for its squared coefficient error divided by $n$, the exact second difference is
\[
 \tfrac12(R_1+R_{-1})-R_0=\|A_\alpha\one\|_2^2/n=a^2m+\alpha^{-2}(1-m),\qquad m=n^{-1}\one^\top P\one.
\]
Compare the three risks on common data. Convergence in probability of each to its Haar limit forces $m\to\delta$, since the slopes differ. Section~\ref{sec:calibrated} then forces diffuseness. This argument requires no centering of $x$. It gives no converse for the individual LASSO problem. Together with the preceding subsections this proves Theorem~\ref{thm:B}(ii), in the model of Section~\ref{sec:claims}: any single fixed proper closed strongly convex scalar penalty, the same at every coordinate, an i.i.d.\ signal of finite second moment, independent Gaussian noise at a fixed level $\sigma_0\ge0$, and a fixed $\lambda>0$ for the LASSO.

\section{The DCT-II}\label{sec:dct}

\subsection{The entry bounds at every order}
Index rows by $0\le a<n$ and columns by $0\le i<n$. The real orthonormal DCT-II has $H_{0i}=1/\sqrt n$ and
\[
 H_{ai}=\sqrt{2/n}\cos(\pi a(i+1/2)/n)\quad(a>0).
\]
The cosine sums $\sum_i\cos(\pi l(i+1/2)/n)$ vanish for $1\le l<2n$ by the geometric sum (for odd $l$ the sum before taking the real part is purely imaginary). The product-to-sum formula gives orthogonality. For $B=H^{\circ2}$ and $J_n=\one\one^\top/n$, row zero of $B-J_n$ vanishes. Its other entries are $n^{-1}\cos(2\pi a(i+1/2)/n)$. For $a,c>0$ the row Gram is
\[
 [(B-J_n)(B-J_n)^\top]_{ac}=\frac{\one_{a=c}-\one_{a+c=n}}{2n}.
\]
Indeed the difference frequency contributes only at zero, and at the alias frequency $n$ the half-step phase gives $-1$. Thus on nonzero indices this is $(I-\mathcal R)/(2n)$ with $\mathcal R$ the permutation $a\mapsto n-a$. Every two-cycle contributes the eigenvalues $0$ and $1/n$, and a fixed point contributes zero. Consequently
\[
 \|B-J_n\|_{\rm op}=\begin{cases}0,&n=1,2,\\1/\sqrt n,&n\ge3.\end{cases}
\]

\begin{corollaryy}\label{cor:dct}
The DCT-II satisfies~\eqref{eq:S} with $K=\sqrt2$, $L=1$ along arbitrary orders. For any prescribed signs fixed before sampling, ordinary real basis pursuit with an independent uniform support and uniform distinct rows has the full Gaussian diagram exactly when $\|H\sigma\|_\infty=o(\sqrt n)$. The conclusion includes the Bernoulli versions of Section~\ref{sec:recovery}. The equivalent computation and strongly convex comparisons hold in the signed coordinates $U=H\diag(\sigma)$, and the ordinary LASSO conclusions concern the value, fit and prediction.
\end{corollaryy}

These statements follow directly from Sections~\ref{sec:tensors}, \ref{sec:computations}, \ref{sec:recovery} and~\ref{sec:regression}. Coefficient risk for the ordinary LASSO remains open. An independent fair sign prescription drawn before the experiment is almost surely diffuse along increasing orders, by the unit-row Hoeffding bound and summability. The all-positive prescription has correlation one with the constant row, and the converse of Section~\ref{sec:converse} excludes full-diagram agreement in that example. We give no DCT analogue of the two conditional thresholds of Section~\ref{sec:onerow}.

\subsection{Where the entry bounds enter}
The following table maps the uses of the entry bounds along the direct route. Constants in the table are at fixed degrees, horizon and row law, and depend on both $K$ and $L$. Here $B$ denotes the entry squares, as distinct from the derivative tensors $B^{jl}$ of Section~\ref{sec:mask}.

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{>{\raggedright}p{.27\textwidth}>{\raggedright\arraybackslash}p{.66\textwidth}}
\hline
Step & Bound or hypothesis used\\
\hline
Section~\ref{sec:eval} & The labels are independent row variables. No transform hypothesis.\\
\eqref{eq:21}, Section~\ref{sec:marks} & Squared weight sums $1/n$ for the normalized mean and at most $K^2/n$ for the derivative. The maximum over $O(n^2)$ entries is allowed.\\
\eqref{eq:23}, energy and synthesis & Orthogonality preserves total energy and synthesis. A site output has squared norm at most $CK^2n^{-1}\sum_a\|Y_a\|_*^2$. Degree one costs $K\max_a\|Y_a\|_*/\sqrt n$.\\
\eqref{eq:23}, cuts and reuse & Test the side away from the inserted label with squared weight at most $K^2/n$. The positive derivative component costs at most $K/\sqrt n$ times its synthesis norm. The maximum before the sum in~\eqref{eq:23} follows by orthogonality in the inserted leg.\\
\eqref{eq:24} and~\eqref{eq:22} & Sum over sites using unit row norms for deletion and Parseval for the update. No pointwise equality of squared entries.\\
\eqref{eq:25}, crossed and two-site terms & The Cauchy--Schwarz inequality in the sites uses the unit norm of a row and Parseval. The two-site average uses a synthesis norm times a Hilbert--Schmidt norm.\\
\eqref{eq:25}, leading term & \eqref{eq:S} gives error $CL\epsilon$ in normalized root mean square by~\eqref{eq:25a}, including deterministic type placements satisfying~\eqref{eq:21}.\\
Section~\ref{sec:computations} & The projection quadratic identity, the Haar proof and the count coupling use orthogonality.\\
Sections~\ref{sec:gap}--\ref{sec:repair} & Both use the entry bound with fixed $K$ directly. They do not require the second inequality of~\eqref{eq:S}.\\
Section~\ref{sec:recovery} & The scalar calibrations with i.i.d.\ support and monotone count transfer. The first two paragraphs of Section~\ref{sec:converse} use only orthogonality.\\
Sections~\ref{sec:onerow}, \ref{sec:tworows} and the appendices & Restricted to real Hadamard matrices. No transfer of the exceptional-row laws is asserted.\\
Section~\ref{sec:regression} & The strongly convex limit uses the computation law. The reserve of Section~\ref{sec:smallreserve} costs $3K^4$ in the fourth moment. The converses use only orthogonality.\\
\hline
\end{tabular}
\end{center}

\section{Two exceptional rows}\label{sec:tworows}

Section~\ref{sec:onerow} gives no classification for several persistent correlations. This section shows that the exceptional correlations do not determine the thresholds, by one example in a single matrix. It concerns ordinary real basis pursuit, uses the channel lemma of Appendix~\ref{app:channels} and the random-support repair of Section~\ref{sec:repair}, and nothing earlier depends on it.

\sub{The matrix} Write $W$ for the normalized $2\times2$ Walsh matrix. For primes $p\equiv3\bmod4$ take a normalized Paley matrix~\cite{Paley} $B$ of order $m=p+1$, with constant first row and distinct finite sign rows $f,g$; sign rows always have their normalization removed. For completeness one may take the bordered matrix with first row and column all ones and finite block $Q-I$, where $Q_{xy}=\chi(x-y)$ for the quadratic character $\chi$ of $\mathbb F_p$ with $\chi(0)=0$. Indeed $Q^\top=-Q$, $Q\one=0$ and $QQ^\top=pI-\one\one^\top$, by summing $\chi((x-y)/(x'-y))$ over $y\ne x'$ for distinct $x,x'$; this proves orthogonality after normalization. There are infinitely many such primes, since four times the product of any finite list of them, minus one, has a new prime divisor congruent to three modulo four. Set $H=B\otimes W$, $n=2m$, and let $z=(1,-1)$ on the two channels.

\sub{The experiment} Fix $0<\rho<1$, then a ray $\alpha:\beta$ with $\alpha>\beta>0$, then $r=\alpha+\beta$ sufficiently small depending on the ray and $\rho$. Keep both masses fixed as the order increases. Compare two marked row pairs in this \emph{one matrix},
\[
 (\omega_1,\omega_2)=(f,fz)\qquad\text{and}\qquad(\omega_1,\omega_2)=(f,g),
\]
called the \emph{split} and \emph{mixed} cases respectively; here $f,g$ are repeated on both channels. The pairs have exactly uniform sign-pattern frequencies, by balance and orthogonality. At each size fix a matching permutation of the four pattern classes. Generate independent signs of means $(\alpha\omega_1+\beta\omega_2)/\rho$ for the first pair, and permute them for the second. By the concentration and character checks of Appendix~\ref{app:interfaces}, fix a sequence of these prescriptions with the required simultaneous deviations tending uniformly to zero; indeed the signs in each marginal are independent, and the sum of the two failure probabilities at tolerance $C\sqrt{\log m/m}$ is summable for large $C$. Now draw an independent uniform support at limiting density $\rho$, permuted for the second experiment, and use a common independent uniform row mask at limiting density $\delta$, or the Bernoulli version. The two exceptional prescription correlations match exactly between the experiments at each size, and so do the corresponding signed support masses, which converge to $\alpha,\beta$. The other normalized prescription correlations vanish uniformly, and the other signed support correlations vanish uniformly in probability.

Let $b_0=\Delta(\rho)$, let $t_0=1/\tau$ be the reciprocal of the Gaussian minimizer in~\eqref{eq:Delta}, and put
\[
 \kappa=2(1-\rho)\phi(1/t_0)/t_0>0,\qquad\varsigma_0=b_0(1-b_0),
\]
with $\phi$ the standard normal density.

\begin{theoremy}\label{thm:tworows}
Conditional on measuring both distinguished rows, the split and mixed experiments have thresholds $b_W$ and $b_P$, defined in Appendix~\ref{app:separation}, and
\[
 b_W-b_P=-\frac{\kappa^3(b_0+\kappa/2)}{128\,\varsigma_0^2t_0^8}\Bigl(\frac{4\alpha\beta}{b_0^2}\Bigr)^4+O(r^{10})<0
\]
for fixed sufficiently small biases on the stated ray. For any fixed $b_W<\delta<b_P$ the limiting success probabilities are $\delta^2$ for the split experiment and zero for the mixed experiment. Even conditional on observing all three named rows $f,fz,g$, the limits are one and zero.
\end{theoremy}

\sub{Order of limits} The density $\rho$, the ray, the size $r$ and the measurement density $\delta$ are fixed first; then the prescription sequence is fixed; then the dimension tends to infinity. There is no finite-size estimate, no claim of observability at modest orders, and no claim for biases tending to zero with the dimension. The tests and limits refer to each prescribed sequence constructed above.

\sub{Interpretation} The two experiments agree in the two exceptional correlations, in the joint frequencies of their sign patterns and in the measured rows. They differ in the product of the two marked rows. The product of the split pair is $z$, whose multiplication permutes the Walsh channel rows. The product of the mixed pair is $fg$; multiplying a base sign row outside $0,f,g$ by $fg$ gives correlations $O(m^{-1/2})$ with every base row, by the character-sum calculation of Appendix~\ref{app:interfaces} (the equal-row case is zero). This exhibits a difference invisible in the two exceptional correlations and their joint pattern frequencies. The thresholds are given by the scalar systems of Appendix~\ref{app:separation}: in the split case the two physical channels carry possibly different effective scales, while in the mixed case both channels see the two types equally. The example leaves a general classification of multiplication operators open.

\section{Open problems}\label{sec:open}
\begin{itemize}
\item \emph{Several persistent correlations.} Theorem~\ref{thm:onerow} treats one persistent correlation, and Theorem~\ref{thm:tworows} shows that for two the exceptional correlations and pattern frequencies do not determine the thresholds. A classification for several persistent correlations is open.
\item \emph{A class-wide criterion.} The direct route uses both inequalities of~\eqref{eq:S}. A variance criterion for general real orthogonal transforms with entries bounded by $K/\sqrt n$ is deferred to later work.
\item \emph{LASSO coefficient risk.} Section~\ref{sec:regression} identifies the value, fit, prediction error and normalized $\ell_1$ norm of the ordinary LASSO, but not its coefficient risk, for which the proof gives no control in the unmeasured directions.
\item \emph{Finite-size rates.} The proofs give no convergence rates for the iteration laws or the recovery probabilities, and Theorem~\ref{thm:tworows} gives no finite-size estimate.
\item \emph{The off-diagonal derivative test.} The channel lemma of Appendix~\ref{app:channels} assumes a uniform bound on the off-diagonal derivative entries~\eqref{eq:A3}, apart from a bounded exceptional square. In the single-mask setting, Remark~\ref{rem:twostep} shows that averaging the derivative over deterministic marks does not suffice. Whether the full off-diagonal test is necessary in the channel lemma is open.
\end{itemize}

\appendix

\section{A reused projection mask with finitely many channels}\label{app:channels}

This appendix proves the fixed-channel lemma used in the two scalar constructions of Appendix~\ref{app:separation}, for real normalized Hadamard bases. Its notation is local; Table~\ref{tab:notation} lists the symbols that differ from the main text. The main recovery and computation theorems do not depend on it.

\begin{table}[ht]\small
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright}p{.24\textwidth}>{\raggedright\arraybackslash}p{.69\textwidth}}
\hline
Symbol & Meaning in Appendices~\ref{app:channels}--\ref{app:separation}\\
\hline
$m$, $B$, $a,c,b'$, $i$ & base order, base matrix with $|B_{ai}|=m^{-1/2}$, base frequencies, sites\\
$W$, $q$, $D$, $b$ & normalized Walsh matrix of order $q$, fixed positive diagonal, row rate\\
$P_a$, $J$, $L_a$, $T_{jk}$, $J_j$, $\theta_j$ & projection at frequency $a$, its mean, centered mark, covariances, $J_j=J_{jj}$, $\theta_j=1-J_j$\\
$M$ & $(B^\top\otimes I_q)\diag_a(L_a)(B\otimes I_q)$\\
$h$, $\bar h$ & time index, finite horizon\\
$\lambda_{ij}$, $\Lambda_j$, $\pi_j$ & types, limiting type, channel type law\\
$F^h$, $\mathcal F^h$ & input array, input tensor\\
$\Phi=(\phi_\alpha)$, $|\Phi|$ & orthonormal basis of centered mark functions, its size\\
$\nabla_v$ & formal derivative at label $v$ (written $D_a$ in Section~\ref{sec:tensors})\\
$\mathrm{sl}_a(A)$ & frequency slice size of a tensor $A$\\
$\Pi$ & projection onto tuples with distinct frequencies (the analogue of $\cP$ of Section~\ref{sec:tensors}, which keeps tuples with distinct labels)\\
$Y^h_{ak}$, $G^h_{aj\alpha}$, $\mathcal U^h_{ij}$ & Fourier tensors, mark-coefficient tensors, output tensors\\
$\Gamma^k_{ac}$, $\Upsilon_{\alpha\beta}$ & derivative weight tensors, slices at a reused frequency\\
$\eta_m$ & $\max_{a\notin E_m,c,k}\|\Gamma^k_{ac}\|_*$ in Section~\ref{app:reused}\\
$\mathsf P_{ac}$, $\mathsf Q_{ca}$ & derivative norms of the mark-coefficient tensors in Section~\ref{app:grams}\\
$\sigma_{jh}$; $\sigma$ & Gaussian scale $\sqrt{C_j^{hh}}$; the scale $\theta Dt$ in Section~\ref{app:interfaces} (not the sign vector of Section~\ref{sec:setting})\\
$\operatorname{Lip}$ & largest Lipschitz constant of the true iteration in Section~\ref{app:lipschitz}\\
$E_m$ & bounded set of exceptional base frequencies\\
$\mathcal I$ & set of prescribed bits at a frequency\\
$s$, $\epsilon$, $a_*$ & support bit, prescribed sign, support weight\\
$Y$ & in Section~\ref{app:interfaces} and Appendix~\ref{app:separation}, the local input function, distinct from the tensors $Y^h_{ak}$\\
$(\omega_1,\omega_2)$ & marked row pair of Section~\ref{sec:tworows}\\
$\mathsf k$ & $D(X-\theta Y)=w(tZ-g)$ in Section~\ref{app:scalar}\\
$\mathcal P$ & in Section~\ref{app:threshold}, the projection onto the $D$-scaled selected Walsh rows at each frequency, conjugated along $B$ (unrelated to $\cP$ of Section~\ref{sec:tensors})\\
$\dot D_j$, $\dot t_j$, $\zeta_j$ & $\mathrm d\log D_j$, $\mathrm d\log t_j$, and the scale deviation $\log(t_j/t_0)$ in Section~\ref{app:existence}\\
$\psi$ & $(D_1^2-D_2^2)/(D_1^2+D_2^2)$ in Section~\ref{app:exact}\\
$\mathsf L$, $\xi$ & $\log(x_1/x_2)$ and $\frac12\log(t_1/t_2)$ in Section~\ref{app:exact} (not the variables $\xi_a$ of Section~\ref{sec:tensors})\\
$\Theta,\Theta_2,\Xi$ & with $p_0=1-\rho$: $\Theta(t)=p_0\PP(|tZ|<1)$, $\Theta_2(t)=p_0\E[Z^2\one_{|tZ|<1}]$, $\Xi(t)=\rho+p_0\E\clip_1(tZ)^2$, in Section~\ref{app:existence}\\
$\varsigma$, $\varsigma_0$, $\Omega$ & $b(1-b)$, $b_0(1-b_0)$, $4\alpha\beta/b_0^2$\\
\hline
\end{tabular}
\caption{Notation of the appendices.}\label{tab:notation}
\end{table}

\subsection{Statement}\label{app:statement}
Let $m\to\infty$ and let $B=B_m$ be orthogonal with $|B_{ai}|=m^{-1/2}$. Indices $i$ denote sites and $a$ base frequencies. Fix a normalized Walsh matrix $W$ of order $q$ (including $q=1$), a fixed positive diagonal $D$ of size $q$ and a rate $0<b<1$. At each frequency independently sample a mark consisting of $q$ independent Bernoulli$(b)$ bits. Regard the selected Walsh rows as column vectors. Let $P_a$ project orthogonally onto their span after applying $D$ to the vectors, with empty span allowed. Write
\[
 J=\E P_a,\qquad L_a=P_a-J,\qquad M=(B^\top\otimes I_q)\diag_a(L_a)(B\otimes I_q).
\]
The entire family of marks is used at every time. In particular $\|M\|\le1$, since $0\le P_a,J\le I$. Multiplication by a diagonal of Walsh character signs commutes with $D$ and permutes the Walsh rows. Conjugating $P_a$ by that diagonal therefore preserves its law. Distinct columns are separated by some character, so $J$ is diagonal and
\begin{equation}\label{eq:A1}
 \E L_{a,jk}L_{a,jl}=\one_{k=l}T_{jk},\qquad T_{jk}=\E L_{a,jk}^2.
\end{equation}
Write $J_j=J_{jj}$ and $\theta_j=1-J_j$. The empty and single-row events give $0<J_j<1$, and $T_{jk}>0$ even off the diagonal, since every scaled Walsh row has full support. From $P_a^2=P_a$, $\sum_kT_{jk}=J_j\theta_j$. Only the fixed bounded finite mark, centering,~\eqref{eq:A1} and the uniform operator bound are used in the iteration estimates.

Fix a finite horizon $\bar h$. Each coordinate $(i,j)$ has a deterministic type $\lambda_{ij}$ from a fixed finite set, with channel proportions converging to $\pi_j$. A type can collect all local data for all times. The first input $f^1_j(\lambda)$ is a fixed scalar per type. At $2\le h\le\bar h$ let $f^h_j(x,\lambda)$ be fixed functions, Lipschitz in $x$. Set
\[
 X^h=MF^h,\qquad F^h_{ij}=f^h_j(X^{h-1}_{ij},\lambda_{ij}),
\]
with the first argument omitted at time one. Define a centered Gaussian trajectory $Z_j$ for each channel, independent of $\Lambda_j\sim\pi_j$, by
\begin{equation}\label{eq:A2}
 C_j^{hu}=\E Z_j^hZ_j^u=\sum_kT_{jk}\,\E V_k^hV_k^u,\qquad V_k^h=f_k^h(Z_k^{h-1},\Lambda_k).
\end{equation}
Use a common type and the joint earlier trajectory in each expectation. The formula extends the old covariances by sums of positive semidefinite Grams. Assume $\sigma_{jh}=\sqrt{C_j^{hh}}>0$. Singular joint covariances are allowed.

For each $h,j$ let $\mu_i,d_i$ be the expectations of $f_j^h(\sigma_{j,h-1}N,\lambda_{ij})$ and $Nf_j^h(\sigma_{j,h-1}N,\lambda_{ij})$ for $N$ standard normal. At time one take the input itself and zero, respectively. Require for the \emph{actual arrays}
\begin{equation}\label{eq:A3}
 \max_a|(B\mu)_a|=o(\sqrt m),\qquad\max_{a,c}|(B\diag(d)B^\top)_{ac}|=o(1).
\end{equation}
The diagonal in the second test is exactly $m^{-1}\sum_id_i$. Thus the average derivative in the standardized variable is $o(1)$ in every channel, by Gaussian integration by parts for Lipschitz functions. The average expected derivative in the original variable is this number divided by its fixed positive scale.

\begin{lemma}[Channel lemma]\label{lem:channel}
In each channel the empirical law of $(\lambda_{ij},X^1_{ij},\ldots,X^{\bar h}_{ij})$ converges in probability in Wasserstein distance of order two to the law of $(\Lambda_j,Z_j^1,\ldots,Z_j^{\bar h})$.
\end{lemma}

Encode finite types by distinct unit vectors. This gives simultaneous convergence of the finitely many empirical laws. It imposes no joint law on different channels at a common site.

For the scalar mixed application we also verify the following allowance. In~\eqref{eq:A3} one may omit the derivative entries in $E_m\times E_m$ for a bounded number of designated frequencies $E_m$. The mean test still includes all frequencies. The diagonal identity still holds, by taking any $a$ outside $E_m$. Section~\ref{app:reused} gives the entire extra estimate. Taking $E_m=\varnothing$ gives the lemma as stated.

The horizon, the mark law, the types and the functions are fixed first. For each polynomial approximation fix all degrees before taking $m\to\infty$. Every moment estimate fixes its moment order too. Constants may depend on these fixed data. Only after the dimension limit do we improve the approximation.

\subsection{Tensors and evaluation}\label{app:tensors}
Choose an orthonormal basis $\Phi=(\phi_1,\ldots,\phi_{|\Phi|})$ of the real centered functions on one mark with its probability law. These functions are bounded, since the support is finite and fixed. Put $\phi_\alpha(a)=\phi_\alpha(\text{mark at }a)$ and
\[
 L_{a,jk}=\sum_\alpha c_{jk\alpha}\phi_\alpha(a),\qquad\sum_\alpha c_{jk\alpha}c_{jl\alpha}=\one_{k=l}T_{jk}.
\]
A label $v=(a,\alpha)$ has unit vector $e_v$ in $\mathcal H=\R^{m|\Phi|}$. A tensor $A=(A_p)_{0\le p\le d}$ has symmetric components in $\mathcal H^{\otimes p}$, with scalar degree zero. Write
\[
 \langle A,A'\rangle_*=\sum_pp!\,\langle A_p,A'_p\rangle_{\rm HS},\qquad\|A\|_*^2=\langle A,A\rangle_*.
\]
Here HS is the Euclidean norm on all ordered entries. The product $\odot$ adds degrees and averages the ordinary tensor products over permutations, summing over degree choices. It has identity $1$ and $\|A\odot A'\|_*\le C_d\|A\|_*\|A'\|_*$ for bounded total degree, by the triangle inequality and the fixed factorials.

A proper cut flattens a homogeneous tensor into a map from the legs on a nonempty proper subset to the remaining legs, with Euclidean operator norm. A slice fixes a single leg to $e_v$. Write $\nabla_vA$ for formal differentiation, giving $p$ times this slice in degree $p-1$ from degree $p$. It obeys the product rule, is adjoint to $e_v\odot$ in the star metric, and
\begin{equation}\label{eq:A4}
 \sum_v\|\nabla_vA\|_*^2=\sum_pp\,p!\,\|A_p\|_{\rm HS}^2.
\end{equation}
These identities follow by counting the positions of the selected leg. Use $\mathrm{sl}_a(A)^2=\sum_\alpha\|\nabla_{a\alpha}A\|_*^2$ for the squared frequency slice size. For a family $A_i$, its synthesis norm is the operator norm of $x\mapsto\sum_ix_iA_i$ from Euclidean site space to the indicated tensor space. For several degrees use the star direct sum.

Let $\Pi$ be the coordinate projection keeping only tuples with pairwise distinct \emph{frequencies}, irrespective of their basis indices. It commutes with permutations and symmetrization. Define
\[
 I(A)=\sum_p\sum_{v_1,\ldots,v_p}(\Pi A_p)_{v_1\ldots v_p}\prod_{\nu=1}^p\phi_{\alpha_\nu}(a_\nu).
\]
Independence across frequencies and centering kill unmatched frequencies. Orthonormality at a matched frequency forces the two indices to coincide. There are $p!$ orderings, hence
\begin{equation}\label{eq:A5}
 \E I(A)I(A')=\langle\Pi A,\Pi A'\rangle_*.
\end{equation}
For two unsymmetrized factors, the squared norm lost when one specified leg in each factor has equal frequency is the sum over $a$ of the products of their squared leg-slice norms summed over basis indices. It is bounded by $C_d\max_a\mathrm{sl}_a(A)^2\sum_a\mathrm{sl}_a(A')^2$. Further factors cost their squared norms. Summing over possible leg pairs before symmetrizing controls every collision between factors.

\subsection{Probability calculation for bounded degrees}\label{app:probability}
Consider a fixed list of tensors $A^v$ of bounded degree with zero scalar, bounded star norm, converging star Grams $K_{vw}$, vanishing proper cuts of every component, $\max_a\mathrm{sl}_a(A^v)=o(1)$ and $\|(1-\Pi)A^v\|_*=o(1)$. We prove joint moment convergence of their evaluations to $N(0,K)$, and, when $K_{vv}=1$,
\begin{equation}\label{eq:A6}
 \bigl\|I((A^v)^{\odot l})-\He_l(I(A^v))\bigr\|_{L^2}=o(1)\quad(l\text{ fixed}).
\end{equation}

\sub{Moment bound} At one frequency use either the vector of basis functions $\Phi$ or an independent standard Gaussian vector in $\R^{|\Phi|}$. For even $p\ge2$ and deterministic $x,y$,
\[
 \|x+\Phi\cdot y\|_{L^p}^2\le x^2+C_p\|y\|^2.
\]
Indeed all unit-direction moments up to $p$ are uniformly bounded, the first-order term vanishes, and each odd mixed power of order $3,\ldots,p-1$ is bounded by half the sum of its two neighbouring even powers in absolute magnitude. Choose $C_p$ so that the binomial expansion of $(x^2+C_p\|y\|^2)^{p/2}$ dominates all coefficients. Conditional application followed by the $L^{p/2}$ triangle inequality bounds the squared norm of $A+\Phi\cdot V$ by $\|A\|_p^2+C_p\sum_\alpha\|V_\alpha\|_p^2$ for coefficients depending only on the other frequencies. Induction over frequencies weights the squared coefficient of each multilinear monomial of degree $l$ by at most $C_p^l$, with $C_p\ge1$. By~\eqref{eq:A5} this gives $\|I(A)\|_p\le C_p^{d/2}\|\Pi A\|_*$ for all mixtures of the two laws.

\sub{Replacement} Include in the list any fixed products of copies grouped with $\odot$. Their norms are bounded, and their maximum slices vanish by the product rule and~\eqref{eq:A4}. Their deletion errors vanish by the collision bound and by telescoping the internal deletions. In a joint polynomial moment replace one entire frequency vector at a time. For a tensor $A$ the coefficient of $\phi_\alpha(a)$ in its evaluation is the evaluation of $\nabla_{a\alpha}\Pi A$ using the remaining frequencies. Its norm in each fixed $L^p$ is at most a constant times the star norm of that derivative. Deletion only restricts the entries of each slice. Write $u_a^2$ for the sum of $\mathrm{sl}_a(A)^2$ over the enlarged list. In expanding the moment, orders zero through two in this frequency agree, by independence from the coefficients and matching mean and covariance. For an ordinary product of $p$ evaluations write each as $A_g+\sum_\alpha\Phi_\alpha(a)V_{g\alpha}$, where the coefficients depend only on other frequencies. In a term selecting $k\ge3$ changed factors, first integrate their product of $k$ coordinates of $\Phi(a)$. Its expectation has modulus at most a fixed constant, by H\"older's inequality with exponent $k$ for each coordinate, under either law. For the remaining product of $k$ coefficients $V_{g\alpha}$ and $p-k$ terms $A_g$, use H\"older's inequality with exponent $p$ for each factor. Their $L^p$ norms are at most $Cu_a$ and $C$ respectively, by the moment bound (round $p$ up to an even integer if needed). Thus the cost is at most $Cu_a^k$, including the fixed number of coordinate and factor choices, and the total error is at most $C\max_au_a\sum_au_a^2=o(1)$. This calculation allows dependence among all the components at a frequency.

\sub{Gaussian calculation} Treat each evaluated product as one group. For the projected group tensors, Wick's formula leaves only pairings between distinct groups, since an internal pair forces a repeated frequency. In each surviving contraction we may now remove the projections at cost $o(1)$. Indeed a complete pairing without internal edges has absolute value at most the product of the Hilbert norms, by Lemma~\ref{lem:merge}(i). In detail, for a surviving contraction $\mathcal C$ and homogeneous group tensors $A_1,\ldots,A_r$, the projected minus unprojected value is
\[
 \sum_{g=1}^r\mathcal C(\Pi A_1,\ldots,\Pi A_{g-1},(\Pi-I)A_g,A_{g+1},\ldots,A_r).
\]
Its modulus is at most $\sum_g\|(I-\Pi)A_g\|_{\rm HS}\prod_{j\ne g}\|A_j\|_{\rm HS}=o(1)$, by the same bound. The group deletion estimate applies before expanding a group into copies, and the number of allowed pairings stays bounded. This removal is done after excluding internal pairings. The sum over allowed pairings is invariant under permutations within a group, so averaging the tensor there may be undone without a multiplicity factor.

Expand the groups into individual copies, fixing a degree for each. The resulting graph pairs slots on different copies in different groups. By Lemma~\ref{lem:merge}(ii), in a connected component with at least three copies some adjacent pair uses a nonempty proper subset of the legs of at least one member for their mutual edges. Contract that pair first. Its Hilbert norm is bounded by the proper-cut operator norm on that member times the Hilbert norm of the other, hence is $o(1)$. All remaining mergers have bounded cost. For two-copy components the degrees must match, and summing all matchings and degrees gives the star Gram. No isolated copy is possible, since all degrees are positive. Thus the limiting moments sum pairings of copies across groups weighted by $K$.

Singleton groups give Gaussian moments. For groups of $l_g$ copies of $A^{v_g}$, the limiting moments are the coefficients of $\prod_gt_g^{l_g}/l_g!$ in
\[
 \exp\Bigl(\sum_{g<g'}K_{v_gv_{g'}}t_gt_{g'}\Bigr).
\]
This follows by expanding each edge exponential and counting labeled pairings. It is also the expectation of the product of $\exp(t_gZ_{v_g}-K_{v_gv_g}t_g^2/2)$ for $Z\sim N(0,K)$. Taking two groups, one group with singleton factors, and only singletons evaluates all three terms of the squared difference in~\eqref{eq:A6}, giving zero in the limit. This proof permits singular $K$ and requires small cuts only for the individual copies.

\subsection{Polynomial construction and norm induction}\label{app:construction}
First use polynomial functions with the prescribed positive output scales and the tests~\eqref{eq:A3}. We construct polynomial surrogates. We will compare the Lipschitz iteration directly to these surrogates, so we require no stability assertion for unbounded polynomial dynamics.

Use script letters for tensors. Expand $f_j^h(\sigma_{j,h-1}z,\lambda_{ij})=\sum_lp_{ijl}^h\He_l(z)$, so that the first two coefficients are $\mu_i,d_i$. Begin with the scalar $\mathcal F^1_{ij}=f_j^1(\lambda_{ij})$. Put
\begin{equation}\label{eq:A7}
\begin{aligned}
 \mathcal F^h_{ij}&=\sum_lp_{ijl}^h(\mathcal U^{h-1}_{ij}/\sigma_{j,h-1})^{\odot l}\quad(h>1),\\
 Y^h_{ak}&=\sum_iB_{ai}\mathcal F^h_{ik},&G^h_{aj\alpha}&=\sum_kc_{jk\alpha}Y^h_{ak},\\
 \mathcal U^h_{ij}&=\sum_{a,\alpha}B_{ai}e_{a\alpha}\odot G^h_{aj\alpha},&\widetilde X^h_{ij}&=I(\mathcal U^h_{ij}).
\end{aligned}
\end{equation}
Use the power zero equal to $1$. No projection $\Pi$ enters the tensor recursion. Degrees are bounded inductively by one plus the input polynomial degree times the preceding output degree, starting at one.

In the estimates $C$ denotes a finite constant that can change between displays. At each time the four claims below concern a fixed channel, uniformly over the finite channel set. Induct on time, using all four at the preceding time. We give the product estimates explicitly, because symmetrizing two large factors alone would give no small operator bound.

\sub{Claim 1: bounded site norms and frequency energy} The inputs and outputs have uniformly bounded star norms, and $\sum_{a,k}\|Y_{ak}\|_*^2+\sum_{a,j,\alpha}\|G_{aj\alpha}\|_*^2=O(m)$. The bounded product inequality gives the input bound from the preceding outputs, including all powers and finite coefficients. At time one the finite types give it directly. Orthogonality of $B$ preserves the total squared norm, and the fixed coefficient map $c$ costs a constant. Place $e_{a\alpha}$ first before the final symmetrization. Its orthogonality across labels bounds the squared output norm by $Cm^{-1}\sum_{a,\alpha}\|G_{aj\alpha}\|_*^2$. Every output has zero scalar part.

\sub{Claim 2: small synthesis} Positive-degree inputs and all outputs have synthesis norm $o(\sqrt m)$. To synthesize a positive-degree product, expand into homogeneous factors before symmetrizing. Select one positive factor $A_i$ and collect the others, including bounded coefficients, into $A'_i$. The map $x\mapsto\sum_ix_iA_i\otimes A'_i$ factors through $\sum_ix_ie_i^{\rm site}\otimes A'_i$, of norm at most $\sup_i\|A'_i\|$ times $\|x\|$, followed by synthesis of $A$ on the site leg with the identity on the other legs. The first positive factor comes from the preceding outputs. The assertion holds for any ordering, finite sum and averaged permutation. At time one there are no positive-degree inputs.

Multiplying the synthesis map by $B^\top$ on the right preserves its norm. Each positive-degree Fourier component therefore has norm $o(\sqrt m)$ uniformly, by testing a unit vector. Its scalar counterpart has that bound from~\eqref{eq:A3}, since the scalar of $\mathcal F$ is precisely $\mu$. Consequently
\begin{equation}\label{eq:A8}
 \max_{a,k}\|Y_{ak}\|_*+\max_{a,j,\alpha}\|G_{aj\alpha}\|_*=o(\sqrt m).
\end{equation}
For the output at site weights $x_i$, orthogonality in the first leg gives squared norm at most $C\sum_a|(Bx)_a|^2\sum_\alpha\|G_{aj\alpha}\|_*^2=o(m)\|x\|^2$. Symmetrization is contractive. The proof for positive products also applies to formal derivatives of the input polynomial with respect to its preceding tensor argument.

\sub{Claim 3: small proper cuts of every output} In each homogeneous term put the new leg first and test the nonempty side $\mathcal S$ away from it against an arbitrary unit tensor $x$. Either side of a cut yields the same operator norm, by transposition. For a fixed site the squared contraction norm before symmetrizing is bounded by
\begin{equation}\label{eq:A9}
 \frac1m\sum_{a,\alpha}\|\langle G_{aj\alpha},x\rangle_{\mathcal S}\|^2\le\frac Cm\sum_{i,k}\|\langle\mathcal F_{ik},x\rangle_{\mathcal S}\|^2.
\end{equation}
Here take the required degree in each tensor. The new leg gives orthogonality, and exact flatness gives $1/m$. The inequality uses the fixed map $c$ and orthogonality of $B$ after contraction.

For each ordered product in the input, if $\mathcal S$ splits a factor, the map from the tested legs to the remaining legs is, up to permutations, a tensor product of the individual flattenings. Its operator norm is the product of their operator norms, by the singular value decomposition, even for a test tensor entangled across factors. A split factor has norm $o(1)$ by the preceding cut bound. Fully tested or untouched factors have bounded Hilbert norms. If $\mathcal S$ consists only of whole positive factors, collect them in $A_i$ and the rest in $A'_i$. The sum over $i$ is bounded by $\sup_i\|A'_i\|^2\sum_i|\langle A_i,x\rangle|^2=o(m)$, by the product synthesis estimate and duality. These bounds survive the finite sums and permutations by the triangle inequality in the direct sum over sites. Thus~\eqref{eq:A9} is $o(1)$ uniformly. The first output has only degree one and no proper cuts. Individual input products can have large proper cuts, which is why~\eqref{eq:A9} uses the averaged estimate.

\sub{Claim 4: small slices} The degree-one coefficient of the output at $(a,\alpha)$ is $B_{ai}(G_{aj\alpha})_0=o(1)$ uniformly, by~\eqref{eq:A8}. For degrees at least two use the one-leg cut on a basis vector. Equation~\eqref{eq:A4} and the fixed $|\Phi|$ give $\max_{i,j,a}\mathrm{sl}_a(\mathcal U_{ij})=o(1)$. Products inherit this estimate by the product rule and Claim~1, hence so do input Hermite powers. No small absolute slice bound on each unnormalized Fourier tensor is needed; the estimate for those tensors is next.

\subsection{Differentiating through a reused frequency}\label{app:reused}
We need more than a bound on the diagonal. We claim
\begin{equation}\label{eq:A10}
 \sum_{b',\beta}\max_{a,k}\|\nabla_{b'\beta}Y^h_{ak}\|_*^2=o(m).
\end{equation}
This implies the corresponding bound for $G$, with maximum over $a,j,\alpha$, by its fixed linear definition. We use $b'$ for a frequency, to distinguish it from the rate $b$. The first derivatives at time one vanish. At later times let $\partial\mathcal F^h_{ik}$ be the formal derivative of the first line of~\eqref{eq:A7} with respect to $\mathcal U^{h-1}_{ik}$, including the scale divisor. Set
\[
 \Gamma^k_{ac}=\sum_iB_{ai}B_{ci}\,\partial\mathcal F^h_{ik}.
\]
The scalar part is $(B\diag(d)B^\top)_{ac}/\sigma_{k,h-1}$. Each positive part is $o(1)$, by Claim~2 times the weight norm $1/\sqrt m$. Thus $\eta_m=\max_{a\notin E_m,c,k}\|\Gamma^k_{ac}\|_*=o(1)$. Differentiating~\eqref{eq:A7} before deletion gives exactly
\[
 \nabla_{b'\beta}Y^h_{ak}=\Gamma^k_{ab'}\odot G^{h-1}_{b'k\beta}+\sum_{c,\alpha}\Gamma^k_{ac}\odot e_{c\alpha}\odot\nabla_{b'\beta}G^{h-1}_{ck\alpha}.
\]
For $a\notin E_m$ put the displayed new leg first in the sum. The squared norm of the right side is at most
\[
 C\eta_m^2\Bigl(\|G^{h-1}_{b'k\beta}\|_*^2+\sum_{c,\alpha}\|\nabla_{b'\beta}G^{h-1}_{ck\alpha}\|_*^2\Bigr).
\]
Indeed the ordered terms are orthogonal in that leg before symmetrization, and each remaining product has the bounded product estimate. Replace the maximum over channels by a sum. The parenthesis summed over $b',\beta,k$ is $O(m)$, by Claim~1 and~\eqref{eq:A4}. For the omitted output frequencies use directly
\[
 \sum_{b',\beta}\max_{a\in E_m,k}\|\nabla_{b'\beta}Y^h_{ak}\|_*^2\le C\sum_{a\in E_m,k}\|Y^h_{ak}\|_*^2=o(m),
\]
by~\eqref{eq:A8} and the bounded cardinality, with zero contribution for the empty set. In particular this direct bound never propagates a large exceptional derivative through the recursion. The estimate for ordinary output frequencies already summed over every old frequency, including the exceptional ones. This proves~\eqref{eq:A10}, including the finite exceptional square.

\sub{Deletion} For each $\mathcal F^h,\mathcal U^h$ the sum over sites and channels of the squared star deletion errors is $o(m)$. Start with scalar inputs. In each subsequent product, internal collisions cost at most a constant times the preceding deletion errors in squared norm, by a telescoping expansion and bounded factors. Between distinct factors the collision bound of Section~\ref{app:tensors} and Claim~4 give $o(1)$ per site. Projection commutes with the frequency transform and the coefficient map, so the inherited squared errors for $Y,G$ total $o(m)$. In the output, before symmetrization, inherited errors are bounded at each site by $Cm^{-1}\sum_{a,\alpha}\|(1-\Pi)G_{aj\alpha}\|_*^2$. Collisions with the new leg cost at most
\[
 \frac Cm\sum_{a,\alpha,\beta}\|\nabla_{a\beta}G_{aj\alpha}\|_*^2=o(1),
\]
by~\eqref{eq:A10}, since that leg fixes the frequency $a$. Both estimates use orthogonality in the new leg. Projection commutes with symmetrization, which completes the induction.

\subsection{Multiplying by the actual mark}\label{app:mark}
Fix $a,j,h$ and abbreviate $G_\alpha=G^h_{aj\alpha}$. Split $\Pi G_\alpha$ into its part $G_\alpha^0$ avoiding $a$ and the part containing $a$ exactly once. With $\Upsilon_{\alpha\beta}=\nabla_{a\beta}\Pi G_\alpha$ the latter is exactly $\sum_\beta e_{a\beta}\odot\Upsilon_{\alpha\beta}$, by counting the unique occurrence; the derivative factor counting the possible positions cancels the averaging in this insertion. Each $\Upsilon_{\alpha\beta}$ avoids $a$ and is already projected. Hence
\[
 I(G_\alpha)=I(G_\alpha^0)+\sum_\beta\phi_\beta(a)I(\Upsilon_{\alpha\beta}),\qquad I(e_{a\alpha}\odot G_\alpha)=\phi_\alpha(a)I(G_\alpha^0).
\]
The second equality holds because insertion cannot rescue an internally repeated frequency. Subtract the summed second identity from $\sum_\alpha\phi_\alpha(a)I(G_\alpha)$, which is exactly $\sum_kL_{a,jk}I(Y^h_{ak})$. The discrepancy is
\[
 \mathcal E_{aj}=\sum_{\alpha,\beta}\phi_\alpha(a)\phi_\beta(a)I(\Upsilon_{\alpha\beta}).
\]
Condition on the mark at $a$. Independence across frequencies leaves every $I(\Upsilon_{\alpha\beta})$ with its original second moment. Bounded basis functions and the finite Cauchy--Schwarz inequality give
\[
 \E|\mathcal E_{aj}|^2\le C\sum_{\alpha,\beta}\E|I(\Upsilon_{\alpha\beta})|^2=C\sum_{\alpha,\beta}\|\Upsilon_{\alpha\beta}\|_*^2\le C\sum_{\alpha,\beta}\|\nabla_{a\beta}G_\alpha\|_*^2.
\]
The equality uses orthonormality and independence in~\eqref{eq:A5} on the \emph{other} frequencies. The final inequality uses entrywise deletion before slicing. No centering, factorization or orthogonality of the products $\phi_\alpha(a)\phi_\beta(a)$ is used. By~\eqref{eq:A10} and orthogonality of the inverse transform,
\begin{equation}\label{eq:A11}
 m^{-1}\E\|\widetilde X^h-MI(\mathcal F^h)\|_2^2=o(1).
\end{equation}
Here and below $I$ acts entrywise and the vector norm sums over all $mq$ coordinates.

\subsection{Grams and empirical convergence}\label{app:grams}
For the same channel $j$ and any times $h,u$, adjointness and the product rule give
\begin{equation}\label{eq:A12}
\begin{aligned}
 \langle\mathcal U^h_{ij},\mathcal U^u_{ij}\rangle_*&=m^{-1}\sum_{a,\alpha}\langle G^h_{aj\alpha},G^u_{aj\alpha}\rangle_*+(B^\top RB)_{ii},\\
 R_{ac}&=\sum_{\alpha,\beta}\langle\nabla_{c\beta}G^h_{aj\alpha},\nabla_{a\alpha}G^u_{cj\beta}\rangle_*.
\end{aligned}
\end{equation}
Here $R$ denotes a deterministic crossed Gram matrix. Differentiating the new leg gives the first term, by $B_{ai}^2=1/m$. Differentiating the old tensor gives the second term, after moving the other new leg across the inner product. By~\eqref{eq:A1} and orthogonality the first term is exactly
\begin{equation}\label{eq:A13}
 \sum_kT_{jk}\,m^{-1}\sum_i\langle\mathcal F^h_{ik},\mathcal F^u_{ik}\rangle_*.
\end{equation}
This step avoids any need for within-site cross-channel covariances.

The absolute values of the crossed terms must be controlled before site averaging. By the triangle inequality in $a$, the Cauchy--Schwarz inequality in $i$, and orthogonality,
\[
 m^{-1}\sum_i|(B^\top RB)_{ii}|\le m^{-1}\sum_a\Bigl(\sum_cR_{ac}^2\Bigr)^{1/2}.
\]
Put $\mathsf P_{ac}^2=\sum_{\alpha,\beta}\|\nabla_{c\beta}G^h_{aj\alpha}\|_*^2$ and $\mathsf Q_{ca}^2=\sum_{\alpha,\beta}\|\nabla_{a\alpha}G^u_{cj\beta}\|_*^2$. Then $|R_{ac}|\le\mathsf P_{ac}\mathsf Q_{ca}$, and the last bound is at most
\[
 m^{-1}\Bigl(\sum_{a,c}\mathsf P_{ac}^2\Bigr)^{1/2}\Bigl(\sum_a\max_c\mathsf Q_{ca}^2\Bigr)^{1/2}=o(1),
\]
by~\eqref{eq:A4}, Claim~1 and~\eqref{eq:A10}. In particular, control of the slices with $a=c$ alone would be insufficient.

Induct on the largest time to prove that the left side of~\eqref{eq:A12} differs from $C_j^{hu}$ by $o(1)$ in average absolute value. For the first time~\eqref{eq:A13} converges by type frequencies, and $R=0$. Suppose the assertion holds through time $h-1$. Along any sequence of sites where the earlier Gram and deletion errors vanish, Section~\ref{app:probability} gives joint moment convergence for the earlier evaluations, and~\eqref{eq:A6} applies to each divided by its prescribed scale. Thus
\begin{equation}\label{eq:A14}
 \frac1m\sum_{i,j}\E\bigl|I(\mathcal F^h_{ij})-f_j^h(\widetilde X^{h-1}_{ij},\lambda_{ij})\bigr|^2=o(1).
\end{equation}
Indeed the polynomial is a finite Hermite sum, types may be fixed on subsequences, and the errors are bounded uniformly by the moment bound and Claim~1. Specifically, let $a_{mi}$ be the sum of the earlier absolute Gram discrepancies and earlier output deletion norms at site $i$ in this channel. Its site average $b_m$ tends to zero, using the Cauchy--Schwarz inequality for the deletion norms. Remove the sites with $a_{mi}>\sqrt{b_m}+1/m$; their fraction is at most $\sqrt{b_m}$. On the rest the local squared error in~\eqref{eq:A14} tends uniformly to zero. Otherwise a subsequence $m_l$ and sites $i_{m_l}$ with that error bounded below would have $a_{m_li_{m_l}}\to0$ and, on a further subsequence, constant type, and applying~\eqref{eq:A6} there contradicts the lower bound. The uniform moment estimate controls the removed contribution. At time one~\eqref{eq:A14} is exact.

By~\eqref{eq:A5} and the deletion bound, substituting the expectation of the product of the two input evaluations into~\eqref{eq:A13} changes it by $o(1)$, by the Cauchy--Schwarz inequality. Equation~\eqref{eq:A14} at both times and the earlier joint moment limits now give $\E V_k^hV_k^u$ for the limiting channel average, using the common type in each product. This proves the induction by~\eqref{eq:A2}. Equations~\eqref{eq:A11} and~\eqref{eq:A14} and the bounded $\|M\|$ also give
\begin{equation}\label{eq:A15}
 m^{-1}\E\|\widetilde X^h-Mf^h(\widetilde X^{h-1},\lambda)\|_2^2=o(1).
\end{equation}

For empirical concentration let $S_h$ synthesize the output tensors over sites in channel $j$. The cross-site Gram has $\|S_h^*S_u\|_{\rm HS}^2\le\|S_h\|^2\|S_u\|_{\rm HS}^2=o(m^2)$, by Claims~1 and~2. Apply the preceding selection rule on the $m^2$ ordered pairs, taking as error the two marginal sums of Gram discrepancies and deletion norms through the current time plus the sum of absolute cross-site Grams. Its average tends to zero, by the one-site result and the displayed Frobenius bound divided in norm by $m$. Section~\ref{app:probability} applied jointly yields two independent Gaussian trajectories along such pairs. The expectation of any empirical polynomial moment weighted by a type indicator converges by the one-site result. Its variance tends to zero, since the averaged covariance over pairs vanishes, using uniform higher moments on the exceptional pairs. This proves convergence in probability of all the marked moments for the surrogate. The target is determined by these moments, since the finite type and Gaussian joint law has a finite moment generating function near zero. Along any subsequence take a further subsequence with almost sure convergence of all countably many monomial moments. Bounded second moments give tightness, and higher moments allow passage of every moment to weak limit points. Uniqueness gives weak convergence, and second moment convergence gives Wasserstein-2 convergence.

\subsection{Lipschitz comparison, types and conditioning}\label{app:lipschitz}
Use the complete orthogonal Hermite basis of $L^2$ of a standard normal. At each time after the first and in each channel, truncate the standardized functions by type at degree $d\ge1$, using the original $\sigma$ to convert back to physical arguments. For positive $v_{jh}=\E(V_j^h)^2$ multiply the whole truncated input in that channel and time by $\sqrt{v_{jh}/v_{jh,d}}$, where $v_{jh,d}$ is its unscaled second moment with the prescribed normal marginal and limiting types. For sufficiently large $d$ this is defined and tends to one. The two arrays in~\eqref{eq:A3} are multiplied by that common factor. If $v_{jh}=0$, every positive-mass type has the zero function, by continuity and full Gaussian support, or zero first input. Use its zero polynomial and retain ordinary truncations on zero-mass types. No division by a zero input moment occurs. The truncations preserve the two tested coefficients there too. Keep time one unchanged. A zero output scale lies outside the positive-scale hypothesis.

By induction~\eqref{eq:A2} has exactly the original marginal variances for every such approximation, and its temporal covariances converge to the original ones. In each product replace the approximants by the true functions at the approximating Gaussian pair, using the Cauchy--Schwarz inequality and the fixed marginal approximation errors. For the true functions, converging covariance matrices give $L^2$ convergence of coupled Gaussian inputs via their positive square roots, including at singular limits. Lipschitz continuity and the Cauchy--Schwarz inequality give convergence of the product means. This proves the induction.

Run the true iteration and the degree-$d$ surrogates on common marks. Write $e_h=m^{-1/2}\|X^h-\widetilde X^h_d\|_2$. With $\operatorname{Lip}$ the largest true Lipschitz constant and $p_d^h$ the rescaled polynomials,~\eqref{eq:A15} gives at each fixed $d$
\[
 e_h\le\operatorname{Lip}\,e_{h-1}+m^{-1/2}\|(f^h-p_d^h)(\widetilde X_d^{h-1},\lambda)\|_2+o_{\PP}(1).
\]
The first input gives equality of the first outputs. The middle term squared tends in probability to the sum over channels of the Gaussian-type squared approximation errors, by empirical convergence and uniform integrability in probability from higher empirical moments. The sum tends to zero as $d\to\infty$. Finite iteration gives $\lim_{d\to\infty}\limsup_{m\to\infty}\PP(\max_he_h>\epsilon)=0$ for each $\epsilon>0$. Coupling trajectories by site and using the convergence of the Gaussian covariances proves Lemma~\ref{lem:channel}.

Zero-mass types contribute nothing to limiting averages, by bounded moments at fixed truncation and the final comparison. Random types independent of the frequency marks may be conditioned on when the frequencies of the types and the tests converge in probability. From any subsequence extract one with almost sure convergence of these data and integrate the resulting conditional error probabilities by bounded convergence. A prescribed pattern $\mathcal I$ of the bits at the constant frequency, when present, has fixed probability $b^{|\mathcal I|}(1-b)^{q-|\mathcal I|}>0$. Run with the functions for that pattern fixed throughout the unconditioned analysis, and divide the unconditional error probability by the pattern probability. This works for any fixed number of prescribed frequencies and avoids changing the centering $J$.

\subsection{Interfaces to the two scalar uses}\label{app:interfaces}
Here the local input denoted by $Y$ in the applications is the function $f$ of Section~\ref{app:statement}, distinct from the Fourier tensors of~\eqref{eq:A7}. These checks concern the iteration with independent base marks at its candidate rate. Padding, thinning and reserve repair in the threshold arguments are separate. In both uses take a fixed positive solution of the scalar equations for a specified pattern, including any fixed support weight perturbation. This checks the iteration conditional on those scalar data, without assuming convergence at growing depth.

Write $s$ for support membership, $\epsilon$ for the prescribed sign and $a_*$ for the support weight (normally one). In channel $j$ suppress subscripts and put
\begin{gather*}
 \sigma=\theta Dt,\quad w=\theta D^2/J,\quad c=u+v/w,\\
 C=a_*s\epsilon+(1-s)\clip_1(tN+c),\quad g=C-u,\quad Y=(Dg-X)/J,\quad X=\sigma N.
\end{gather*}
Clipping projects onto $[-1,1]$. The input function is $Y$ of the preceding $X$, with $N=X/\sigma$. All local parameters take finitely many fixed values, $J,\theta,D,t$ are positive, and the functions are Lipschitz. Their first standardized coefficient is $\sigma$ times the expected physical derivative
\[
 \partial_XY=J^{-1}\bigl(\one_{\{s=0,\ |tN+c|<1\}}/\theta-1\bigr).
\]
The derivative equation $(1-\rho)\E_{s=0}\PP_N\{|tN+c|<1\}=\theta$ makes its limiting average zero. The conditional expectation here averages the shifts on the off-support types. Start with a fair independent auxiliary sign times $\sqrt{\E Y_j^2}$ in each channel. The variance equation $\sigma_j^2=\sum_kT_{jk}\E Y_k^2$ supplies the first and all subsequent scales. The initial signs can be included in the finite types, independently of the mask. Their mean test and limiting proportions follow by bounded concentration, and the tests for later functions ignore the auxiliary sign. In the checks below, a normalized average of bounded independent terms, or of bounded values sampled without replacement at a fixed positive density, has deviation probability at most $2\exp(-cmx^2)$ at tolerance $x$, by Hoeffding's inequalities. One may take $x=C\sqrt{\log m/m}$ for sufficiently large $C$ and a union bound over $O(m^2)$ tests. Channel restriction in a uniform support on $mq$ slots is handled by weights zero off that channel, with $q$ fixed.

\sub{Split interface} The base has a constant row, after column modulation by the first distinguished row where necessary; this preserves orthogonality and entry magnitudes. In each channel $u,v$ are constants. The mean of $Y$ over the normal is a linear combination of $1,s,s\epsilon$, with limiting average zero by $\E g=0$. In the modulated frame the construction of Section~\ref{sec:tworows} makes the signs independent with constant channel means $(\alpha\pm\beta)/\rho$, and the support uniform and independent of the signs. Two facts follow, uniformly over the base rows $a,c$ and the channels, with probability tending to one:
\begin{enumerate}
\item[(i)] $\max_{a,c}|(B\diag(s)B^\top)_{ac}-\rho\one_{a=c}|=o(1)$;
\item[(ii)] the nonconstant normalized coefficients of $s\epsilon$ vanish uniformly: $\max_{a\ne0}|(B(s\epsilon))_a|/\sqrt m=o(1)$, where $0$ is the constant row.
\end{enumerate}
For (i), the entry is $m^{-1}\sum_i(mB_{ai}B_{ci})s_i$, a normalized average of the bounded values $mB_{ai}B_{ci}=\pm1$ sampled without replacement at the support density. Its mean is $\rho_m\one_{a=c}$ with $\rho_m\to\rho$ the support fraction, by orthogonality. The deviation bound above at $x=C\sqrt{\log m/m}$ and the union bound over the $O(m^2)$ pairs give (i). For (ii), first the signs: $m^{-1}\sum_i\sqrt mB_{ai}(\epsilon_i-\E\epsilon_i)$ is an average of bounded independent terms, so it is $O(\sqrt{\log m/m})$ for all $a$ outside summable probabilities, which holds along the fixed prescription sequence of Section~\ref{sec:tworows}. Since $\E\epsilon_i$ is constant in each channel and $\sum_iB_{ai}=0$ for $a\ne0$, also $m^{-1}\sum_i\sqrt mB_{ai}\epsilon_i=O(\sqrt{\log m/m})$. Then, for the fixed signs, $m^{-1}\sum_i\sqrt mB_{ai}\epsilon_i(s_i-\rho_m)$ is a normalized average of bounded values sampled without replacement, hence $O(\sqrt{\log m/m})$ for all $a$ with probability tending to one, and its centering $\rho_m\,m^{-1}\sum_i\sqrt mB_{ai}\epsilon_i$ is $O(\sqrt{\log m/m})$. This gives (ii). Fact (ii) gives the required nonconstant mean coefficients of $s\epsilon$. Testing (i) against the constant row, $(B\diag(s)B^\top)_{a0}=(Bs)_a/\sqrt m$, gives the required nonconstant coefficients of $s$. The derivative array is a linear combination of $1,s$ with limiting mean zero, so (i) gives the full derivative test. For the split pair the modulated prescriptions have channel means $(\alpha\pm\beta)/\rho$, and the other coefficients vanish after normalization by orthogonality and concentration. The support and signed means determine the proportions of the three relevant types (off support, positive, negative).

\sub{Mixed interface} Use the sign patterns of the bounded list $E_m$ of exceptional base rows to refine the types. The mean equation $g\perp E$ gives the normalized mean test on those rows, since $X$ has mean zero. The other mean coefficients and the first coefficients outside the exceptional square are exactly the mean and Jacobian tests there, the latter multiplied by $\sigma$. There are no distinct slots in a scalar block. Section~\ref{app:reused} covers the square itself. It would be unjustified to infer the unrestricted derivative test merely from a zero average derivative. For example a term proportional to $fg$ in the derivative array can survive at the $(f,g)$ entry. This use needs the explicit finite-square estimate.

\sub{The Paley example} Take the constant row and the two distinct finite sign rows $f,g$ of the normalized Paley base. This covers the single-channel experiment and the two physical channels of the common matrix. Before the mask, fix typical signs with given conditional mean $(\alpha f+\beta g)/\rho$ in each channel. The pattern proportions are fixed by balance and orthogonality. Concentration for the sign choices and then for the uniform support gives, for each type indicator, the required weighted averages up to $o(1)$ uniformly over the one-row and two-row tests. The deterministic expectations are functions of $(f,g)$, hence linear combinations of $1,f,g,fg$. A normalized average of any such monomial times a tested row outside the three, or times two distinct tested rows with at least one outside, is $O(m^{-1/2})$. Indeed cancel duplicate sign rows; at least one nonconstant factor survives. On the finite field of odd prime order $p=m-1$, outside at most four diagonal exceptions and the extra column, the product is, up to a sign, the quadratic character of a product of $d$ distinct linear factors, $1\le d\le4$. We use the classical Weil bound for multiplicative character sums~\cite[Theorem~5.41]{LN} as an external input here: for the quadratic character $\chi$ of this field, extended by zero, and a squarefree polynomial $P$ of degree $d\ge1$, $|\sum_x\chi(P(x))|\le(d-1)\sqrt p$. All roots here are distinct, so the polynomial is not a constant times a square. The exceptional entries change the sum by $O(1)$. Equal tested rows give the average derivative exactly. This checks all required tests, including all statuses of the finitely many exceptional rows, by Section~\ref{app:lipschitz}. The construction can fix both coupled prescriptions at once, by summable sign-choice bounds. The uniform-support tests then hold in probability. No assertion about general vector blocks is used.

\section{The separation computations}\label{app:separation}

This appendix proves Theorem~\ref{thm:tworows}. It uses Lemma~\ref{lem:channel} and the random-support repair of Section~\ref{sec:repair}, and the notation of Table~\ref{tab:notation}.

\subsection{Scalar equations}\label{app:scalar}
In the split case modulate the columns by $f$ and multiply the signal by those signs. This preserves the optimization problem. The base now has a constant row at the old label of $f$. Use only this exceptional base frequency. In the mixed case keep the base unchanged and mark the three base frequencies $0,f,g$. For either case let $E$ span the marked base sign rows separately in each channel, with inner product given by the site average and channel \emph{sum}. Coefficients in this basis have the Euclidean metric. For each prescribed pattern of the actual bits at these frequencies, write $E=R\oplus K$ for the measured and unmeasured Walsh directions. These are exact row and kernel directions at every size.

All site expectations in a channel use the limiting type law, retaining the marked base signs, the support bit $s$ and the sign $\epsilon$ in the current coordinates. The support probability conditional on each pattern is $\rho$. Let $l$ be the orthogonal projection of the signed-support means onto $E$; its coordinates are the limiting site averages of each marked sign times $s\epsilon$ in each channel. At the candidate base rate $b$ use the diagonal $D>0$ with $\det D=1$, and the means $J_j$, complements $\theta_j$ and covariances $T_{jk}$ of Section~\ref{app:statement}. These averages are taken \emph{before} conditioning on the exceptional bits.

For a support weight $a_*$ near one we seek $t_j>0$, $u\in R$, $v\in K$, $b$ and $D$ satisfying the following equations. Suppress $j$ in scalar site formulas, take $Z$ standard normal independent of the types, and set
\begin{gather*}
 w=\theta D^2/J,\quad c=u+v/w,\quad X=\theta DtZ,\\
 C=a_*s\epsilon+(1-s)\clip_1(tZ+c),\quad g=C-u,\quad Y=(Dg-X)/J.
\end{gather*}
Require
\begin{equation}\label{eq:B1}
 g\perp E,\qquad\PP(s=0,\ |tZ+c|<1)=\theta_j,\qquad(\theta_jD_jt_j)^2=\sum_kT_{jk}\E Y_k^2.
\end{equation}
The first equation is on means. Let $\mathsf k=D(X-\theta Y)=w(tZ-g)$. Then $\mathsf k+v=w(tZ+c-C)$, $\mathsf k\perp E$ in expectation, and $\E XY=0$ in each channel by the derivative equation. Thus
\[
 \sum_j\E[g_j\mathsf k_j]=\sum_j\E[(J_jY_j+X_j)(X_j-\theta_jY_j)]=0,
\]
by the variance equation and $\sum_jT_{jk}=J_k\theta_k$. Orthogonality gives $\sum_j\E[C_j(\mathsf k_j+v_j)]=0$. Off the support the product equals $|\mathsf k+v|$ by clipping. Also $J_j>\rho$, so $b=\tfrac12\sum_jJ_j>\rho$, by the expected projection rank.

\subsection{Why these equations give a threshold}\label{app:threshold}
Use the local solution proved in Section~\ref{app:existence}. At each base frequency project onto the span of the selected Walsh rows scaled by $D$ and conjugate back along $B$. Call the resulting projection $\mathcal P$. Its range is the measured space multiplied by $D$ in channel coordinates. Lemma~\ref{lem:channel} applies to $M=\mathcal P-J$ and $X^{h+1}=MY(X^h)$, with the initialization of Section~\ref{app:interfaces}. In the mixed case retain the finite exceptional square of Section~\ref{app:reused}. All limits here condition on a prescribed bit pattern of fixed positive probability, with the parameters fixed for that pattern before the unconditioned invocation.

The limiting second moments of successive differences $e_j^h=\E(X_j^h-X_j^{h-1})^2$ satisfy $e_j^{h+1}=\sum_kT_{jk}\E(Y_k^h-Y_k^{h-1})^2$. Since $\partial_XY=(\one_{\{s=0,\ |tZ+c|<1\}}/\theta-1)/J$, its mean square is $1/(J\theta)$. Conditional Hermite expansion at the common scale bounds the squared input difference by $e_j^h/(J_j\theta_j)$, strictly whenever $e_j^h>0$. Indeed $1-x^d<d(1-x)$ for $d\ge2$ and $-1\le x<1$, and clipping has nonlinear mass on the positive off-support fraction. Summing and using the column sums of $T$ gives strict decrease of $\sum_je_j^h$ away from zero. The loss is continuous in the two correlations and has a positive minimum on each compact set with sum bounded away from zero. Hence the sum tends to zero after the dimension limit.

For a sufficiently late fixed step, the exact measured-space and kernel vectors
\[
 D^{-1}\mathcal PY+u,\qquad-D(I-\mathcal P)Y+v
\]
approximate $C$ and $\mathsf k+v$ respectively to an arbitrarily small fixed normalized Euclidean error with high probability. Indeed substitute $\mathcal PY=JY+X^{h+1}$ and replace $X^{h+1}$ by $X^h$ at that cost. The orthogonal complement of the scaled measured space is the inverse scaling of the original kernel.

Above the rate at $a_*=1$, use $a_*>1$ close enough that the base rate is still below $\delta$. Apply Section~\ref{sec:repair} to the first comparison, correcting on the support and leaving an off-support error less than $a_*-1$; the residual is chosen before the independent reserve. Divide by $a_*$ and use support injectivity. Below the threshold choose $a_*<1$ with base rate above $\delta$. The expected off-support term is strictly positive by the Gaussian tails, so the signed support term is strictly negative by Section~\ref{app:scalar}. Raising its weight back to one makes the derivative strictly negative. The empirical limit and the normalized Euclidean comparison preserve this strict sign for the exact kernel vector.

Use the fixed-support-count version of Section~\ref{sec:counts} and the joint law of the base mask and support for repair. The successive choices are the rate slack, the reserve rate, an arbitrary reserve failure tolerance, the normalized error tolerance and finally the finite iteration count. Exclude exceptional bits from the reserve at bounded probability cost. On the ordinary rows couple to the desired count by uniform padding above or thinning below, with overshoot probability tending to zero by the fixed rate slack. The ordinary rows outside the exceptional set remain exchangeable. Monotonicity in measurements preserves the witnesses. This proves the conditional thresholds at all strict inequalities: the threshold for a pattern is the base rate $b$ of the solution of~\eqref{eq:B1} at $a_*=1$.

\subsection{Common and separate scales}\label{app:scales}
Condition on observing the two distinguished rows in each experiment. Put $l_1=\alpha+\beta$ and $l_2=\alpha-\beta$. In a scalar type of signed support mass $l_i$, define at $t>0$
\[
 C=s\epsilon+(1-s)\clip_1(tZ+c),\quad\E C=c,\quad g=C-c,\qquad\theta=(1-\rho)\PP(|tZ+c|<1),\quad J=1-\theta,
\]
\[
 e_i(t)=\E g^2/t^2-\theta,\qquad d_i(t)=\E(tZ-g)^2/t^2=J+e_i(t).
\]
The equation for $c$ is a contraction of factor at most $1-\rho$. It is stationarity of the squared distance in translation, strictly convex from the support term. Write the loss in reciprocal scale and translation $c/t$ as the mean square distance from $Z+c/t$ to the support point $\epsilon/t$ or the off-support interval $[-1/t,1/t]$. Differentiation at the optimizing translation and $\E(tZ-g)=0$ give
\[
 \partial_{\log t}d_i=-2e_i,\qquad-t^2e_i=\E[(tZ-g)C]=l_ic-\rho+(1-\rho)\E(|tZ+c|-1)_+.
\]
For the first equality use $\E[Zg]=t\theta$ and the distance derivative in reciprocal scale. In the second, the off-support product is the magnitude of the residual.

In the split case the two types are the physical channels and $v=0$, so the equations apply at the two possibly different scales $t_i$ of~\eqref{eq:B1}, with
\[
 b_W=(J_1+J_2)/2.
\]

In the mixed case the types are the two values of $fg$, after multiplying the local scalar variables by $f$. This is a change of variables inside the expectation. Each physical channel sees both types equally. Put
\[
 b_P=\min_{t>0}\tfrac12(d_1(t)+d_2(t)).
\]
For small biases the minimum is near $t_0$, the reciprocal of the unique Gaussian minimizer. Indeed as $1/t\to\infty$ the support sign variance, uniformly positive at small bias, gives coercivity even after translation. As $1/t\to0$ the value tends uniformly to one, since $|c|\le1$ and $|g|\le2$. Use compact convergence between these ends. The curvature in log scale at zero bias is $2\kappa>0$, by the derivatives in Section~\ref{app:existence}. At the minimum the mean of the two $e_i$ is zero. Thus $b_P$ is the mean of the two $J$ values.

To verify that this scalar answer solves the mixed system, take $D=I$, both physical scales equal to that $t$, $v=0$, and in both physical channels $u=fc_{fg}$, using the two optimizing shifts. It is a linear combination of $f,g$ in the common channel, so it lies in $R$ regardless of the four remaining bits. The conditional mean of $C-u$ vanishes in every pattern. The derivative equation holds, since its probability is the average over the two types. In each physical channel $\E g^2=(1-b_P)t^2$, by the zero mean of the $e_i$. With $b=b_P$, $J_j=b$, $\theta_j=1-b$, $T_{jk}=b(1-b)/2$ and $\E[Zg]=t(1-b)$ this gives $\E Y_j^2=(1-b)t^2/b$, proving~\eqref{eq:B1}. The local uniqueness below identifies this solution and allows perturbation of the support weight.

\subsection{Existence and the quadratic gaps}\label{app:existence}
Fix one bit pattern. In~\eqref{eq:B1} the means projected onto $E$ involve the signs only through $l$. In the second moments, the support term involving a sign to the first power pairs it with $u$, which lies in $E$, and the squared sign is one. The pattern proportions and conditional support probabilities are fixed. Thus the system depends smoothly on the small masses and on the weight near $a_*=1$, by Gaussian integration at positive scales. The number of equations equals the number of parameters, namely $\dim E$ mean equations and four scalar derivative and variance equations, for $u,v,b,\log D_1=-\log D_2,t_1,t_2$.

Put $p_0=1-\rho$, $\Theta(t)=p_0\PP(|tZ|<1)$, $\Theta_2(t)=p_0\E[Z^2\one_{|tZ|<1}]$ and $\Xi(t)=\rho+p_0\E\clip_1(tZ)^2$. The base solution is $D=I$, $u=v=0$, $t_j=t_0$, $b=b_0=\Delta(\rho)$ and $\theta_0=1-b_0=\Theta(t_0)$. Section~\ref{sec:calib} gives $\Xi(t_0)=t_0^2\Theta(t_0)$. The log-scale derivatives are $\Theta'=\Theta_2-\Theta$ and $\Xi'=2t^2\Theta_2$. In particular
\[
 \kappa=\Theta(t_0)-\Theta_2(t_0)=2p_0\phi(1/t_0)/t_0>0
\]
for the standard normal density $\phi$. At zero bias $e_i=\Xi/t^2-\Theta$ has derivative $-\kappa$ at $t_0$, giving the stated curvature.

Check the null differential at fixed data. The mean equation gives $-b_0\,\mathrm du+b_0\,\mathrm dv=0$ in $E$, hence both vanish by orthogonality. Write $\dot D_j=\mathrm d\log D_j$ and $\dot t_j=\mathrm d\log t_j$, with $\sum_j\dot D_j=0$. Enumerating the two singleton projections onto $(D_1,\pm D_2)$ together with the full and empty projections gives
\[
 \mathrm dJ_j=\mathrm db+2b_0\theta_0\dot D_j,\qquad\mathrm dJ_j=\kappa\dot t_j,
\]
where the second identity comes from the derivative equation. Project the logarithmic variance differential onto the zero-average channels, denoted by $\perp$. At the base all entries of $T$ are identical, so variation of the input second moments has no such component. The remaining variation on the right is the logarithmic derivative of the row sum $J_j\theta_j$. This gives
\[
 2(\dot D_j+\dot t_j^\perp-\mathrm dJ_j^\perp/\theta_0)=(1/b_0-1/\theta_0)\,\mathrm dJ_j^\perp.
\]
Substitution gives $\dot t_j^\perp=\dot D_j=0$. For the common differential, $D=I$ to first order and $1-b=\Theta(t)$. Directly $\E Y^2=(\Xi(t)-\Theta(t)^2t^2)/b^2$ along this branch at zero bias. Thus the common variance equation reduces, up to a nonzero factor, to $\Xi(t)-t^2\Theta(t)=0$. Its log-scale derivative is $-\kappa t_0^2$, so the common differential and $\mathrm db$ vanish. The implicit function theorem gives a unique smooth branch near the base for each of the finitely many patterns, including both weight perturbations.

At $a_*=1$ simultaneous sign reversal of the masses negates $u,v$ and preserves the other parameters. In the coefficient metric the linear mean equation $l-b_0u+b_0v=0$ yields
\[
 c=l_R/b_0-l_K/\theta_0+O(\|l\|^3).
\]
Let bars denote averages over channels and their site patterns, let $\zeta_j=\log(t_j/t_0)$ denote the scale deviations, and identify $l$ with its function in $E$. The zero pairing of Section~\ref{app:scalar} reads
\[
 0=\sum_jw_j\bigl[\E(s\epsilon c)-\rho+p_0\E(|t_jZ+c|-1)_+\bigr].
\]
Here the last expectation averages the shifts over patterns and the normal, using the conditional support probability $\rho$. Each bracket vanishes at the base and starts at second order. The log-scale and second shift derivatives of the tail term there are $t_0^2\kappa$ and $\kappa$. For $1-p_0\PP(|tZ+c|<1)$ they are $\kappa$ and $\kappa/t_0^2$, by differentiation of the normal distribution. Hence
\[
 0=\overline{lc}+t_0^2\kappa\bar\zeta+\tfrac12\kappa\overline{c^2}+O(\|l\|^4),\qquad b-b_0=\kappa\bar\zeta+\frac\kappa{2t_0^2}\overline{c^2}+O(\|l\|^4).
\]
Eliminating the scale gives
\[
 b=b_0+\frac1{2t_0^2}\Bigl(\frac{\|l_K\|^2}{\theta_0}-\frac{\|l_R\|^2}{b_0}\Bigr)+O(\|l\|^4).
\]
In either experiment the two nonzero Walsh coordinates in this metric are $\sqrt2\alpha,\sqrt2\beta$. Any pattern missing at least one of them therefore raises the threshold by at least a fixed positive multiple of $r^2$ relative to the both-in threshold, for small $r$ on the fixed ray.

\subsection{An exact identity and the first nonzero difference}\label{app:exact}
For the split solution abbreviate $e_i=e_i(t_i)$, and write
\[
 \varsigma=b(1-b),\qquad\psi=\frac{D_1^2-D_2^2}{D_1^2+D_2^2},\qquad a_i=J_i\theta_i,\qquad x_i=w_it_i^2.
\]
Enumerating empty, single and double selection gives
\[
 J_1=b+\varsigma\psi,\quad J_2=b-\varsigma\psi,\quad T_{12}=\varsigma(1-\psi^2)/2,\quad T_{ii}=a_i-T_{12}.
\]
Indeed each single selection projects onto a vector proportional to $(D_1,\pm D_2)$. The left sides of the variance equations are $a_ix_i$. Integration by parts gives $\E Y_i^2=x_i(1+e_i/a_i)$. Sum the equations and then take the first, to get
\[
 x_1e_1+x_2e_2=0,\qquad T_{12}(x_1-x_2)=x_1e_1\{1-T_{12}(1/a_1+1/a_2)\}.
\]
Two useful cancellations are
\begin{gather*}
 1-T_{12}(1/a_1+1/a_2)=3\varsigma\psi^2+O(\psi^4),\\
 \log(w_1/w_2)=2[\operatorname{arctanh}\psi-\operatorname{arctanh}(b\psi)-\operatorname{arctanh}((1-b)\psi)]=2\varsigma\psi^3+O(\psi^5).
\end{gather*}
For the first use $a_{1,2}=\varsigma[1\pm(1-2b)\psi-\varsigma\psi^2]$. Both estimates are uniform near the interior base point.

\sub{Expansion} Let $r=\alpha+\beta$. Smoothness and parity give $\psi,e_i=O(r^2)$. Hence $\mathsf L=\log(x_1/x_2)=O(r^6)$ and
\[
 \log(t_1/t_2)=\mathsf L/2-\varsigma\psi^3+O(r^{10}).
\]
Put $\bar t=\sqrt{t_1t_2}$ and $\xi=\frac12\log(t_1/t_2)$. The weighted identity gives $e_1(t_1)+e_2(t_2)=(1-\exp\mathsf L)e_1(t_1)=O(r^8)$. At a common log scale $y=\log\bar t$ the two derivatives of $e$ in $y$ differ by $O(r^2)$, since the one-channel function is smooth and even in its own signed mass. Thus shifting the arguments by $\xi,-\xi$ changes the sum by $O(r^2|\xi|+\xi^2)=O(r^8)$. The common-scale mean is $O(r^8)$ too. The envelope identity and a curvature bounded above and away from zero imply a log-scale error $O(r^8)$ and an objective excess $O(r^{16})$ at $\bar t$. Expand both objectives to first order in the opposite shifts, with remainder $O(\xi^2)=O(r^{12})$. Using the envelope identity and $e_2(t_2)=-e_1(t_1)+O(r^8)$ gives
\[
 \tfrac12[d_1(t_1)+d_2(t_2)]=b_P-e_1\log(t_1/t_2)+O(r^{12}).
\]
But this left side equals $b_W+(1-\exp\mathsf L)e_1/2$. Consequently
\[
 b_W-b_P=\varsigma\psi^3e_1+O(r^{12}).
\]
Set $b_0=\Delta$, $\varsigma_0=b_0(1-b_0)$ and $\Omega=(l_1^2-l_2^2)/b_0^2=4\alpha\beta/b_0^2$. Since $c_i=l_i/b_0+O(r^3)$ and the log scales differ by $O(r^6)$, the shift derivatives computed in Section~\ref{app:existence} give
\[
 \psi=\frac{\kappa\Omega}{4\varsigma_0t_0^2}+O(r^4),\qquad e_1=-\frac{(b_0+\kappa/2)\Omega}{2t_0^2}+O(r^4).
\]
In the second formula subtract the two identities for $-t_i^2e_i$, then use $e_1+e_2=O(r^8)$. Thus
\[
 b_W-b_P=-\frac{\kappa^3(b_0+\kappa/2)}{128\,\varsigma_0^2t_0^8}\Bigl(\frac{4\alpha\beta}{b_0^2}\Bigr)^4+O(r^{10})<0
\]
for fixed sufficiently small biases on the stated ray. First fix these constants, then take the dimension limit.

By Section~\ref{app:existence} every other split threshold is above $b_P$ for sufficiently small fixed masses, since the quadratic gaps dominate this eighth-order width. The mixed both-in threshold is independent of the four other bits, and omission only raises it. Thus throughout the specified open interval the split experiment succeeds precisely on the both-in event, up to vanishing error probability, while the mixed experiment fails with probability tending to one. The probability of including both rows tends to $\delta^2$ for either row model. Conditioning on any further fixed statuses costs only a bounded factor. This proves Theorem~\ref{thm:tworows}.

The numbers $\alpha,\beta$ in the coefficient are whole-matrix averages. For instance, after split modulation $W(l_1,l_2)^\top=\sqrt2(\alpha,\beta)^\top$, which accounts for the factor $1/2$ in Section~\ref{app:existence} relative to the whole-matrix normalization.

\section*{Formal verification}
The release repository contains a Lean~4 formalization with Mathlib (directory \texttt{lean/}). Its build compiles every Lean file in it, contains no unproved statement, and every formal proof uses only Lean's standard axioms. Table~\ref{tab:lean} lists its coverage; the repository's README names the formal declarations.

\begin{center}\small\inlinetable
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright}p{.3\textwidth}>{\raggedright}p{.1\textwidth}>{\raggedright\arraybackslash}p{.5\textwidth}}
\hline
Result & Proof in the paper & Formalized in Lean~4\\
\hline
Theorem~\ref{thm:A} & yes & partial: (3)~$\Rightarrow$~(1); statement (2) for Bernoulli sampling at constant rates, from four inputs that the paper derives from (1) and~\eqref{eq:S}\\
Theorem~\ref{thm:B} & yes & partial: the variance step of the converses in (i) and (ii), at fixed counts and at constant Bernoulli rates\\
Theorems~\ref{thm:C} and~\ref{thm:D} (Theorems~\ref{thm:onerow} and~\ref{thm:tworows}) & yes & partial: the deterministic certificate and kernel-witness steps shared with Theorem~\ref{thm:A}\\
Corollary~\ref{cor:dct} & yes & partial: its first sentence (the bounds~\eqref{eq:S} for the DCT-II) and the necessity half of its recovery criterion\\
Lemma~\ref{lem:eval} & yes & partial: polynomial forms of the derivative energy identity and the product bound used in its proof\\
Lemma~\ref{lem:query} & yes & partial: polynomial forms of energy estimates used in its proof\\
Lemma~\ref{lem:channel} & yes & partial: polynomial forms of the product bound and of Parseval for the base matrix, and the Cauchy--Schwarz bound on the crossed Gram term\\
Lemmas~\ref{lem:merge} and~\ref{lem:repair}; Proposition~\ref{prop:gap} & yes & no\\
\hline
\end{tabular}
\caption{Coverage of the Lean formalization.}\label{tab:lean}
\end{center}

The formal proofs check the necessity half of Theorem~\ref{thm:A}, the deterministic steps that turn four probabilistic inputs into its statement (2) for Bernoulli sampling at constant rates, the variance step behind the converses of Theorem~\ref{thm:B}, the entry bounds of the DCT-II and polynomial forms of the tensor energy estimates of Section~\ref{sec:tensors}. The inputs are an approximate dual witness and an approximate kernel witness (Sections~\ref{sec:witness}--\ref{sec:calib}), a spectral gap on the support (Section~\ref{sec:gap}) and the reserve repair of Lemma~\ref{lem:repair}; the paper derives them from (1) and~\eqref{eq:S}, and they are not formalized. The rest, from the pairing lemma and the limit laws for tensor evaluations to the regression and threshold analysis, is mostly probability and asymptotic analysis; formalizing it was outside the budget for this release. Process-separated AI reviews checked the paper's proofs; no independent human expert has examined them.
\begin{itemize}
\item \emph{Theorem~\ref{thm:A}.} The implication (3)~$\Rightarrow$~(1) is proved for fixed counts and for Bernoulli sampling at constant rates or at rates tending to the limits, for every sequence of real orthogonal matrices, without~\eqref{eq:S}, together with an explicit instance of the failure of Section~\ref{sec:converse}. Statement (2), for Bernoulli sampling at constant rates, is derived from the four inputs through the dual-certificate criterion of Section~\ref{sec:geom} and the conversion of Section~\ref{sec:conversion}; the formalization contains no example satisfying the inputs. Statement (2) at fixed counts or varying rates is not formalized.
\item \emph{Theorem~\ref{thm:B}.} The statistic $\sum_{a\in R}v_a^2$ of Section~\ref{sec:calibrated} tends in probability to the sampling fraction if and only if $\|U\one\|_\infty/\sqrt n\to0$, for fixed counts and for Bernoulli sampling at a constant rate; the converses of (i) and (ii) end with this step. Its identification with $n^{-1}\one^\top P\one$, its rotated-projection limit and the ridge risk identities are not formalized.
\item \emph{Theorems~\ref{thm:C} and~\ref{thm:D}.} Their proofs end, as that of Theorem~\ref{thm:A} does, by turning an approximate witness into a dual certificate through reserve repair, or an approximate kernel witness into a strict decrease (Sections~\ref{sec:slack} and~\ref{app:threshold}); these steps are proved for every real orthogonal matrix, row set and support. Nothing specific to one or two exceptional rows is formalized.
\item \emph{Corollary~\ref{cor:dct}.} The bounds~\eqref{eq:S} with $K=\sqrt2$ and $L=1$ are proved for the orthonormal DCT-II of every order and after any column sign changes; with its orthogonality, also proved, the necessity results of Theorem~\ref{thm:A} apply to it. Sufficiency, and the computation and regression conclusions, are not formalized.
\item \emph{Lemmas~\ref{lem:eval} and~\ref{lem:query}.} Symmetric tensors of bounded degree are modelled as polynomials, with a proof that the polynomial pairing is the starred inner product. The derivative energy identity~\eqref{eq:derivenergy} and the product bound, which the deletion step of Lemma~\ref{lem:eval} uses, and the mixed-derivative bound, the crossed Gram bound and collision cases (b), (c) and (d) of the proof of Lemma~\ref{lem:query} are proved for polynomials. The collision bound~\eqref{eq:collision} and the replacement and pairing steps of Lemma~\ref{lem:eval}, and the first lines of~\eqref{eq:23}, collision case (a), the Gram identity, the leading-term bound~\eqref{eq:25a} and the limit statements in Lemma~\ref{lem:query}, are not formalized.
\item \emph{Lemma~\ref{lem:channel}.} The product bound and Parseval for the base matrix used in Claim~1 of Section~\ref{app:construction} are proved for polynomials, and the Cauchy--Schwarz bound on the crossed Gram term in Section~\ref{app:grams} is proved as a real inequality. The rest of its proof is not formalized.
\end{itemize}

\section*{Role of AI}
AI assisted the derivations, the computer verification, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\setlength{\itemsep}{2pt}\raggedright

\end{document}